\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,xcolor}

\usepackage[expansion=false]{microtype}
\usepackage[a4paper,textwidth=160mm,textheight=237mm,
            headheight=14pt,headsep=7mm,footskip=11mm,centering]{geometry}
\definecolor{ink}{HTML}{1B3954}
\usepackage[unicode,bookmarksnumbered=true,colorlinks=true,
 linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{construction}[theorem]{Construction}
\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\E}{\mathcal E}
\newcommand{\T}{\mathcal T}
\newcommand{\G}{\mathcal G}
\newcommand{\HH}{\mathrm{HH}}
\newcommand{\PP}{\mathcal P}
\newcommand{\LL}{\mathcal L}
\newcommand{\OO}{\mathcal O}
\newcommand{\CC}{\mathbb C}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\GG}{\mathbb G}
\newcommand{\bbP}{\mathbb P}
\newcommand{\id}{\mathrm{id}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Perf}{\operatorname{Perf}}
\newcommand{\Map}{\operatorname{Map}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Endint}{\underline{\End}}
\newcommand{\Fun}{\operatorname{Fun}^{\mathrm{ex}}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\fib}{\operatorname{fib}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\cofib}{\operatorname{cofib}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\mbox{\textup{arXiv:}\nolinkurl{#1}}}}
\newcommand{\bibpaper}[2]{\href{https://arxiv.org/abs/#1}{\emph{#2}}, \arxiv{#1}.}
\newcommand{\one}{\mathbf 1}
\newcommand{\Mot}{\operatorname{Mot}}
\newcommand{\thick}{\operatorname{thick}}
\newcommand{\Mod}{\operatorname{Mod}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\colim}{\operatorname*{colim}}
\newcommand{\TP}{\mathrm{TP}}
\newcommand{\THH}{\mathrm{THH}}
\newcommand{\TC}{\mathrm{TC}}
\newcommand{\KH}{\mathrm{KH}}
\newcommand{\cH}{\mathcal H}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\Del}{\Delta}
\newcommand{\N}{\mathcal N}
\newcommand{\fB}{\mathsf B}
\newcommand{\fP}{\mathsf P}
\newcommand{\Homint}{\underline{\Hom}}
\newcommand{\HN}{\mathrm{HN}}
\newcommand{\HP}{\mathrm{HP}}
\newcommand{\homsp}{\operatorname{map}}
\newcommand{\KU}{\mathrm{KU}}
\newcommand{\W}{\mathcal W}
\newcommand{\Qtwo}{\cQ^{\oplus 2}}
\newcommand{\cV}{\mathcal V}
\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}
\newcommand{\Cat}{\operatorname{Cat}}
\newcommand{\CCat}{\Cat^{\mathrm{perf}}}
\newcommand{\iso}{\xrightarrow{\sim}}

\title[Cofibers of smooth proper motives and applications]{Cofibers of smooth proper motives and\\
counterexamples to noncommutative conjectures}
\hypersetup{pdftitle={Cofibers of smooth proper motives and counterexamples to noncommutative conjectures}}
\date{}
\begin{document}
\begin{abstract}
Let $k$ be a commutative ring. The direct summands of integral
localizing motives of smooth proper $k$-linear stable categories
form a thick subcategory. We prove this by realizing the
cofiber of any map between two such motives as a summand.
The construction reduces to a single category over
$\Perf(B\GG_{m,\ZZ})$. In particular every perfect $K(k)$-module occurs
as a summand of the algebraic $K$-theory of a smooth proper
$k$-linear category.

We apply the theorem to construct nongeometric smooth proper
categories. Over finite fields we disprove Weil purity, Parshin
vanishing and the auxiliary-prime Tate conjecture. Over the
complex numbers a single example violates the standard conjectures
of types $C^+$ and $D$, tensor nilpotence, Kimura-finiteness
and Lin's Hodge conjecture. We also give an obstruction to
functorial Hodge purity. We construct a flat Hodge
class whose algebraicity locus is countable and Zariski dense,
and realize nonzero rational differentials on arbitrarily late
pages of descent.
\end{abstract}
\maketitle

\section{Introduction}

Let $k$ be a commutative ring. We work with small idempotent-complete
$k$-linear stable $\infty$-categories. Write $U$ for the integral
localizing motive of Hoyois, Scherotzke and Sibilla \cite{HSS},
and $\Mot_k$ for its target. A category $\A$ is proper if its
morphism $k$-modules are perfect, and smooth if its diagonal
bimodule is compact.

Start with two smooth proper categories $\A,\B$ and a map
$f\colon U(\B)\to U(\A)$. Its cofiber exists in $\Mot_k$.
We ask whether one can realize it using another smooth proper
category.

\begin{mainthm}[Realization of a cofiber]\label{closure}
For every commutative ring $k$, every pair of smooth proper $k$-linear
stable categories $\A,\B$ and every map
\[
                          f\colon U(\B)\longrightarrow U(\A)
\]
there exist a smooth proper $k$-linear stable category $\D_f$
and a decomposition
\[
                U(\D_f)\simeq\cofib(f)\oplus\Sigma^{-1}\cofib(f)\oplus P
                  \quad\text{in }\Mot_k.
\]
One can take $U(\D_f)$ in the thick subcategory generated by
$U(\A)$ and $U(\B)$.
\end{mainthm}

This is an existence statement in motives. Our construction
involves choices. Over a field the cofiber of $U(\Perf(k))\to0$
cannot by itself be the motive of a smooth proper category
(Proposition~\ref{summand}).

\begin{corollary}\label{thickness}
The full subcategory of direct summands of smooth proper motives
is thick.
\end{corollary}
\begin{proof}
Finite sums and retracts are immediate. Extend a map of summands
by zero on the complements. Its cofiber is a summand of the
cofiber of this extended map, so Theorem~\ref{closure} gives
closure under cofibers.

This suffices. The subcategory is closed under duals since
$U(\A)^\vee\simeq U(\A^\op)$ for smooth proper $\A$
\cite[Proposition~4.15 and Theorem~5.18]{HSS}. Thus it contains
both $\Sigma X=\cofib(X\to0)$ and
$\Sigma^{-1}X\simeq(\Sigma X^\vee)^\vee$ for each of its objects $X$.
\end{proof}

\subsection{Consequences for algebraic \texorpdfstring{$K$}{K}-theory}
Write $\one=U(\Perf(k))$ and let $K$ denote nonconnective
algebraic $K$-theory. The spectrum of maps from $\one$ to
$U(\A)$ is $K(\A)$ \cite[Theorem~5.25]{HSS}. In particular
the endomorphism ring of $\one$ is $K(k)$. Thus starting
with the unit alone already allows maps from all the higher
$K$-groups of the ground ring.

\begin{corollary}\label{perfectall}
For every perfect $K(k)$-module $P$ there is a smooth proper
$k$-linear stable category $\A$ such that $U(\A)$ belongs to
$\thick(\one)$ and $P$ is a direct summand of $K(\A)$ as a
$K(k)$-module.
\end{corollary}

We prove this in Section~\ref{kkmodules}. Throughout, the
thick subcategory generated by smooth proper motives uses
nonconnective $K$-theory for its mapping spectra, as in
Cisinski and Tabuada \cite[\S8.2]{CT}. The connective convention
of \cite[\S4, footnote~1]{Tab} gives a different question.

\subsection{Proof strategy for Theorem~\ref{closure}}
We describe how to build $\D_f$. The proof of Theorem~\ref{closure}
has two reductions, followed by one construction. In order, the
maps whose cofibers we have to realize are
\[
 \underbrace{f}_{\text{given map}}
 \qquad\leadsto\qquad
 \underbrace{1-U(T)}_{\text{an autoequivalence }T}
 \qquad\leadsto\qquad
 \underbrace{1-z}_{\text{the weight shift}} .
\]
Here each arrow reduces the problem on the left to the
problem on the right.

\emph{First reduction.}
Theorem~\ref{action} treats the map
$1-U(T)\colon U(\LL)\to U(\LL)$ for an autoequivalence $T$
of a smooth proper category $\LL$. To apply it to $f$,
we represent $f$ by a functor $F\colon\B\to\A$. We then form
a smooth proper category $\LL_f$ with two
semiorthogonal copies of $\A\oplus\B$, using $F$ in the
morphisms from the first copy to the second. We take
$T=S_{\LL_f}$, its Serre functor. Changing bases separately in the source and target
isolates $f$ as a direct summand of $1-U(T)$.
This is the calculation in Section~\ref{cones}.

\emph{Second reduction.}
Now suppose we are given a smooth proper category $\LL$ and an
autoequivalence $T$ of $\LL$. Write
$\G=\Perf(B\GG_m)$ for the category of perfect $k$-modules
with an integer weight grading. Its tensor product adds weights.
Tensoring with the line $k(1)$ of weight one gives an
autoequivalence $Z$ of $\G$.

Write $U_\G$ for the localizing motive of a $\G$-linear category,
with $\G$ as the base of coefficients. The unit motive and
its weight shift are
\[
            \one_\G=U_\G(\G),\qquad z=U_\G(Z)\colon
                                    \one_\G\longrightarrow\one_\G .
\]
We make $\LL$ a $\G$-module by letting $k(n)$ act by $T^n$.
The key observation is $\G\otimes_\G\LL\simeq\LL$ with
$Z\otimes_\G\id_\LL$ acting as $T$. On motives this gives
\[
     \left(\one_\G\xrightarrow{\,1-z\,}\one_\G\right)
       \quad\longmapsto\quad
     \left(U(\LL)\xrightarrow{\,1-U(T)\,}U(\LL)\right).
\]
Section~\ref{grading} proves that this substitution preserves
cofibers and retracts, and takes smooth proper categories over
$\G$ to smooth proper categories over $k$.

\emph{The remaining construction.}
It remains to prove Theorem~\ref{universal}. We must build
one smooth proper $\G$-linear category $\W$ with
\[
 U_\G(\W)\simeq\one_\G^{\oplus b}
          \oplus\cofib(1-z)\oplus\Sigma^{-1}\cofib(1-z).
\]
We do this once over the integers and extend scalars to $k$.
Then the answer for the original map is
\begin{equation}\label{finaloutput}
      \D_f=\W\otimes_\G\LL_f,\qquad
      k(1)\text{ acting on }\LL_f\text{ by } S_{\LL_f}.
\end{equation}
Only the second factor depends on $f$.

The construction of $\W$ starts in Section~\ref{buildW}.
It uses quotients by spherical objects
(Definition~\ref{def:spherical}), following \cite{N}.
Here we put two orthogonal spherical objects of the same
Grothendieck class on each side of the construction. This gives two periodic
components over which to take a pullback. We shift weights
on just one of the two components. The difference of the two
identifications produces $1-z$.

Sections~\ref{motives} and~\ref{weightcalc} compute the motive
of the pullback. The appendices supply the categorical inputs
to the computation, including the construction of the two
spherical objects.

\subsection{Counterexamples from a suspension}
We now describe the applications. Throughout these statements
the ground ring is a field. Every category used as a
counterexample is smooth proper and nongeometric. Here a
geometric category is one admitting a fully faithful functor
with both adjoints to $\Perf(X)$ for a smooth projective
variety $X$. Such a functor would split on $K$-theory,
so all negative groups would vanish by regularity
\cite[Theorem~1.2]{AGH}. The same obstruction works for a
smooth proper variety without projectivity. Our examples have nonzero negative
$K$-theory, possibly after extending the field.

First take $\LL=\Perf(k)$ and $T=\id$. Then $1-z$ becomes
zero. The resulting category $\C_k$ has motive
\[
              \one^{\oplus(b+2)}\oplus\Sigma\one\oplus\Sigma^{-1}\one .
\]
A suspension changes the degree in which an eigenvalue
occurs. This will contradict a prescription of absolute
values by degree.

Let $k=\mathbb F_q$ have characteristic $p$ and put
$L=W(k)[1/p]$. Write $T_j=\pi_j\TP[1/p]$ for topological
periodic cyclic homology in homotopy grading, and $F$ for
$q$-power cyclotomic Frobenius. The noncommutative Weil
conjecture prescribes complex absolute value one in degree
zero and $\sqrt q$ in the weight-one normalization of odd
degree \cite[pp.~2--3]{W}. We give both adjacent odd degrees
explicitly. The noncommutative Parshin conjecture predicts
$K_i(-)_\QQ=0$ for $i>0$ \cite[\S3]{Par}.

\begin{mainthm}\label{finite}
Over every finite field there is a smooth proper category
$\C=\C_k$ with $K_{-1}(\C)=\ZZ$ and
\[
 \begin{aligned}
     \det(1-zF\mid T_{-1}(\C))&=(1-z)(1-qz),\\
     \det(1-zF\mid T_1(\C))&=(1-z)(1-q^{-1}z),\\
     K_1(\C)_\QQ&=\QQ .
 \end{aligned}
\]
In its tensor square $T_0$ has eigenvalues $q$ and $q^{-1}$.
For every $n\ge1$, $K_n(\C^{\otimes n})_\QQ=\QQ$.
\end{mainthm}

The auxiliary-prime Tate prediction of \cite[\S2.6]{Survey}
is the vanishing of the group in the next theorem. It uses
localization $L_{KU}$ at periodic complex $K$-theory.

\begin{mainthm}\label{tateintro}
For the same $\C$, every $\ell\ne p$ and every $n\ge1$,
\[
 \Hom_{\ZZ}\bigl(\QQ_\ell/\ZZ_\ell,\,
   \pi_{-1}L_{KU} K(\C\otimes_k\Perf(\mathbb F_{q^n}))\bigr)
                                              \simeq\ZZ_\ell .
\]
The characteristic-$p$ and strong Tate conjectures both
hold for $\C$.
\end{mainthm}

In Section~\ref{tate} we compute the rank of this group
for every category whose motive belongs to the thick subcategory
generated by the unit. It equals the dimension of rational $K_1$.

Section~\ref{elliptic} uses an elliptic curve $E$ in place
of the unit. The resulting smooth proper category has
$K_{-1}=E(k)$ over every ground field $k$. Over a finite
field it violates Weil purity even though Parshin vanishing
and all three Tate conjectures hold. For a suitable $E$
over $\mathbb F_2$ all negative groups vanish until one
passes to a field extension.

\subsection{Counterexamples from a class in higher \texorpdfstring{$K$}{K}-theory}
We next take a perfect field $k$. In Section~\ref{standard}
we recall the four conjectures in the next statement. They
concern the relation between numerical equivalence, realizations
and the tensor structure of rational correspondences.

\begin{mainthm}\label{standards}
If $k^\times$ has an element of infinite order there is
a smooth proper $k$-linear category violating the standard
conjecture $D_{\rm nc}$ and the tensor nilpotence conjecture
$V_{\rm nc}$. If $k$ has transcendence degree at least two
over its prime field, one smooth proper category violates
\[
           C^+_{\rm nc},\qquad D_{\rm nc},\qquad
           V_{\rm nc},\qquad K_{\rm nc}.
\]
It has a nonzero numerically trivial idempotent correspondence
whose every positive tensor power is nonzero.
\end{mainthm}

For the four failures take algebraically independent $s,t$
and use the cofiber of $[s][t]\in K_2(k)$ as a summand.
The cofiber realizes to one even and one odd line. Every
endomorphism acts by the same scalar on both. This explains
both the absence of an even projector and the vanishing of
all trace pairings with the identity of this summand.

\begin{mainthm}\label{complex}
Over $\CC$ the same category also violates Lin's Hodge
conjecture \cite[Conjecture~1.2]{Lin}. It has a primitive
integral topological class whose Chern character lifts to
negative cyclic homology and projects to a nonzero Hochschild
class outside the image of rational algebraic $K_0$.
\end{mainthm}

The dual of the cofiber supplies this class. Its projection
to the unit induces an isomorphism on topological $K_0$ and
the zero map on rational algebraic $K_0$.

\subsection{Purity, variation and descent}
Katzarkov, Kontsevich and Pantev predict a functorial pure
Hodge structure on periodic cyclic homology, ordinary modulo
Tate twist when an integer grading is available
\cite[Conjecture~2.24]{KKP}. Section~\ref{hodge} shows that
the usual filtration and topological rational structure
need not be opposed. The following obstruction is independent
of that choice of rational structure.

\begin{mainthm}\label{autopure}
There is a smooth proper $\CC$-linear category $\mathcal Z$
whose Serre functor acts on odd periodic cyclic homology with
a simple real eigenvalue. Thus even functoriality for
autoequivalences is incompatible with the predicted purity.
\end{mainthm}

Several applications test extensions of classical statements
to arbitrary smooth proper categories. Theorem~\ref{familythm} gives
a flat Hodge class algebraic on a countable dense subset of a
curve. No representative at those points lifts in a nonzero
tangent direction. Over complete discrete valuation rings,
Theorem~\ref{formaltheorem} gives integral classes that lift
compatibly to every finite order and cannot be algebraized
even up to equality of rational cycle classes. Theorem~\ref{projthm} gives a different
phenomenon over $\bbP^n$. A class algebraic on every fiber is
obstructed globally by a differential $d_{2n}$.
Theorem~\ref{highdiff} constructs a nonzero rational $d_r$
in height-one \'etale descent for every $r\ge2$.
These statements use no geometric realization assumption.
Section~\ref{arithmetic} treats a separate issue of formulation
for a special value using a nongeometric example with good
reduction everywhere.

Section~\ref{ql} computes the Quillen--Lichtenbaum dimensions
for motives built from the unit. In the smooth proper case
the finite-coefficient dimension is the largest $n>0$ with
$K_{-n}\ne0$, or zero if there is no such $n$. This dimension can be
arbitrarily large with the rational semi-topological dimension
fixed at zero. Each dimension in these examples is finite.

\subsection{Where to find the proofs}
The proof of Theorem~\ref{closure} occupies
Sections~\ref{cones}--\ref{weightcalc}. Its two categorical
inputs are proved in the appendices. Appendices~\ref{cells}--\ref{compact}
construct the spherical objects. Appendices~\ref{sec:sphere}--\ref{gradedpair}
prove smoothness and properness of the pullback.

The applications can be read from Theorem~\ref{action},
Example~\ref{forgetexample} and Construction~\ref{engine}.
The following table gives the sections for each question.
\begin{center}
\begin{tabular}{@{}ll@{}}
\hline
Question & Sections\\
\hline
Which modules occur as summands? & \ref{kkmodules}\\
Weil, Parshin and the three Tate conjectures
   & \ref{realizations}--\ref{tate}, \ref{elliptic}\\
Standard conjectures, nilpotence and Kimura-finiteness
   & \ref{standard}\\
Hodge classes and purity
   & \ref{hodge}--\ref{purity}\\
Deformation, algebraization and descent
   & \ref{family}--\ref{galois}\\
Special values and comparison dimensions
   & \ref{arithmetic}--\ref{ql}\\
\hline
\end{tabular}
\end{center}

\subsection{Conventions}
We write $\Hom$ for the morphism $k$-module, $\Map$ for
the mapping space and $\homsp$ for the mapping spectrum in
motives. Functors are exact and $k$-linear. We use
$H^i X=\pi_{-i}X$, so $k[-i]$ is in cohomological degree $i$.
We write $[1]$ for the shift inside a stable category and
$\Sigma$ for suspension of a motive or spectrum. The shift
functor induces $-1$ on motives by additivity. Algebras are
unital $E_1$-algebras. Tensor products are over $k$ unless
indicated otherwise. Quotients include idempotent completion.
We write $V_\QQ=V\otimes_\ZZ\QQ$ for an abelian group $V$.
In the rational correspondence category $\Hom$ denotes the
ordinary vector space of correspondences.
\clearpage
\section{From an arbitrary map to a Serre functor}\label{cones}

In this section we reduce Theorem~\ref{closure} to the following
realization problem for an autoequivalence. Write $M_\A=U(\A)$.

\begin{theorem}[An autoequivalence]\label{action}
Let $\LL$ be a smooth proper $k$-linear stable category and
$T$ a $k$-linear autoequivalence of $\LL$. Put
\[
          E=M_\LL,\qquad N_T=\cofib(1-U(T)\colon E\to E).
\]
There is a smooth proper $k$-linear stable category $\A_T$ with
\begin{equation}\label{actionformula}
           M_{\A_T}\simeq E^{\oplus b}\oplus N_T\oplus\Sigma^{-1}N_T ,
\end{equation}
where $b>0$ can be chosen independently of $\LL$ and $T$.
\end{theorem}

We postpone the proof to Section~\ref{grading}. The freedom
to choose both $\LL$ and $T$ is essential to our use of the
theorem. We will choose $\LL$ so that its Serre functor records
the given map $f$.

\subsection{Two copies of the point}
The Serre functor $S_\LL$ is characterized by
\[
              \Hom_\LL(x,y)^\vee\simeq\Hom_\LL(y,S_\LL x).
\]
For this first calculation take $k$ to be a field.
Consider the category generated by an exceptional pair $e_1,e_2$ with
$\Hom(e_1,e_2)=k^m$ in degree zero. For instance take the
two projectives of the quiver with two vertices and $m$
parallel arrows, in the indicated order. In the coordinates
on $M_\LL=\one\oplus\one$ given by these objects, let
$s=U(S_\LL)$. The Euler matrix is
\[
                R=\begin{pmatrix}1&m\\0&1\end{pmatrix}.
\]
Its $ij$ entry is the Euler characteristic of
$\Hom(e_i,e_j)$. Serre duality says $Rs=R^{\rm t}$. Thus
\[
      R(1-s)=
      \begin{pmatrix}1&m\\0&1\end{pmatrix}
      -\begin{pmatrix}1&0\\m&1\end{pmatrix}
      =\begin{pmatrix}0&m\\-m&0\end{pmatrix}.
\]
The factor $R$ is invertible. Interchanging the two target
summands and changing one sign gives $m\oplus m$, hence
\[
       \cofib(1-s)\simeq (\one/m)^{\oplus2},\qquad
       \one/m=\cofib(m\colon\one\to\one).
\]
These are matrices of maps of motives. Indeed their entries
belong to $\pi_0\homsp(\one,\one)=K_0(k)=\ZZ$, so the
Euler matrix calculation determines the maps up to homotopy.
That is enough to determine the cofibers up to equivalence.

The two off-diagonal entries have separate sources and
separate targets. Our aim is to give the prescribed map
$f$ such a position.

\subsection{Representing a map of motives by a functor}
Return to an arbitrary commutative ring $k$.
\begin{lemma}\label{actual}
Suppose $\B$ is smooth proper. For every $\A$ we have
\begin{equation}\label{motmap}
       \homsp(M_\B,M_\A)\simeq K(\B^\op\otimes_k\A).
\end{equation}
Any map $f\colon M_\B\to M_\A$
is homotopic to $U(F)$ for an exact functor
$F\colon\B\to\A$.
\end{lemma}
\begin{proof}
The equivalence follows by duality and \cite[Theorem~5.25]{HSS}.
Smoothness and properness of $\B$ identify $\B^\op\otimes\A$ with
$\Fun_k(\B,\A)$ by evaluation of kernels. A kernel $P$
corresponding to $F$ represents $U(F)$ in $\pi_0$
of the displayed spectrum. Indeed under duality the
corresponding map from the unit is obtained by applying
$U$ to the functor that selects $P$. Every class in $K_0$
is represented by one kernel, since $[P]-[Q]$ is represented
by $P\oplus Q[1]$.
\end{proof}

We recall two consequences of smoothness and properness.
Every functor between smooth proper categories has both
adjoints. Also a smooth proper category $\A$ has a Serre
autoequivalence as used above.
Indeed modules perfect over $k$ are representable by
smoothness, as follows by tensoring with a finite construction
of the diagonal, allowing retracts. Apply this to the modules
in the adjunction problems and to duals of morphism modules.
Representing the latter in the other variable gives the
inverse Serre functor.

\subsection{Two copies of a smooth proper category}
Let $\cX$ be smooth proper and let $P\colon\cX\to\cX$ be a
functor. We use a category $\LL(P)$ generated by two copies
$I_1,I_2$ of $\cX$. The two inclusions are fully faithful and
\begin{equation}\label{upperhom}
 \Hom_{\LL(P)}(I_1 x,I_2 y)=\Hom_\cX(x,Py),
 \qquad \Hom_{\LL(P)}(I_2 y,I_1 x)=0 .
\end{equation}
These formulas specify the composition as well. There is only
one direction in which to pass from one copy to the other.
Explicitly, take the stable idempotent-complete category generated
by the representables of this upper triangular category. Equivalently,
use the triangular algebra on the two copies of a generator of $\cX$
with the displayed morphism bimodule. A generator exists since a
finite construction of the diagonal uses only finitely many objects.

\begin{lemma}\label{twocopy}
The category $\LL(P)$ is smooth proper and the two inclusions
give a semiorthogonal decomposition. In particular
\[
                  M_{\LL(P)}\simeq M_\cX\oplus M_\cX .
\]
\end{lemma}
\begin{proof}
Properness follows on the generators. By representability on
$\cX$, each $I_i$ has a left adjoint $L_i$ and a right adjoint
$R_i$. By \eqref{upperhom}, the cofiber of $I_2R_2\to\id$ is
$I_1L_1$. Indeed the natural maps
$I_2R_2\to\id\to I_1L_1$ form a cofiber sequence on both
generating subcategories. This gives the decomposition and
hence the direct sum on motives.

The functor $I_i R_i$ has compact kernel, given by extension
of the diagonal of $\cX$ along $I_i$ in both variables.
For $I_1 L_1$ we give the compactness argument separately.
Put $H=\cofib(I_2R_2\to\id)$. It has a left adjoint, the
fiber of $\id\to I_2 L_2$. Since $H$ takes values in the
first component, $I_1R_1 H\simeq H$. Precomposing a compact
kernel with $H$ preserves compactness, by
$\Hom(x,H(-))\simeq\Hom(H^L x,-)$ on elementary kernels.
Thus $H$ has compact kernel. The cofiber sequence now gives
compactness of the diagonal of $\LL(P)$.
\end{proof}

\begin{lemma}\label{serreformula}
Let $S$ and $S_\cX$ denote the Serre functors of $\LL(P)$
and $\cX$. In the coordinates of Lemma~\ref{twocopy}, put
$s=U(S_\cX)$ and $J=1-s$. Then
\begin{equation}\label{serreidentity}
 \begin{pmatrix}1&U(P)\\0&1\end{pmatrix}
          (1-U(S))
    =
 \begin{pmatrix}J&U(P)\\-s\,U(P^L)&J\end{pmatrix},
\end{equation}
where $P^L$ is left adjoint to $P$.
\end{lemma}
\begin{proof}
With the adjoints just defined we have $R_iS\simeq S_\cX L_i$.
Indeed
\[
 \Hom_\cX(x,R_iS y)\simeq\Hom_{\LL(P)}(y,I_i x)^\vee
          \simeq\Hom_\cX(L_i y,x)^\vee
          \simeq\Hom_\cX(x,S_\cX L_i y).
\]
By \eqref{upperhom} we have $R_1 I_2\simeq P$ and $R_2 I_1=0$.
Taking left adjoints gives $L_2 I_1\simeq P^L$ and $L_1 I_2=0$.
Thus the columns of adjoints $(R_i)_i$ and $(L_i)_i$ induce
the respective matrices
\[
     R=\begin{pmatrix}1&U(P)\\0&1\end{pmatrix},
     \qquad L=\begin{pmatrix}1&0\\U(P^L)&1\end{pmatrix}.
\]
The relation $R U(S)=\operatorname{diag}(s,s)L$ gives
\eqref{serreidentity}.
\end{proof}

\subsection{Isolating the given map}
The diagonal term $J$ in \eqref{serreidentity} was zero for
a point. To handle an arbitrary $\cX$ we arrange for all four
entries to equal $J$ before inserting $f$. Take
\[
                 D_\cX=\id_\cX\oplus S_\cX[1].
\]
Indeed $D_\cX^L=\id_\cX\oplus S_\cX^{-1}[-1]$, so
\begin{equation}\label{doubleJ}
        U(D_\cX)=1-s=J,\qquad
         -s\,U(D_\cX^L)=-s(1-s^{-1})=J .
\end{equation}
Subtracting the first row from the second and then the first
column from the second leaves one copy of $J$ and one zero.
We will put $f$ in the position that becomes free.

\begin{construction}\label{buildL}
For $f\colon M_\B\to M_\A$ choose $F\colon\B\to\A$ by
Lemma~\ref{actual}. Set
\begin{equation}\label{theP}
   \cX=\A\oplus\B,\qquad
   P_F=\begin{pmatrix}D_\A&F\\0&D_\B\end{pmatrix}
           \colon\cX\longrightarrow\cX,\qquad
   \LL_f=\LL(P_F).
\end{equation}
Thus $P_F(x,y)=(D_\A x\oplus Fy,D_\B y)$. This is the
only place in the construction where we use $F$.
\end{construction}

\begin{proposition}\label{fourcopies}
Put $J_\A=1-U(S_\A)$, $J_\B=1-U(S_\B)$ and
$g=-U(S_\B F^L)$. There is a decomposition
\begin{equation}\label{foursplit}
\begin{aligned}
       \cofib(1-U(S_{\LL_f}))\simeq {}&
            \cofib(f)\oplus\cofib(g)\\
                   &{}\oplus\cofib(J_\A)\oplus\cofib(J_\B).
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
The left factor in \eqref{serreidentity} is invertible, so we
can compute the cofiber of the matrix on the right.
Label the components $\A_1,\B_1,\A_2,\B_2$ by their copy of
$\cX$. By \eqref{doubleJ} the matrix is
\begin{equation}\label{fourmatrix}
 \begin{pmatrix}
    J_\A&0&J_\A&f\\
    0&J_\B&0&J_\B\\
    J_\A&0&J_\A&0\\
    g&J_\B&0&J_\B
 \end{pmatrix}.
\end{equation}
The two new entries only involve $\A_1$ and $\B_2$. Put those
two components last. In the order $(\A_2,\B_1\mid\A_1,\B_2)$
we obtain
\[
 \begin{pmatrix}J&J\\J&J+H\end{pmatrix},
 \qquad J=\begin{pmatrix}J_\A&0\\0&J_\B\end{pmatrix},
 \qquad H=\begin{pmatrix}0&f\\g&0\end{pmatrix}.
\]
Now subtract in the two block rows and columns as above.
\[
 \begin{pmatrix}1&0\\-1&1\end{pmatrix}
 \begin{pmatrix}J&J\\J&J+H\end{pmatrix}
 \begin{pmatrix}1&-1\\0&1\end{pmatrix}
           =\begin{pmatrix}J&0\\0&H\end{pmatrix}.
\]
The map $H$ has cofiber $\cofib(f)\oplus\cofib(g)$, as is
seen by interchanging its two source summands. This gives
\eqref{foursplit}.
\end{proof}

\begin{proof}[Deduction of Theorem~\ref{closure} from Theorem~\ref{action}]
Apply Theorem~\ref{action} with $\LL=\LL_f$ and $T=S_{\LL_f}$.
By Proposition~\ref{fourcopies}, the last two summands in
\eqref{actionformula} together contain $\cofib(f)$ and
$\Sigma^{-1}\cofib(f)$ as a direct sum. By
Lemma~\ref{twocopy}, $M_{\LL_f}$ is the sum of two copies
of $M_\A\oplus M_\B$. Hence the entire right side of
\eqref{actionformula} belongs to $\thick(M_\A,M_\B)$.
\end{proof}

\section{From an autoequivalence to the weight shift}\label{grading}

We have reduced the original problem to the following one.
Given a smooth proper category $\LL$ and an autoequivalence
$T$ of $\LL$, we must realize the cofiber of
\[
                     1-U(T)\colon U(\LL)\longrightarrow U(\LL).
\]
Our next step is to let the autoequivalence vary. We will
realize one cofiber over a larger base and obtain the one
above by changing coefficients.

\subsection{What the base remembers}
Put $\G=\Perf(B\GG_m)$. An object of $\G$ is a finite
direct sum of perfect $k$-modules in specified integer weights.
The tensor product adds weights. Let $k(n)$ be the line of
weight $n$ in cohomological degree zero, and write
\[
                    Z\colon\G\to\G,\qquad V\longmapsto k(1)\otimes V .
\]
Thus $Z$ is a $\G$-linear autoequivalence of the regular
module $\G$.

\begin{lemma}\label{giveaction}
Giving a $\G$-module structure on a $k$-linear stable category
$\LL$ amounts to giving a $k$-linear autoequivalence $T$ of
$\LL$. The line $k(n)$ acts by $T^n$.
\end{lemma}
\begin{proof}
As an associative algebra in $k$-linear stable categories,
$\G$ is the group algebra of $\ZZ$. Its underlying category is
$\bigoplus_{n\in\ZZ}\Perf(k)$, with multiplication induced by
addition. An action is thus a coherent $\ZZ$-action by linear
functors. Such an action is determined by an autoequivalence
since $\ZZ$ is free on one generator. Equivalently its
classifying space is the circle.
\end{proof}

For a right $\G$-module $\cX$ write $x(n)=x\otimes k(n)$.
In the balanced tensor product $\cX\otimes_\G\LL$ we have
\begin{equation}\label{balance}
                    x(1)\otimes a\simeq x\otimes T(a).
\end{equation}
In particular $\G\otimes_\G\LL\simeq\LL$ and
$Z\otimes_\G\id_\LL$ corresponds to $T$. We pass between left
and right actions using the symmetry of $\G$.

\subsection{Motives over the grading category}
Just as $U=U_k$ assigns a motive to a $k$-linear category,
$U_\G$ assigns a motive to a $\G$-linear category, retaining
the action. This is the localizing invariant of
\cite[Theorems~5.17--5.18]{HSS} for the rigid symmetric
monoidal base $\G$. Its target $\Mot_\G$ has tensor unit
$\one_\G=U_\G(\G)$. Set
\[
            z=U_\G(Z)\colon\one_\G\longrightarrow\one_\G .
\]
Under the identification
$\pi_0\homsp(\one_\G,\one_\G)=K_0(\G)=K_0(k)[z,z^{-1}]$,
this is the class of $k(1)$.

\begin{proposition}[Substitution]\label{substitution}
Let $\LL$ be a $k$-linear stable category with autoequivalence
$T$. There is an exact functor
\[
   \Phi_T\colon\Mot_\G\longrightarrow\Mot_k,\qquad
   \Phi_T(U_\G(\cX))\simeq U(\cX\otimes_\G\LL).
\]
It sends $\one_\G$ to $U(\LL)$ and $z$ to $U(T)$.
\end{proposition}
\begin{proof}
Tensoring with $\LL$ over $\G$ preserves filtered colimits
and exact sequences. For a direct verification using the grading see
Corollary~\ref{gradeexact}.
Apply the universal property \cite[Theorem~5.17]{HSS} to
the invariant $\cX\mapsto U(\cX\otimes_\G\LL)$.
The two evaluations follow from \eqref{balance}.
\end{proof}

In particular a Laurent polynomial $\sum a_i z^i$ goes to
$\sum a_i U(T)^i$. Exactness means that the same substitution
carries along cofibers. Every functor preserves retracts.

\subsection{Smoothness and properness under substitution}
We use smoothness and properness over the chosen base in
the sense of \cite[Definition~4.13]{HSS}. For a rigid base
they are together equivalent to dualizability of the
category as a module over that base
\cite[Proposition~4.15]{HSS}.

\begin{lemma}\label{twistsmooth}
If $\cX$ is smooth proper over $\G$ and $\LL$ is smooth
proper over $k$, then $\cX\otimes_\G\LL$ is smooth proper
over $k$ for every action on $\LL$.
\end{lemma}
\begin{proof}
We use the tensor--Hom adjunction in the symmetric monoidal
category $\CCat_k$ of small idempotent-complete $k$-linear
stable categories. Let $\cX^\vee_\G$ be the dual over
$\G$ and $\LL^\vee$ the dual over $k$. The action on $\LL$
induces a right action on $\LL^\vee$ by transposition.
For any $\cY,\cV$ in $\CCat_k$ we have
\[
\begin{aligned}
 \Map_k\bigl(\cY\otimes(\cX\otimes_\G\LL),\cV\bigr)
   &\simeq\Map_\G(\cY\otimes\cX,\LL^\vee\otimes\cV)\\
   &\simeq\Map_k\bigl(\cY,(\cX^\vee_\G\otimes_\G\LL^\vee)
                                            \otimes\cV\bigr).
\end{aligned}
\]
Here the subscripts on mapping spaces indicate linear functors
over the indicated base. The first equivalence expresses
balancing as linearity of the adjoint map. The second uses the
relative dual and the free module $\cY\otimes\G$.
These adjunctions commute with tensoring by a $k$-linear
category, so they exhibit $\cX^\vee_\G\otimes_\G\LL^\vee$
as a dual of $\cX\otimes_\G\LL$ over $k$.
\end{proof}

\subsection{The one remaining example}
The next result is the only construction we need over the
larger base. In its statement both the motive and the
decomposition are taken over $\G$.

\begin{theorem}[The weight shift]\label{universal}
Let $\G=\Perf(B\GG_m)$ over a commutative ring $k$, and let
$Z(V)=k(1)\otimes V$ for the line $k(1)$ of weight one.
In localizing motives over $\G$ put
\[
    \one_\G=U_\G(\G),\qquad z=U_\G(Z),\qquad
    N_z=\cofib(1-z\colon\one_\G\to\one_\G).
\]
There is a smooth proper $\G$-linear stable category $\W$
and an integer $b>0$ such that
\begin{equation}\label{univform}
        U_\G(\W)\simeq\one_\G^{\oplus b}\oplus N_z\oplus\Sigma^{-1}N_z .
\end{equation}
\end{theorem}

It suffices to prove this for $k=\ZZ$. Indeed the symmetric
monoidal functor from integer-graded perfect $\ZZ$-modules
to integer-graded perfect $k$-modules given by extension of
scalars takes the weight-one line to the weight-one line.
It induces an exact symmetric monoidal functor on relative
localizing motives by \cite[Theorems~5.17--5.18]{HSS}.
It carries the required decomposition to the one over $k$.
Extension of scalars on categories is itself symmetric
monoidal and hence preserves dualizability. In particular the same $b$ works for every $k$.

\begin{proof}[Deduction of Theorem~\ref{action} from Theorem~\ref{universal}]
Given $(\LL,T)$ as in Theorem~\ref{action}, put
\begin{equation}\label{applyfunctor}
                       \A_T=\W\otimes_\G\LL .
\end{equation}
Lemma~\ref{twistsmooth} gives smoothness and properness.
Proposition~\ref{substitution} carries \eqref{univform} to
\eqref{actionformula}, since it sends $1-z$ to $1-U(T)$.
\end{proof}

\begin{example}\label{forgetexample}
For $\LL=\Perf(k)$ and $T=\id$ the balanced tensor product
forgets weights. The map $1-z$ becomes zero. Its cofiber
becomes $\one\oplus\Sigma\one$. Thus for
$\C_k=\W\otimes_\G\Perf(k)$ we obtain
\begin{equation}\label{mainsplit}
 U(\C_k)\simeq\one^{\oplus r}\oplus\Sigma\one\oplus\Sigma^{-1}\one,\qquad r=b+2.
\end{equation}
For any $k$-linear category $\B$ we obtain
\begin{equation}\label{coefficient}
 K(\C_k\otimes_k\B)\simeq
      K(\B)^{\oplus r}\oplus\Sigma K(\B)\oplus\Sigma^{-1}K(\B).
\end{equation}
If $k$ is a field then $K_{-1}(\C_k)=\ZZ$ and
$K_j(\C_k)=0$ for $j<-1$.
\end{example}
\section{The construction over the grading category}\label{buildW}

Throughout Sections~\ref{buildW}--\ref{weightcalc} and
Appendices~\ref{cells}--\ref{gradedpair} take $k=\ZZ$.
In particular a line is a free $k$-module of rank one, and
Euler characteristics are alternating sums of ranks.

We now construct $\W$ of Theorem~\ref{universal}. It is a
pullback over two copies of the category of two-periodic
perfect modules. We first describe the construction without
weights. Then we put weights on both sides and shift them at
one of the two copies.

\subsection{Why use two copies of the periodic category?}
The elementary calculation we want to realize is
\[
 x\longmapsto(x,x)\longmapsto(x,zx)\longmapsto x-zx.
\]
The first map is the diagonal and the last takes a difference.
We will arrange for these two maps to come from the two sides
of a pullback. Each side will have two distinguished objects
which are orthogonal but have the same class in $K_0$.

\subsection{Two spherical objects in each category}
\begin{definition}\label{def:spherical}
In a proper category $\D$, an object $U$ is $d$-spherical,
for $d\ne0$, if there is a trace $\End(U)\to k[-d]$
such that the unit and trace identify the two lines of
$\End(U)\simeq k\oplus k[-d]$ and the composition pairing
\[
   \Hom_\D(X,U)\otimes_k\Hom_\D(U,X)\longrightarrow k[-d]
\]
is perfect for every $X\in\D$.
\end{definition}

Two objects are orthogonal if the morphism modules between them
in both orders vanish. An exceptional object $P$ satisfies
$\End(P)\simeq k$ via the unit. An exceptional collection is
an ordered list of such objects with no maps from a later object
to an earlier one. It is full if it generates under finite
stable constructions and retracts.

\begin{theorem}\label{spheres}
For each $d\in\{-1,3\}$ there is a smooth proper category $\D$
with a full exceptional collection $P_N,\ldots,P_0$ and two
orthogonal $d$-spherical objects $U_0,U_1$ such that
\begin{equation}\label{twolines}
                  \Hom_\D(P_s,U_a)\simeq k
                       \qquad(0\le s\le N,\ a=0,1).
\end{equation}
\end{theorem}

In particular $[U_0]=[U_1]$ in $K_0(\D)$. Indeed the functions
$[X]\mapsto\chi(P_s,X)$, where $\chi$ denotes the Euler
characteristic of the morphism module, give integral coordinates
by triangularity of the exceptional collection. The common class
is primitive since every one of these coordinates is one.

Here is where the two objects come from. The construction in
Appendices~\ref{cells}--\ref{compact} starts from
\[
               k[t]\times k[t],\qquad |t|=(3-d)/2.
\]
Take the residue module at $t=0$ in each factor. The two modules
are orthogonal because the factors are different. They have the
same underlying $k$-module because both are lines. We impose a
nullhomotopy of $t$ as a bimodule map to give the residues the
desired self-maps. A filtration then places both objects in a category generated
by finitely many exceptional objects $P_s$. Maps from each
$P_s$ to either residue recover its underlying line.

\subsection{From two objects to two periodic components}
Choose pairs as in Theorem~\ref{spheres} for
$d_-=-1$ and $d_+=3$. Write $\D_i$ for the category on side
$i\in\{-,+\}$ and $U_{ia}$ for its two spherical objects,
indexed by $a=0,1$. Let
\[
 R_{ia}=\End_{\D_i}(U_{ia}),\qquad \T_{ia}=\Perf(R_{ia}),
 \qquad
 \cH_{ia}=\{M\in\Mod_{R_{ia}}\mid M\text{ is perfect over }k\}.
\]
These are right modules. Use $\T_i$ and $\cH_i$ for the direct
sums over $a$. Orthogonality identifies $\T_i$ with the thick
subcategory generated by $U_{i0},U_{i1}$ in $\D_i$.

Set $L_0=k[\beta^{\pm1}]$ with $|\beta|=2$ and
$\cQ=\Perf(L_0)$. By Lemma~\ref{lem:residue}, for each $a$
there are equivalences
\begin{equation}\label{twovars}
 \cH_{ia}\simeq\Perf(k[u_{ia}]),\qquad
 |u_{ia}|=1-d_i,\qquad \cH_{ia}/\T_{ia}\simeq\cQ .
\end{equation}
The free $k[u_{ia}]$-module corresponds to the residue
$R_{ia}$-module $\kappa_{ia}$, whose underlying module is $k$.
The quotient inverts $u_{ia}$. We identify $u_{-a}$ with
$\beta$ and $u_{+a}$ with $\beta^{-1}$.

Restriction to our two objects now gives a square
\begin{equation}\label{restrsquare}
\begin{array}{ccc}
 \D_i&\xrightarrow{\quad r_i\quad}&\cH_i\\
 {\scriptstyle q_i}\big\downarrow&&
                    \big\downarrow{\scriptstyle\pi_i}\\
 \PP_i &\xrightarrow{\quad p_i\quad}&\Qtwo ,
\end{array}
\qquad
 \begin{aligned}
   r_i(X)&=\big(\Hom_{\D_i}(U_{ia},X)\big)_{a=0,1},\\
   \PP_i&=\D_i/\thick(U_{i0},U_{i1}).
 \end{aligned}
\end{equation}
Both vertical maps are quotients. Their kernels are identified
by $r_i$, since it sends each $U_{ia}$ to the free module on
the corresponding component. This defines $p_i$.
For every exceptional generator, sphericity and
\eqref{twolines} give
\begin{equation}\label{diagvector}
                 r_i(P_s)\simeq
        \big(\kappa_{i0}[-d_i],\kappa_{i1}[-d_i]\big).
\end{equation}
Here we use that a right $R_{ia}$-module whose underlying
$k$-module is a line is a shift of $\kappa_{ia}$
\textup{(Lemma~\ref{lem:resgen})}. This is the promised
diagonal.

\subsection{The pullback and the weight shift}
For $\lambda\in k^\times$ let $g_\lambda$ be extension of
scalars on $\cQ$ by $\beta\mapsto\lambda\beta$.
Before introducing weights our pullback is
\begin{equation}\label{construction}
       \C_\lambda=\PP_-\times_{\Qtwo}\PP_+
       \quad\text{using }p_-\text{ and }(\id\oplus g_\lambda)p_+ .
\end{equation}
The rescaling fixes the class of the free periodic module.
It lets us adjust a class in $K_1$ in Lemma~\ref{liftmatch}.
Proposition~\ref{necessity} will show that precisely one choice
of $\lambda$ works.

For a $k$-linear category $\cX$ put
$\widetilde{\cX}=\G\otimes_k\cX$, a direct sum of copies
of $\cX$ indexed by the weights. Write $\widetilde p_i$
for $\id_\G\otimes p_i$. In $\widetilde{\cQ}$ the variable
$\beta$ has weight zero. Each weight is separately two-periodic.
On the second periodic component only, compose the map
from the plus side with $Z\otimes g_\lambda$, where $Z$ is
the weight shift on $\G$ of Section~\ref{grading}.

\begin{construction}\label{buildgraded}
The category over $\G$ is
\begin{equation}\label{gradedpull}
 \W_\lambda=\widetilde{\PP}_-
       \times_{\widetilde{\cQ}^{\oplus 2}}\widetilde{\PP}_+
  \quad\text{using }\widetilde p_-\text{ and }
        \big(\id\oplus(Z\otimes g_\lambda)\big)\widetilde p_+ .
\end{equation}
\end{construction}

\begin{proposition}\label{periodicinput}
The functors $p_i$ are localizations, meaning that they identify
their targets with the quotients by their kernels.
The category $\C_\lambda$ is smooth proper over $k$ and
$\W_\lambda$ is smooth proper over $\G$. For any $(\LL,T)$
as in Theorem~\ref{action} we have
\begin{equation}\label{explicitpull}
  \W_\lambda\otimes_\G\LL\simeq
  (\LL\otimes_k\PP_-)
           \times_{(\LL\otimes_k\cQ)^{\oplus 2}}
  (\LL\otimes_k\PP_+).
\end{equation}
The two maps are $\id_\LL\otimes p_-$ and
$\big(\id\oplus(T\otimes g_\lambda)\big)(\id_\LL\otimes p_+)$.
\end{proposition}

The proof is in Appendices~\ref{sec:sphere}--\ref{gradedpair}.
On morphisms, $p_-$ is an isomorphism on cohomology in low
degrees and its source vanishes in high degrees. For $p_+$ the
roles reverse. The pullback cancels both unbounded parts.
Smoothness requires a separate argument with the diagonal.

Formula~\eqref{explicitpull} also describes the construction
directly over $k$. For \eqref{finaloutput} take $\LL=\LL_f$
and $T=S_{\LL_f}$. It remains to show that the category
\eqref{gradedpull} has the motive required by
Theorem~\ref{universal} for a suitable $\lambda$.
\section{When integral \texorpdfstring{$K$}{K}-theory determines the motive}\label{motives}

To prove Theorem~\ref{universal} we want to compute
$U_\G(\W_\lambda)$ by computing $K(\W_\lambda)$.
This works for motives built from the unit by finite stable
constructions and retracts. Why should the pullback
\eqref{gradedpull} give such a motive?

The test will be to lift one class, the diagonal of $\W_\lambda$,
through an exterior product in $K$-theory. This class represents
the identity. Its lift will factor that identity through a
motive built from the unit.

\subsection{One class detects generation by the unit}
Write $\one_\G=U_\G(\G)$ and
$S=\homsp(\one_\G,\one_\G)\simeq K(\G)$. By \cite[Proposition~4.15 and Theorems~5.17, 5.18, 5.25]{HSS},
for $\cX$ smooth proper over $\G$ we have
\begin{equation}\label{motmapG}
  \homsp(U_\G(\cX),U_\G(\cY))\simeq
                          K(\cX^\op\otimes_\G\cY).
\end{equation}
In particular mapping from the unit computes $K$.
More generally, for a rigid base $\E$ the functor of maps
from the unit gives an equivalence
\begin{equation}\label{unitperf}
 \homsp(\one_\E,-)\colon\thick(\one_\E)\iso\Perf(K(\E)).
\end{equation}
Indeed it takes the unit to the free module and is fully
faithful on that generator. Both assertions extend to finite
stable constructions and retracts. Here the ring structure
on $K(\E)$ is the usual one. In the proof of
\cite[Theorem~5.25]{HSS} the comparison comes from symmetric
monoidal extension of scalars out of absolute motives and its
lax monoidal right adjoint. The product is therefore induced by
the map from the absolute to the relative tensor product, using
the multiplicative comparison for absolute motives
\cite[Theorem~1.5 and Corollaries~1.6--1.7]{BGT2}.

We will use \eqref{unitperf} for $\E=\G$, so
\begin{equation}\label{gradedperf}
             \thick(\one_\G)\simeq\Perf(S).
\end{equation}

For two $\G$-linear categories write
\begin{equation}\label{ext}
 \mu_{\cX,\cY}\colon
      K(\cX)\otimes_S K(\cY)
              \longrightarrow K(\cX\otimes_\G\cY)
\end{equation}
for the exterior product. This is the product on maps
from the unit induced by tensoring motives. In particular
the tensor on the left is a tensor of module spectra.

\begin{proposition}\label{onepair}
Let $\cX$ be smooth proper over $\G$. The following
conditions are equivalent.
\begin{enumerate}
\item $U_\G(\cX)$ belongs to $\thick(\one_\G)$.
\item $\mu_{\cX,\cY}$ is an equivalence for
every $\G$-linear category $\cY$.
\item The diagonal class in
$K_0(\cX\otimes_\G\cX^\op)$ lifts through
$\pi_0\mu_{\cX,\cX^\op}$.
\end{enumerate}
\end{proposition}
\begin{proof}
Put $M=U_\G(\cX)$ and write $H(-)=\homsp(\one_\G,-)$.
For any motive $N$, the map
\[
           H(P)\otimes_S H(N)\longrightarrow H(P\otimes N)
\]
is an equivalence for $P=\one_\G$, hence for all
$P\in\thick(\one_\G)$. This proves (i) implies (ii).
Condition (ii) gives (iii) on taking $\cY=\cX^\op$.

Assume (iii). Under duality the diagonal is the identity of
$M$. We will factor this identity through a motive built from
the unit. Write $H(M)$ as a filtered colimit of perfect
$S$-modules. Tensor product and $\pi_0$ commute with filtered
colimits, so a lift of the diagonal comes from one such
module, say $H(P)$ with $P\in\thick(\one_\G)$ by
\eqref{gradedperf}. The map $H(P)\to H(M)$ comes from a
map $p\colon P\to M$, since
\[
             \homsp(P,M)\simeq\homsp_S(H(P),H(M))
\]
first for the unit and then for every such $P$. The lift
at this stage lies in
\[
 \pi_0\big(H(P)\otimes_S H(M^\vee)\big)
   \simeq\pi_0 H(P\otimes M^\vee)
   \simeq\pi_0\homsp(M,P).
\]
It therefore gives $i\colon M\to P$. By naturality its
image is $pi\simeq\id_M$. Thus $M$ is a retract of $P$.
\end{proof}

\subsection{Three exact sequences for the pullback}
Tensor \eqref{restrsquare} with $\G$ and put
$\N=\ker\tilde p_-$. An exact invariant sends zero to zero
and exact sequences of categories to cofiber sequences in
a stable category.

\begin{lemma}\label{three}
For every exact invariant $E$ the square \eqref{gradedpull}
becomes a pullback. There are fiber sequences
\begin{equation}\label{sequences}
\begin{array}{ccccc}
 E(\N)&\longrightarrow&E(\widetilde\D_-)&
          \xrightarrow{E(\tilde r_-)}&E(\widetilde{\cH}_-),\\
 E(\widetilde\T_+)&\longrightarrow&E(\widetilde\D_+)&
          \xrightarrow{E(\tilde q_+)}&E(\widetilde\PP_+),\\
 E(\N)&\longrightarrow&E(\W_\lambda)&\longrightarrow&E(\widetilde\PP_+).
\end{array}
\end{equation}
\end{lemma}
\begin{proof}
The maps $\tilde p_i$ are copies of $p_i$ indexed by weight.
They are localizations by Proposition~\ref{periodicinput}.
The two projections in \eqref{gradedpull} are therefore localizations
identifying the kernels of parallel arrows by
Lemma~\ref{lem:cover}. Thus $E$ identifies the fibers,
giving the pullback and the last row. In the minus square
of \eqref{restrsquare} tensored with $\G$, the vertical kernels are identified by
restriction. Hence this square too becomes a pullback,
which identifies the horizontal fibers and gives the
first row. The middle row is the defining quotient.
\end{proof}

Each $\widetilde\D_i$ has a finite semiorthogonal
decomposition into copies of $\G$ via the $P_s$.
An exact invariant takes such decompositions to direct
sums by the corresponding split exact sequences.
Consequently the three categories
\begin{equation}\label{threeterms}
                 \G,\qquad \widetilde{\cH}_-,\qquad\widetilde\T_+
\end{equation}
suffice to test vanishing of an exact invariant on
$\W_\lambda$. This particular choice of signs will let us
apply a single result to all three terms.

\subsection{The two algebras in the test}
Each category in \eqref{threeterms} is a finite sum of terms of the form
$\G\otimes_k\Perf(A)$ for $A$ equal to $k$, $k[u_{-a}]$
with $|u_{-a}|=2$, or $R_{+a}$ with cohomology $k\oplus k[-3]$.
All these algebras satisfy the following hypothesis,
as do their opposites and pairwise tensor products.

\begin{lemma}\label{Bl}
Let $A$ be a $k$-algebra with $H^0A=k$ via the unit and
$H^jA=0$ for $j<0$. Suppose all its cohomology groups are
free over $k=\ZZ$. Then $K(k)\to K(A)$ is an equivalence.
\end{lemma}
\begin{proof}
Apply Burklund and Levy \cite[Theorem~1.3 and Lemma~3.12]{BL}
to extension of scalars from $\Perf(k)$. The image generates.
The functor is fully faithful on the heart of finitely
generated abelian groups. Indeed for $Y$ in this heart the
cofiber of $Y\to Y\otimes_k A$ has cohomology in strictly
positive degrees by freeness. The space of maps to that
cofiber from an object of the heart is contractible. The
claim follows by adjunction.

This gives the connective equivalence and a bounded
$t$-structure with noetherian heart. The negative groups
vanish by \cite[Theorems~1.1 and 1.2]{AGH}.
\end{proof}

\begin{proposition}\label{comparison}
The relative motive of $\W_\lambda$ belongs to
$\thick(\one_\G)$ for every $\lambda\in k^\times$.
\end{proposition}
\begin{proof}
In each weight use Lemma~\ref{Bl}. Since $K$ preserves
direct sums, the free module inclusions from $\G$ into
each individual term of \eqref{threeterms} induce equivalences
on $K$.

The cofiber of the product \eqref{ext} is exact in each
variable separately by Corollary~\ref{gradeexact} and
localization for $K$-theory \cite{BGT}. To check the product
on $\W_\lambda,\W_\lambda^\op$ apply Lemma~\ref{three}
in each variable, taking opposites in the second.
The operation of taking opposites preserves exact sequences,
and $(\G\otimes_k\cY)^\op\simeq\G\otimes_k\cY^\op$
as $\G$-modules by reversing the weights.
It suffices to check pairs from \eqref{threeterms} with the
second member replaced by its opposite. Distributing over
sums, their relative tensor products have the form
$\G\otimes_k\Perf(A\otimes_k A'{}^\op)$. The same
free module inclusions now reduce \eqref{ext} to
$S\otimes_S S\to S$. In particular the diagonal lifts.
Use smoothness and properness from Proposition~\ref{periodicinput}
and apply Proposition~\ref{onepair}.
\end{proof}

\section{The motive of the pullback}\label{weightcalc}

We compute $K(\W_\lambda)$ as a module over $S=K(\G)$.
By Proposition~\ref{comparison} this will determine
$U_\G(\W_\lambda)$. There are two copies of $1-z$ in the
calculation. One comes from the equal Euler pairings on the minus side.
The other comes from the equal classes on the plus side. For the second we
must first match two lifts of the same class. This is the
purpose of $\lambda$.

\subsection{The two maps to be composed}
First work without weights. Write
\[
 \begin{gathered}
    R=K(k),\qquad Q=K(\cQ),\qquad j\colon R\to Q,\\
    E=K(\ker p_-),\qquad Y=K(\PP_+),
 \end{gathered}
\]
where $j$ is induced by the free periodic module $L_0$.
The two maps are
\begin{equation}\label{bmaps}
       \Omega Y\xrightarrow{\ \Omega K(p_+)\ }\Omega Q^{\oplus2}
                     \xrightarrow{\ \delta\ }E .
\end{equation}
Here $\Omega=\Sigma^{-1}$ and $\delta$ is the boundary of
the fiber sequence for $p_-$. To compute the pullback we will
insert the automorphism of the second periodic component
between these maps.

More precisely, $K(\widetilde{\cX})=S\otimes_R K(\cX)$ for
any $\cX$, since $\G$ is a direct sum of copies of $\Perf(k)$
and $K$ preserves direct sums. Write $(-)_S$ for extension to
$S$. In particular $\pi_* S=K_*(k)[z,z^{-1}]$. With this
notation put
\begin{equation}\label{bmapstwist}
  h_\lambda=\delta_S
       \circ\bigl(1\oplus z\,\Omega K(g_\lambda)_S\bigr)
       \circ\Omega K(p_+)_S\colon \Omega Y_S\longrightarrow E_S .
\end{equation}

\begin{lemma}\label{bcofiber}
There is an equivalence $K(\W_\lambda)\simeq\cofib(h_\lambda)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{three}, $K$ takes \eqref{gradedpull} to a
pullback. The projection to $Y_S$ has fiber $E_S$ and
boundary obtained by following the map from the plus side
by the boundary for the minus side. On the second component
the weight shift acts by $z$. Rotating the fiber sequence
gives the formula.
\end{proof}

\subsection{Integral coordinates from the two spherical objects}
Let $n_i$ be the length of the exceptional collection on side
$i$ and write $B_i=K(\D_i)\simeq R^{\oplus n_i}$. On $\pi_0 B_i$
put
\[
        a_i=[U_{i0}]=[U_{i1}],\qquad
        \ell_i(x)=\chi(U_{i0},x)=\chi(U_{i1},x).
\]
Both $a_i$ and $\ell_i$ are primitive. Indeed the coordinates
of $a_i$ obtained by mapping from the $P_s$ are all one,
and $\ell_i([P_s])=-1$ by \eqref{diagvector}. Also
$\ell_i(a_i)=0$ by orthogonality. Choose $c_i=-[P_0]$ and
extend $a_i$ to a basis of $\ker \ell_i$. With the other basis
vectors grouped in $B_i'$ we obtain
\begin{equation}\label{bbasis}
                     B_i=R c_i\oplus R a_i\oplus B_i',
          \qquad B_i'\simeq R^{\oplus(n_i-2)}.
\end{equation}
A basis of $\pi_0$ here specifies an equivalence of free
$R$-modules since $\pi_0 R=\ZZ$.

\begin{lemma}\label{rowsandcols}
There are a fiber sequence and a cofiber sequence of $R$-modules
\begin{align}
         E&\longrightarrow B_-\xrightarrow{\ (\ell_-,\ell_-)\ }R^{\oplus2},
                                                       \label{rowdef}\\
 R^{\oplus2}&\xrightarrow{\ (a_+,a_+)\ } B_+\longrightarrow Y .
                                                       \label{coldef}
\end{align}
The map out of $B_-$ sends $x$ to $(\ell_-(x),\ell_-(x))$.
The map into $B_+$ sends $(m,n)$ to $(m+n)a_+$.
\end{lemma}
\begin{proof}
Use the first two sequences of Lemma~\ref{three} without
weights. They use $K(\cH_-)$ and $K(\T_+)$ respectively.
Lemma~\ref{Bl} identifies each with $R^{\oplus2}$ using the
free modules of $k[u_{-a}]$ and $R_{+a}$. Formula~\eqref{diagvector}
computes the first map and the inclusions of the two spherical
objects compute the second.
\end{proof}

In \eqref{rowdef} the copy $R c_-$ maps isomorphically onto
the diagonal. In \eqref{coldef} the kernel of summation is
generated by $(1,-1)$. Thus we have splittings
\begin{equation}\label{EY}
 E\simeq \Omega R\oplus R a_-\oplus B_-',\qquad
 Y\simeq R c_+\oplus B_+'\oplus\Sigma R .
\end{equation}
In $E$ the notation $R a_-$ entails choosing a lift of $a_-$.
We will specify this lift below. In $Y$ choose the generator of
$\Sigma R$ with boundary $(1,-1)$ in \eqref{coldef}. We first
compute \eqref{bmapstwist} on the other summands of $\Omega Y_S$.

\begin{lemma}\label{firstcopy}
On $\Omega S c_+$ the map $h_\lambda$ is multiplication by
$1-z$ into $\Omega S\subset E_S$, with a choice of sign for
this last summand. On $\Omega(B_+')_S$ the map is zero.
\end{lemma}
\begin{proof}
The restriction squares \eqref{restrsquare} become cartesian
after applying $K$, since their vertical kernels agree.
On the minus side this is the square
\begin{equation}\label{minussq}
 \begin{array}{ccc}
     B_-&\longrightarrow&R^{\oplus2}\\
     \big\downarrow&&\big\downarrow{\scriptstyle j\oplus j}\\
     K(\PP_-)&\xrightarrow{K(p_-)}&Q^{\oplus2}.
 \end{array}
\end{equation}
Naturality identifies $\delta\circ\Omega(j\oplus j)$ with
the boundary of \eqref{rowdef}. In \eqref{EY} it takes the
difference of the two coordinates into $\Omega R$.

On the plus side the composite $B_+\to Y\to Q^{\oplus2}$
is $x\mapsto(j\ell_+(x),j\ell_+(x))$ by \eqref{diagvector}.
The functor $g_\lambda$ preserves the free line, so after
inserting the twist the column on $c_+$ is $(j,zj)$.
Taking the difference proves the lemma.
\end{proof}

\subsection{A loop in the periodic category}
To treat the remaining summand we need one fact about the
group $K_1(\cQ)$. For each $i,a$ write
\[
        \partial_{ia}\colon \pi_1 Q\longrightarrow K_0(\T_{ia})
\]
for the localization boundary of
$\T_{ia}\to\cH_{ia}\to\cQ$. Write $e_{ia}$ for the free
$R_{ia}$-module class. For $i=+$ it generates $K_0(\T_{ia})=\ZZ$
by Lemma~\ref{Bl}.

\begin{lemma}\label{periodloop}
There is a class $\gamma\in\pi_1 Q$ for which
\[
 \partial_{ia}(\gamma)=\varepsilon_i e_{ia},\qquad
 K(g_\lambda)(\gamma)=\gamma+j_*[\lambda],
 \qquad \varepsilon_i\in\{1,-1\}.
\]
The sign depends only on the side. Every $x\in\pi_1 Q$
satisfying $\partial_{+a}(x)=e_{+a}$ has the form
\[
                       x=\varepsilon_+\gamma+j_*c,
                         \qquad c\in K_1(k).
\]
\end{lemma}
\begin{proof}
Multiplication by $\beta$ gives an equivalence
$L_0\to L_0[2]$. It gives a path in the $K$-theory space.
A second path between these points comes from additivity
for the two suspension sequences. Follow the first path and
return along the second to define $\gamma$.

For $i=-$ lift the equivalence to multiplication by $u_{-a}$
from $k[u_{-a}]$ to $k[u_{-a}][2]$. For $i=+$ lift its inverse
to multiplication by $u_{+a}$ from $k[u_{+a}][2]$ to $k[u_{+a}]$.
By \eqref{eq:residue} the cofibers of these two lifts are
$R_{-a}[1]$ and $R_{+a}[3]$, respectively. In fact the
connecting map $u_{ia}\colon\kappa_{ia}\to\kappa_{ia}[1-d_i]$
has cofiber $R_{ia}[1]$, and on the plus side we have shifted
this map by two.

For clarity, if a map $v\colon A\to B$ lifts an equivalence
in a quotient, additivity gives a path from $[B]-[A]$ to
$[\cofib(v)]$. In the quotient the cofiber is zero, so this
is the path of the equivalence, translated to the origin.
Comparing with any path from $[B]-[A]$ to zero that already
lifts gives the class of $\cofib(v)$ in the fiber, up to the
orientation of the loop. This computes the localization
boundary. Here the suspension path lifts on both sides.
We used the inverse equivalence on the plus side, and all
choices of direction are the same for $a=0,1$.

Replacing $\beta$ by $\lambda\beta$ adds the loop of scalar
multiplication on $L_0[2]$, of class $j_*[\lambda]$.
Finally $x-\varepsilon_+\gamma$ lifts to $K_1(\cH_{+a})$ by
localization. The algebra $k[u_{+a}]$ is connective with
$\pi_0=k$ since $|u_{+a}|=-2$ cohomologically.
Thus the free module gives $K_1(k)\simeq K_1(\cH_{+a})$
by \cite[Corollary~4]{Lower}.
\end{proof}

\subsection{Making two lifts agree before shifting weights}
Choose $y\in\pi_1Y$ with boundary $(1,-1)$ in \eqref{coldef}.
This is our choice of the suspension summand in \eqref{EY}.
Naturality for the plus square sends $y$ under $K(p_+)$ to
\[
                 (x_0,-x_1)\in\pi_1 Q^{\oplus2},
                  \qquad \partial_{+a}(x_a)=e_{+a}.
\]
On the generator specified by $y$, the map $h_\lambda$ has
value $b_0-z b_1(\lambda)$, where in $\pi_0 E$ we put
\[
           b_0=\delta_*(x_0,0),\qquad
           b_1(\lambda)=\delta_*(0,K(g_\lambda)(x_1)).
\]

\begin{lemma}\label{liftmatch}
With the periodic coordinates fixed, there is a unique
$\lambda_0\in k^\times$ such that $b_0=b_1(\lambda_0)$.
It is independent of the choice of $y$. The common image
of the two classes in $\pi_0 B_-$ is $\pm a_-$.
\end{lemma}
\begin{proof}
In \eqref{minussq} the composite $\pi_1 Q^{\oplus2}\to\pi_0 E
\to\pi_0 B_-$ is, up to a common sign, the vertical boundary
followed by the inclusion of the vertical kernel into $B_-$.
Indeed in the description $B_-\simeq K(\PP_-)\times_{Q^{\oplus2}}
R^{\oplus2}$ both procedures give zero in both coordinates
with the specified loop as the identification. Reversing the
loop changes the sign. By Lemma~\ref{periodloop} both $x_a$
therefore give the same image $\pm a_-$. Scalars from $j$
have zero vertical boundary.

The kernel of $\pi_0 E\to\pi_0 B_-$ is $\pi_1 R=K_1(k)$ by
\eqref{rowdef} and \eqref{EY}. The map
$c\mapsto\delta_*(0,j_*c)$ identifies $K_1(k)$ with this kernel
by the difference formula in Lemma~\ref{firstcopy}.
Lemma~\ref{periodloop} gives
\[
          b_1(\lambda)-b_1(1)
                        =\varepsilon_+\delta_*(0,j_*[\lambda]).
\]
Since $k^\times=\{1,-1\}\to K_1(\ZZ)$ is an isomorphism, exactly one
$\lambda_0$ gives $b_0-b_1(1)$ on the right.

Finally any two choices of $y$ differ by a class from $\pi_1B_+$.
Its image in $\pi_1 Q^{\oplus2}$ is $(j_*c,j_*c)$ for some
$c\in K_1(k)$ by \eqref{diagvector}. Thus $b_0$ changes by
$\delta_*(j_*c,0)$ and $b_1(\lambda)$ by
$-\delta_*(0,j_*c)$. These are equal since $\delta$ kills
the diagonal from $R$.
\end{proof}

\clearpage
\begin{proof}[Proof of Theorem~\ref{universal}]
Choose $\lambda_0$ by Lemma~\ref{liftmatch} and use $b_0$
as the lift of $\pm a_-$ in \eqref{EY}.
After the weight shift the last summand of $\Omega Y_S$,
a single copy of $S$, maps to
\[
                     b_0-z b_1(\lambda_0)=(1-z)b_0 .
\]
Together with Lemma~\ref{firstcopy} this determines the map
up to homotopy. Indeed every source summand is a shift of
a free $S$-module, so its map is specified by the image of
each generator in the corresponding homotopy group. In the indicated coordinates
its only nonzero blocks are
\[
      \Omega S c_+\xrightarrow{\ 1-z\ }\Omega S,\qquad
                         S\xrightarrow{\ 1-z\ }S b_0 .
\]
Taking cofibers as in Lemma~\ref{bcofiber} gives
\[
       K(\W_{\lambda_0})\simeq
            S^{\oplus b}\oplus S/(1-z)\oplus\Sigma^{-1}(S/(1-z)),
               \qquad b=n_-+n_+-4,
\]
where $S/(1-z)$ denotes the cofiber of multiplication by
$1-z$ on $S$. The free summands come from $B_-'$ and $B_+'$.
Proposition~\ref{comparison} and \eqref{gradedperf} give the
same decomposition in motives. Thus $\W=\W_{\lambda_0}$ has
the required properties. We may choose both exceptional
collections sufficiently long to have $b>0$, since the
filtration index $N$ in Lemma~\ref{liftmap} can be increased.
\end{proof}

We can now see why the choice of $\lambda$ matters.

\begin{proposition}\label{necessity}
For the fixed diagram of Construction~\ref{buildgraded},
$N_z$ is a summand of $U_\G(\W_\lambda)$ if and only if
$\lambda=\lambda_0$.
\end{proposition}
\begin{proof}
Forget weights as in Example~\ref{forgetexample}. By
Proposition~\ref{periodicinput} the resulting category is
$\C_\lambda$. The map \eqref{bmapstwist} now has $z=1$,
so the first block vanishes. By Lemma~\ref{liftmatch} the
only remaining entry is
$b_0-b_1(\lambda)$, which in $\pi_1R$ is
$a=[\lambda/\lambda_0]$ up to sign. Hence
\[
 K(\C_\lambda)\simeq R^{\oplus(b+2)}\oplus
                 \cofib(R\xrightarrow{\,a\,}\Omega R).
\]
If $N_z$ splits off, so does $\Sigma R$ here.
Let $q\colon K(\C_\lambda)\to\Sigma R$ be the cofiber
boundary, extended by zero. Since $R$ is connective, every
$R$-linear map to $\Sigma R$ factors through $q$.
A retraction would give $mqi=1$ with $i$ the inclusion and
$m\in\pi_0\homsp_R(\Sigma R,\Sigma R)=\ZZ$. Then $qi$ is a
unit, so $q$ admits a section. This forces $a=0$, hence
$\lambda=\lambda_0$. The converse was just proved.
\end{proof}

\section{Perfect modules and the role of summands}\label{kkmodules}

We return to an arbitrary commutative ring $k$.
Here is a consequence of Theorem~\ref{closure} in which
the maps need not be matrices of integers. For example
an element of $K_i(k)$ is a map $\Sigma^i\one\to\one$.
Theorem~\ref{closure} lets us take its cofiber, take a
map out of that cofiber, and repeat.

\begin{lemma}\label{monogenic}
The equivalence \eqref{unitperf} for $\E=\Perf(k)$ is
symmetric monoidal. On this subcategory extension of scalars
to a commutative $k$-algebra $k'$ corresponds to extension
of modules along $K(k)\to K(k')$.
\end{lemma}
\begin{proof}
The product and scalar extension maps are equivalences on
the unit. Both assertions extend to finite stable operations
and retracts in each variable, using \cite[Theorems~5.17--5.18]{HSS}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{perfectall}]
By \eqref{unitperf} applied to $\E=\Perf(k)$, maps from $\one$
give an equivalence
\[
            \thick(\one)\iso\Perf(K(k)).
\]
Consider the objects of $\thick(\one)$ which are summands of
some $M_\A\in\thick(\one)$ with $\A$ smooth proper.
These include $\one$ and are closed under retracts. They are
closed under cofibers by the last assertion of
Theorem~\ref{closure}, extending a map by zero as in
Corollary~\ref{thickness}. Duality preserves $\thick(\one)$,
so the same proof gives desuspensions. Thus we obtain all of
$\thick(\one)$. Under the displayed equivalence $M_\A$ goes
to $K(\A)$.
\end{proof}

\begin{corollary}\label{heightone}
If $M_\A\in\thick(\one)$, then for every small $k$-linear
category $\B$ and every prime $\ell$ the exterior product
\[
 L_1K(\A)\otimes_{L_1K(k)} L_1K(\B)
                   \longrightarrow L_1K(\A\otimes_k\B)
\]
is an equivalence in the $K(1)$-local category at $\ell$.
Here $L_1=L_{K(1)}$ and the tensor product is taken in that
local category.
\end{corollary}
\begin{proof}
Before localization the product is an equivalence for the
unit in the first variable, hence for all of $\thick(\one)$
by exactness. Localization into the local category is
symmetric monoidal and preserves colimits, hence preserves
relative tensor products.
\end{proof}

This explains a limitation of starting from the unit.
All subsequent constructions using Theorem~\ref{closure}
with both inputs in $\thick(\one)$ satisfy the same product
formula.

\subsection{Why a summand is necessary}
\begin{proposition}\label{summand}
If $\A$ is smooth proper over a field $k$ and
$U(\A)\simeq\Sigma^r\one$ for some integer $r$, then $r=0$.
\end{proposition}
\begin{proof}
Taking opposite categories preserves filtered colimits and
exact sequences. By the universal property of localizing
motives \cite[Theorem~5.17]{HSS} it induces an exact functor
$O$ with $O(M_\A)=M_{\A^\op}$. It fixes $\one$ and preserves
suspensions. For $\A$ smooth proper, duality also identifies
$M_{\A^\op}$ with $M_\A^\vee$. Consequently
\[
 \Sigma^r\one\simeq O(\Sigma^r\one)\simeq
      M_{\A^\op}\simeq M_\A^\vee\simeq\Sigma^{-r}\one .
\]
Mapping from $\one$ gives $\Sigma^r K(k)\simeq\Sigma^{-r}K(k)$.
The lowest nonzero homotopy groups occur in degrees $r$ and
$-r$ since $K(k)$ is connective and $K_0(k)=\ZZ$. Hence $r=0$.
\end{proof}

In particular the summand $\Sigma\one$ in
Example~\ref{forgetexample} cannot be the entire motive of
a smooth proper category. By \eqref{unitperf} the same
obstruction applies to realizing $\Sigma K(k)$ as the entire
$K$-theory when $M_\A\in\thick(\one)$. This last hypothesis
is used to recover the motive from $K$-theory.

\subsection{Realizing a class and its dual}\label{inputs}
For the applications, we specify one choice of the map $f$
in Theorem~\ref{closure}. To allow a parameter ring we
write $R$ for the base ring, $U_R$ for its localizing
invariant and $\one_R=U_R(\Perf(R))$. We often omit the
subscript from the unit. For a motive $M$ write
$K(M)=\homsp(\one_R,M)$.

\begin{construction}\label{engine}
For $i>0$ and $u\in K_i(R)$ put
\[
   N_u=\cofib(\Sigma^i\one\xrightarrow{u}\one),\qquad
   P_u=N_u^\vee=\fib(\one\xrightarrow{u^\vee}\Sigma^{-i}\one).
\]
We construct one category $\A_R(u)$ with all three summands
\begin{equation}\label{usummands}
         N_u,\qquad P_u,\qquad \Sigma^{-1}N_u .
\end{equation}
Take $\A=\B=\C_R^{\otimes_R i}$. By \eqref{mainsplit}, $M_\A$
has distinct summands $\Sigma^i\one,\one,\Sigma^{-i}\one$.
In Theorem~\ref{closure} use the map with entries $u$
from the first to the second and $u^\vee$ from the second to
the third, zero elsewhere. Its cofiber has $N_u$ and $\Sigma P_u$
as summands, since these two entries occupy different rows
and different columns. Set $\A_R(u)=\D_f$.
\end{construction}

The full motive $M_{\A_R(u)}$ belongs to $\thick(\one_R)$.
The splittings are integral. They persist after
every change of scalars, by Lemma~\ref{monogenic}. In particular
for each field $L$ over $R$,
\[
         K_{-1}(\A_R(u)_L)\ \supseteq\
           K_0(N_{u_L})=K_0(L)=\ZZ
\]
as a direct summand, by connectivity of $K(L)$. This proves
nongeometricity over every such $L$.
\section{Weil purity and Parshin vanishing over finite fields}\label{realizations}

We now take $k=\mathbb F_q$ of characteristic $p$.
Write $\C=\C_k$ for the smooth proper category of \eqref{mainsplit}
and $L=W(k)[1/p]$. To compute the Frobenius eigenvalues on
$T_j(\C)=\pi_j\TP(\C)[1/p]$, we must carry the splitting through
the cyclotomic structure.

\begin{lemma}\label{frobenius}
An equivalence of integral localizing motives with a finite
sum of shifts of $\one$ gives the corresponding decomposition
of $T_*$ with $q$-power Frobenius, at least after restriction
of scalars to $\QQ_p$.
\end{lemma}
\begin{proof}
Apply $\THH$ with values in cyclotomic spectra. It factors
through integral localizing motives since it is a finitary
localizing invariant. Indeed the underlying spectrum has
these properties \cite[Proposition~10.2]{BGT}, and the
forgetful functor from cyclotomic spectra is conservative,
exact and preserves colimits \cite[Corollary~II.1.7]{NS}.
Use \cite[Theorem~5.17]{HSS}.

Thus the splitting holds on cyclotomic spectra. For a finite
sum of suspensions of $\THH(k)$ the two natural maps
\[
       \TC^-[1/p]\ \overset{\rm can}{\underset{\varphi_p}
                                {\rightrightarrows}}\ \TP[1/p]
\]
are equivalences, using $p$-complete theories before inverting
$p$. Indeed this holds for the field and passes to finite
sums and shifts by exactness. The spectra in question are
bounded below before applying these constructions to $\THH$.
The action of $(\varphi_p\,{\rm can}^{-1})^{[k:\mathbb F_p]}$
is therefore carried along by the same splitting. For the
comparison and coefficient calculation see
\cite[Theorem~3.3, Example~4.5 and Proposition~4.7]{AMN}
and \cite[\S6]{W}. The maps are $\QQ_p$-linear after
inverting $p$, since before inverting $p$ the maps on
homotopy groups of the $p$-complete theories respect
$\ZZ_p$-scalars.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{finite}]
The coefficient ring is $T_*(k)=L[v^{\pm1}]$ with
$|v|=-2$ and $F(v)=qv$ \cite[(6.6)]{W}. In degree $-1$,
the suspended copy of the unit contributes $T_{-2}(k)$
and the desuspended copy contributes $T_0(k)$. They have
eigenvalues $q$ and $1$. Multiplication by $v^{-1}$ carries
this pair to $1$ and $q^{-1}$ in degree $1$. By Lemma~\ref{frobenius} each
eigenvalue has multiplicity $[L:\QQ_p]$ over $\QQ_p$.
The eigenspaces are $L$-linear since the $q$-power Frobenius
is $L$-linear, hence each has dimension one over $L$.
In the tensor square the two shifts by $2$ and $-2$ contribute
$T_{-2}(k)$ and $T_2(k)$ to degree zero. These give $q$ and
$q^{-1}$. All these eigenvalues are units at auxiliary primes
$\ell\ne p$, so the separate $\ell$-adic absolute value
condition of \cite[p.~3]{W} still holds.

Finally the positive $K$-groups of a finite field are finite
\cite{Qf}. Taking $K_1$ in \eqref{coefficient} with
$\B=\Perf(k)$ leaves precisely $K_0(k)_\QQ=\QQ$ after
tensoring with $\QQ$.
\end{proof}

\begin{corollary}\label{alln}
For each $n\ge1$ the same category over a finite field satisfies
\[
     K_n(\C^{\otimes n})_\QQ\simeq\QQ,\qquad
     K_{-n}(\C^{\otimes n})\simeq\ZZ,\qquad
     K_i(\C^{\otimes n})=0\quad(i<-n).
\]
\end{corollary}
\begin{proof}
In the $n$-th tensor power of \eqref{mainsplit} the two
extreme shifts each occur exactly once. Apply the field
calculation again.
\end{proof}

\section{Three forms of the Tate conjecture}\label{tate}

There is a second consequence of the class in $K_1$ of
Theorem~\ref{finite}. We will see why the auxiliary-prime
Tate conjecture detects it, although the characteristic-$p$
and strong Tate conjectures both hold in this example.

\subsection{The group in the auxiliary-prime conjecture}
Let $k=\mathbb F_q$ have characteristic $p$. Put
$k_n=\mathbb F_{q^n}$ and $\A_n=\A\otimes_k\Perf(k_n)$.
Fix a prime $\ell\ne p$ and let $P_\ell=\QQ_\ell/\ZZ_\ell$.
For an abelian group $G$ write
$\mathsf T_\ell G=\Hom_{\ZZ}(P_\ell,G)$.
Tabuada's conjecture $T^\ell_{\rm nc}(\A)$
\cite[\S2.6]{Survey} predicts that
\begin{equation}\label{tategroup}
       \mathsf T_\ell\pi_{-1} L_{KU}K(\A_n)=0\qquad(n\ge1),
\end{equation}
where $L_{KU}$ is localization with respect to periodic
complex $K$-theory. Completion at $\ell$ must be taken into
account separately.

\begin{lemma}\label{fracture}
Let $Y$ be a spectrum with $\pi_0\widehat Y$ and
$\pi_{-1}\widehat Y$ finitely generated over $\ZZ_\ell$,
where $\widehat Y$ denotes derived $\ell$-completion. Put
\[
 V=\pi_0\widehat Y[1/\ell],\qquad
 V_0=\operatorname{span}_{\QQ_\ell}\operatorname{im}
                              (\pi_0Y\longrightarrow V).
\]
Then $\mathsf T_\ell\pi_{-1}Y$ is free over $\ZZ_\ell$
of rank $\dim_{\QQ_\ell}(V/V_0)$.
\end{lemma}
\begin{proof}
The arithmetic square with corners $Y,\widehat Y,Y[1/\ell]$
and $\widehat Y[1/\ell]$ is a pullback, since the fiber of
completion has invertible multiplication by $\ell$.
Write $\Lambda\subset V$ for the image of $\pi_0\widehat Y$.
The homotopy sequence gives
\[
  0\longrightarrow V/(\Lambda+\operatorname{im}(\pi_0Y[1/\ell]))
    \longrightarrow \pi_{-1}Y
    \longrightarrow \pi_{-1}\widehat Y\oplus\pi_{-1}Y[1/\ell].
\]
The rightmost group receives no nonzero map from $P_\ell$.
The subgroup $\operatorname{im}(\pi_0Y[1/\ell])$ is dense
in $V_0$ since $\ZZ[1/\ell]$ is dense in $\QQ_\ell$.
As $\Lambda$ is an open lattice, we can replace this
subgroup by $V_0$ in the quotient. The image of $\Lambda$
in $V/V_0$ is a full lattice, so the quotient is a direct sum
of $\dim(V/V_0)$ copies of $P_\ell$. Use
$\End_{\ZZ}(P_\ell)=\ZZ_\ell$.
\end{proof}

\begin{lemma}\label{finitefieldK}
For any spectrum $B$ the $\ell$-completion of $L_{KU}B$
is $L_1 B$ with $L_1=L_{K(1)}$ at $\ell$. For a finite field
$k$ of characteristic different from $\ell$ the groups of
$L_1 K(k)$ are finitely generated over $\ZZ_\ell$. After
inverting $\ell$ they are $\QQ_\ell$ in degrees $0,-1$
and zero elsewhere.
\end{lemma}
\begin{proof}
The spectrum $KU/\ell$ has the Bousfield class of $K(1)$
by the Adams splitting \cite[p.~6]{Zh}. For $Y=L_{KU}B$
the composite $B\to Y\to\widehat Y$ is a $KU/\ell$-equivalence.
If $KU/\ell\otimes D=0$, then $D/\ell$ is $KU$-acyclic,
so multiplication by $\ell$ on the spectrum of maps from
$D$ to $Y$ is invertible. Thus $D$ has no maps to any
$Y/\ell^a$ or to their limit. This proves the localization
assertion.

For the second assertion use the cyclotomic description of
\'etale $K(1)$-local $K$-theory \cite[Theorem~3.9]{BCM}.
Over $k$ the descent groups modulo $\ell^a$ are
$H^s(k,\ZZ/\ell^a(j))$ in total degree $2j-s$.
Only $s=0,1$ occur. These groups are finite, so passing to
the inverse limit gives no derived limit term. Taking
invariants and coinvariants for Frobenius on $\ZZ_\ell(j)$
gives
\[
 \pi_{2j}L_1 K(k)=\ker(q^j-1\colon\ZZ_\ell\to\ZZ_\ell),
 \qquad
 \pi_{2j-1}L_1 K(k)=\ZZ_\ell/(q^j-1).
\]
The unit generates degree zero. This proves the lemma.
\end{proof}

\begin{theorem}\label{taterank}
Suppose $M_\A\in\thick(\one)$ over a finite field. For every
$\ell\ne p$ and every $n\ge1$ the group on the left of
\eqref{tategroup} is free over $\ZZ_\ell$ of rank
\[
                         \dim_\QQ K_1(\A)_\QQ .
\]
\end{theorem}
\begin{proof}
Write $R=K(k)$ and $P=K(\A)$, a perfect $R$-module by
Lemma~\ref{monogenic}. Put $R_n=K(k_n)$. Then
\[
 K(\A_n)\simeq P\otimes_R R_n,\qquad
 L_1 K(\A_n)\simeq P\otimes_R L_1 R_n.
\]
For the second equivalence, the map to the right is a
localization equivalence with local target. Both properties
hold on $P=R$ and persist under finite constructions and
retracts. Thus the completed groups are finitely generated
by Lemma~\ref{finitefieldK}.

Use Lemma~\ref{fracture} with $Y=L_{KU}K(\A_n)$.
Localization at $KU$ is a rational equivalence, since
$KU_\QQ$ contains a rational sphere as summand.
By Quillen's calculation \cite{Qf} both $R$ and $R_n$
rationalize to $H\QQ$. Thus rationalizing the two formulas
and using Lemma~\ref{finitefieldK} gives
\[
 V\simeq (K_0(\A)_\QQ\otimes_\QQ\QQ_\ell)
                          \oplus(K_1(\A)_\QQ\otimes_\QQ\QQ_\ell).
\]
The first term is $V_0$, since the comparison is induced
by the unit $R_n\to L_1R_n$. The second term comes from
degree $-1$ of the localized field. This proves the formula.
\end{proof}

\subsection{The characteristic-prime and strong forms}
For comparison, $T^p_{\rm nc}$ asks for surjectivity of
$K_0(\A)\otimes L\to T_0(\A)^{F=1}$ with $L=W(k)[1/p]$.
The strong form asks that the multiplicity of the eigenvalue
one on $T_0(\A)$ equal the rational dimension of numerical
$K_0$ \cite[\S\S2.7--2.8]{Survey}, \cite[Remark~1.15]{W}.
Numerical $K_0$ is the quotient by the radical of the Euler
pairing.

\begin{proof}[Proof of Theorem~\ref{tateintro}]
Theorem~\ref{taterank} applies to $\C$ by \eqref{mainsplit},
and $K_1(\C)_\QQ=\QQ$ by Theorem~\ref{finite}. This gives
$\ZZ_\ell$ at every level.
In degree zero the only rational contributions to $K$-theory
are the $r$ unshifted units. Their projections pair with
their inclusions by the identity matrix. This is a numerical
test, since maps from $M_\C$ to $\one$ are classes in
$K_0(\C^\op)$ by \eqref{motmap}, and composition with maps
from $\one$ is the Euler pairing. Thus numerical $K_0$ has
dimension $r$.

By Lemma~\ref{frobenius} the space $T_0(\C)$ has dimension
$r$ over $L$ and $F=1$ there. The inclusions of the units
give a basis by applying $T_0$ to their split projections.
Indeed all these maps between smooth proper motives are
classes of functors, as in Lemma~\ref{actual}, and
hence act $L$-linearly. The cycle map sends the $r$ classes
to precisely these vectors by naturality. This proves both
remaining assertions.
\end{proof}

\subsection{Which finite-field tests can detect these motives?}
The suspension example is part of a simple classification
over a finite field. It also explains why building more
cofibers from the unit alone cannot yield a counterexample
to either of the last two Tate statements.

\begin{proposition}\label{finiteclass}
Let $\A$ be smooth proper over $\mathbb F_q$ with
$M_\A\in\thick(\one)$. The multiplicities
$m_i=\dim_\QQ K_i(\A)_\QQ$ are finite, vanish for $|i|\gg0$
and satisfy $m_i=m_{-i}$. The following conditions are
equivalent.
\begin{enumerate}
\item $K_i(\A)_\QQ=0$ for $i>0$.
\item $M_{\A,\QQ}\simeq\one_\QQ^{\oplus m_0}$.
\item The even Frobenius eigenvalues have complex absolute
value one, and those in degree $-1$ have absolute value
$\sqrt q$.
\end{enumerate}
Independently of these conditions, $T^p_{\rm nc}$ and
strong Tate hold. All Frobenius eigenvalues are units at the
auxiliary primes. Rational $K_0$ has zero numerical radical,
as predicted by $B_{\rm nc}$ \cite[\S2.4]{Survey}.
\end{proposition}
\begin{proof}
Lemma~\ref{monogenic} and $K(k)_\QQ=H\QQ$ give
\[
              M_{\A,\QQ}\simeq
                    \bigoplus_i(\Sigma^i\one_\QQ)^{\oplus m_i}.
\]
Applying opposites and duality as in Proposition~\ref{summand}
gives $m_i=m_{-i}$. This proves the equivalence of (i)
and (ii).

The realization $T_j$ is rational and additive, so it respects
this rational splitting. More explicitly, the integral
summands before rationalization lie in $\thick(\one)$.
By \eqref{unitperf} maps between them rationalize by tensoring
the groups of maps with $\QQ$. Thus the rational isomorphisms
act on $T_j$ by clearing denominators. By the coefficient
calculation of Section~\ref{realizations}, a shift $i$
contributes to degree $j$ when $i\equiv j\bmod 2$, with
eigenvalue $q^{(i-j)/2}$. This proves the equivalence with
(iii) and the assertion at auxiliary primes.

Only the unshifted units contribute to rational $K_0$ and
to the generalized eigenspace for one on $T_0$. Their
inclusions and projections give dual bases for the Euler
pairing. Their cycle classes give a basis of the fixed
space, by the proof of Theorem~\ref{tateintro} with rational
coefficients. This gives the remaining assertions.
\end{proof}

\section{The standard conjectures and tensor nilpotence}\label{standard}

We return to a perfect field $k$ of arbitrary characteristic.
Using Theorem~\ref{closure} we can test the standard
conjectures on the cofiber of a single class in the
$K$-theory of $k$. We will use a unit of infinite order for
two conjectures and a product of two units for all four.

\subsection{Correspondences and their realizations}
Write $M_\A=U_k(\A)$. In this section we take degree-zero
maps of motives with rational coefficients, so
\begin{equation}\label{chowhom}
      \Hom(M_\A,M_\B)=K_0(\A^\op\otimes\B)_\QQ
                            \qquad(\A,\B\text{ smooth proper}).
\end{equation}
Composition is convolution of kernels by duality.
These are the morphisms of rational noncommutative Chow
motives \cite[\S2.1]{Survey}. We can work in rational
localizing motives, since \eqref{motmap} on these compact
sources rationalizes to \eqref{chowhom}.

We use the following even and odd realizations $H_\pm$ over
a field $L$ of characteristic zero.
\[
\begin{array}{c|cc}
 & H_\pm & L\\ \hline
 \operatorname{char}(k)=0 &
       \HP_\pm & k\\
 \operatorname{char}(k)=p>0 &
       \TP_\pm[1/p] & W(k)[1/p].
\end{array}
\]
Here $\HP$ is periodic cyclic homology over $k$, and the
two parities refer to homotopy degrees zero and one.
We use the symmetric monoidal realizations on smooth proper
motives of \cite[\S2.1]{Survey}. They send the unit to
one even line. They also give long exact sequences on
cofiber sequences of the underlying localizing motives.
Indeed for $\HP$ apply the circle Tate construction to
Hochschild homology with its circle action
\cite[Corollary~6.11]{HSS}. For $\TP$ use the exact
construction of Lemma~\ref{frobenius}. These descriptions
agree on the maps in \eqref{chowhom} by Lemma~\ref{actual}
and additivity.

\begin{definition}\label{stddefs}
For a smooth proper category $\A$ consider the following
conjectures \cite[\S\S2.1--2.3 and 2.10]{Survey}.
\begin{enumerate}
\item $C^+_{\rm nc}(\A)$ asserts that projection to the
even part of $H_\pm(\A)$ comes from an endomorphism of
$M_\A$ in \eqref{chowhom}.
\item $D_{\rm nc}(\A)$ identifies the kernel of
$K_0(\A)_\QQ\to H_+(\A)$ with the radical of the Euler
pairing. These are the homologically and numerically trivial
classes, respectively.
\item $V_{\rm nc}(\A)$ asserts that every numerically trivial
class $\alpha$ has $\alpha^{\otimes m}=0$ in
$K_0(\A^{\otimes m})_\QQ$ for some $m>0$.
\item $K_{\rm nc}(\A)$ asserts that the rational
noncommutative Chow motive is Kimura-finite. This means
it is a sum of an object with some exterior power zero
and one with some symmetric power zero.
\end{enumerate}
\end{definition}

\begin{lemma}\label{eulertrace}
A class $\alpha\colon\one\to M_\A$ is numerically trivial
if and only if $t\alpha=0$ for all $t\colon M_\A\to\one$.
It is homologically trivial if and only if $H_\pm(\alpha)=0$.
\end{lemma}
\begin{proof}
By \eqref{chowhom} the tests $t$ are the classes of
$K_0(\A^\op)_\QQ$. An object $x^\op$ evaluates on $y$ by
the morphism $k$-module $\Hom_\A(x,y)$, giving the Euler
pairing $\chi(x,y)=\sum_i(-1)^i\dim_k H^i\Hom_\A(x,y)$.
The realization of $\alpha$ sends the generator of the
even line to its cycle class.
\end{proof}

\subsection{A two-term cofiber}
Take $i>0$ and an integral class
\[
           u\in K_i(k)=\pi_0\homsp_{\Mot_k}(\Sigma^i\one,\one).
\]
Suppose $u$ is nonzero rationally and acts by zero on the
realization. Form the integral cofiber sequence
\begin{equation}\label{twoterms}
     \Sigma^i\one\xrightarrow{u}\one\xrightarrow{j}N_u
                                \xrightarrow{\partial}\Sigma^{i+1}\one.
\end{equation}
The map $H_\pm(j)$ is injective and $H_\pm(\partial)$ is
surjective. By Construction~\ref{engine}, $N_u$ occurs as a direct summand
of a smooth proper motive in $\thick(\one)$.

\begin{proposition}\label{notD}
If $M_\A$ for $\A$ smooth proper contains $N_u$ as a
summand, then $D_{\rm nc}$ and $V_{\rm nc}$ fail for $\A$.
\end{proposition}
\begin{proof}
Use the class
$\alpha\colon\one\xrightarrow{j}N_u\to M_\A$ given by the
inclusion of the summand. For every $t\colon M_\A\to\one$
the scalar $t\alpha\in\QQ$ satisfies
\[
                          (t\alpha) u=0.
\]
It is therefore zero. By Lemma~\ref{eulertrace} the class
is numerically trivial. Its realization is nonzero by
injectivity of $H_\pm(j)$. All its positive tensor powers
have nonzero realization by symmetric monoidality.
\end{proof}

\begin{lemma}\label{scalar}
Suppose $i$ is even. On $H_\pm(N_u)$ every rational
endomorphism of $N_u$ acts by the same scalar on its even
and odd lines.
\end{lemma}
\begin{proof}
Let $q$ be the endomorphism. Since
$\pi_0\homsp(\one,\Sigma^{i+1}\one)=K_{-i-1}(k)=0$,
$qj$ lifts along $j$ to a scalar $b$ on $\one$.
Taking fibers gives a scalar $a$ on $\Sigma^i\one$ and a
map of cofiber sequences
\[
\begin{array}{ccccccc}
 \Sigma^i\one&\xrightarrow{u}&\one&\xrightarrow{j}&N_u&
                           \xrightarrow{\partial}&\Sigma^{i+1}\one\\
 {\scriptstyle a}\big\downarrow&&{\scriptstyle b}\big\downarrow&&
 {\scriptstyle q}\big\downarrow&&{\scriptstyle\Sigma a}\big\downarrow\\
 \Sigma^i\one&\xrightarrow{u}&\one&\xrightarrow{j}&N_u&
                           \xrightarrow{\partial}&\Sigma^{i+1}\one .
\end{array}
\]
We have $bu=ua$, so $a=b$ since $u$ is rationally nonzero.
The even line is the image of $j$ and the odd line maps
isomorphically under $\partial$ to the realization of the
last term. Their two scalars are $b$ and $a$.
\end{proof}

\begin{proposition}\label{parity}
For $i$ even, if $N_u$ is a summand of $M_\A$ for $\A$
smooth proper, then $C^+_{\rm nc}$ and $K_{\rm nc}$ fail for
$\A$. Moreover the integral projector onto $N_u$ gives
a nonzero numerically trivial idempotent in
$K_0(\A^\op\otimes\A)_\QQ$ under convolution.
\end{proposition}
\begin{proof}
An even projector would restrict, by inclusion and projection,
to an endomorphism acting by $1$ and $0$ on the two lines.
This contradicts Lemma~\ref{scalar}. A Kimura decomposition
would give such a projector. Indeed a summand with a vanishing
exterior power is purely even after realization, since every
exterior power of an odd line is nonzero. A summand with a
vanishing symmetric power is likewise purely odd.

Let $e$ be the projector onto $N_u$. For every correspondence
$h$ on $\A$, cyclic invariance of trace gives
\[
       \operatorname{tr}(he)
       =\operatorname{str}\big(H_\pm(ehe)|_{H_\pm(N_u)}\big)=0 .
\]
Here we used the symmetric monoidal realization, the injection
$\QQ\hookrightarrow L$ on scalars, and Lemma~\ref{scalar}.
Under duality the tests by all $h$ are exactly the numerical
tests on $\A^\op\otimes\A$. The realization of $e$ has rank
one in each parity, so $e$ is nonzero. In fact $e^{\circ n}=e$
and $e^{\otimes n}\ne0$ for every $n>0$.
\end{proof}

The corresponding endofunctor need only be idempotent as a
correspondence. The proposition gives no idempotence assertion
about its composition as a functor.

\subsection{Classes of infinite order}
A unit $t\in k^\times$ of infinite order gives an
example with $i=1$, since maps between opposite parities
of the unit act by zero. For $i=2$ we use the following.

\begin{lemma}\label{symbol}
If $s,t\in k$ are algebraically independent over the prime
field, then the product $u=[s][t]\in K_2(k)$ has infinite
order and acts by zero on $H_\pm$.
\end{lemma}
\begin{proof}
Each factor acts by zero by parity. For nonvanishing, if a
nonzero multiple vanished, it would vanish in a finitely
generated subfield containing $s,t$, since $K$ commutes
with filtered colimits. Complete $s,t$ to a transcendence
basis in that subfield. The subfield is finite over a
rational function field $F(s,t)$, and transfer back after
extension multiplies by the degree. It therefore suffices
to check infinite order over $F(s,t)$.

Use the localization boundary at $s=0$ for
$F(t)[s]_{(s)}$. It sends $[s]$ to the class of the residue
field up to sign, by the cofiber of multiplication by $s$.
Since $t$ is a unit on this local ring, the boundary of
$[s][t]$ is $\pm[t]$ in $K_1(F(t))$ by the module property
of localization and d\'evissage \cite{Qu}. This element has
infinite order.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{standards}]
Apply Construction~\ref{engine} with $u=[t]$ for a unit
of infinite order and use Proposition~\ref{notD}. For the
second assertion take $u=[s][t]$ and apply Lemma~\ref{symbol}
and Propositions~\ref{notD} and~\ref{parity}.
\end{proof}

The first assertion applies to $t=2$ over $\QQ$. The second
applies over $\CC$ and over $\overline{\mathbb F_p(s,t)}$
for every prime $p$.
\section{Lin's Hodge classes over the complex numbers}\label{hodge}

Take $k=\CC$ and $u=[s][t]\in K_2(\CC)$ as in
Lemma~\ref{symbol}. The summand $N_u$ gives a numerically
trivial class with nonzero realization. Its dual gives a
Hodge class outside the image of algebraic $K$-theory.
We construct one smooth proper category with both summands.

\subsection{The two maps from negative cyclic homology}
Let $\HH(\A)$ denote Hochschild homology over $\CC$ with
its circle action. Write $\HN=\HH^{hS^1}$ and
$\HP=\HH^{tS^1}$ for negative and periodic cyclic homology.
We use homotopy indices throughout this section.

\begin{definition}[Lin {\cite[Definition~1.1]{Lin}}]\label{lindef}
Consider the maps
\[
     \HH_0(\A)\xleftarrow{\ \rho\ }\HN_0(\A)
        \xrightarrow{\ j\ }\HP_0(\A)
        \xleftarrow{\ \ch^{\rm top}\ }K^{\rm top}_0(\A)_\QQ ,
\]
where the last arrow is Blanc's topological Chern character.
The space of Hodge classes is the rational subspace
\[
 \operatorname{Hdg}(\A)=
       \rho\bigl(j^{-1}(\operatorname{im}\ch^{\rm top})\bigr)
       \ \subset\ \HH_0(\A).
\]
The conjecture \cite[Conjecture~1.2]{Lin} asks whether
$\ch\colon K_0(\A)_\QQ\to\HH_0(\A)$ has image
$\operatorname{Hdg}(\A)$.
\end{definition}

For a class in $\HP_0$ we must therefore verify both the
existence of a negative cyclic lift and the nonvanishing
of its projection to $\HH_0$.

\subsection{The projection to the unit}
For any $s,t\in\CC^\times$ let $u=[s][t]$. Fix a smooth
proper $\A$ with $P_u$ as a summand of $M_\A$. Recall from
Construction~\ref{engine} the triangle
\begin{equation}\label{dualtriangle}
  \Sigma^{-3}\one\longrightarrow P_u
                  \xrightarrow{\,p\,}\one
                  \xrightarrow{\,u^\vee\,}\Sigma^{-2}\one .
\end{equation}
We call the homotopy group in degree zero of $K^{\rm top}$
on a motive its topological $K_0$. Here topological $K$-theory
is exact on motives. Indeed on a motive $M$ realize the
presheaf of spectra $V\mapsto K(M\otimes M_{\Perf(V)})$
on finite type affine complex schemes and invert the Bott
element \cite[\S4]{Bla}. This recovers Blanc's construction
when $M=M_\A$.

\begin{lemma}\label{Hodgeprojection}
The map $p$ induces an isomorphism on each of
\[
               K^{\rm top}_0,\qquad \HH_0,\qquad\HN_0,
                         \qquad \HP_0 .
\]
The generator of $K^{\rm top}_0(P_u)$ over $1$ gives a
Hodge class on $\A$ with nonzero projection to $\HH_0(P_u)$.
It is rationally algebraic if and only if $u=0$ in
$K_2(\CC)_\QQ$. The same equivalence holds for its class
in $\HH_0$.
\end{lemma}
\begin{proof}
The unit has no positive homotopy for $\HH$ and $\HN$.
For $\HP$ and $K^{\rm top}$ it has no odd homotopy, and
$u^\vee$ is a composite of two maps of odd degree between
shifted units. Now apply the exact sequence of
\eqref{dualtriangle}.

Let $e$ be the projector onto $P_u$ and let $f$ be projection
to $P_u$ followed by $p$. Both are represented by functors
by Lemma~\ref{actual}. The topological Chern character of
the indicated generator in $K^{\rm top}_0(\A)$ is fixed
by $e$ and maps to $1$ under $f$, by naturality and
normalization on the unit. The maps
\[
      \HH_0(P_u)\xleftarrow{\ \rho\ }\HN_0(P_u)
                         \xrightarrow{\ j\ }\HP_0(P_u)
\]
are isomorphisms by comparison with the unit. This gives
the desired lift and nonzero projection.

Finally the image of $p$ on rational algebraic $K_0$ is the
kernel of $1\mapsto u^\vee$ from $\QQ$ to $K_2(\CC)_\QQ$.
If $u$ is rationally nonzero, composition with $f$ excludes
an algebraic preimage in either realization. If $u$ vanishes
rationally, include a lift of $1$ in $K_0(P_u)_\QQ$ and use
the isomorphisms above. Naturality for $e$ and $f$ suffices
throughout.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{complex}]
For algebraically independent $s,t$ apply
Lemma~\ref{Hodgeprojection} to $\A_\CC([s][t])$.
The other four assertions follow from Theorem~\ref{standards}
using the summand $N_u$ of the same motive.
\end{proof}

\subsection{Failure of opposition for the topological lattice}
The category $\C_\CC$ of \eqref{mainsplit} already exhibits
a different failure. Consider the usual filtration on $\HP_1$
whose degree-zero step is the image of $\HN_1$. If the
topological Chern character identifies the complexified
topological group with $\HP_1$, conjugation is defined by
the rational topological group. In weight $-1$ the opposedness
condition reads
\[
         \HP_1=F^0\oplus\overline{F^0}.
\]

\begin{proposition}\label{opposition}
For $\C_\CC$ the topological Chern character is an isomorphism
after complexification. The line $F^0$ in the two-dimensional
space $\HP_1$ is defined over $\QQ$ for this rational structure.
In particular the filtration and this rational structure do
not give a pure Hodge structure of weight $-1$.
\end{proposition}
\begin{proof}
We verify the comparison below in Lemma~\ref{latticeprop}.
In \eqref{mainsplit} the summand $\Sigma\one$ accounts for all
of $\HN_1$ and maps to its own line in $\HP_1$.
Indeed $\HN_0(\one)\to\HP_0(\one)$ is an isomorphism and
$\HN_i(\one)=0$ for $i>0$. The projector onto this summand
is represented by a functor by Lemma~\ref{actual}. Hence the
line is the image of a rational projector on the topological
group, and $\overline{F^0}=F^0$.
\end{proof}

\begin{lemma}\label{latticeprop}
Blanc's comparison holds for $\C_\CC$ and for all the
categories $\A_\CC(u)$ of Construction~\ref{engine}, including
the corresponding fibers constructed over a complex base.
\end{lemma}
\begin{proof}
Let $D$ be the cofiber of the complexified topological
Chern character \cite[Theorem~4.24]{Bla}. It is an exact
invariant and vanishes on $\Perf(\CC)$
\cite[Proposition~4.32]{Bla}. Both theories are invariant
under tensoring with $\CC[x]$. On the topological side this
follows by realizing polynomial homotopies. On the cyclic
side, in positive weight $m$ the two generators $x^m$ and
$mx^{m-1}dx$ of $\HH(\CC[x])$ are interchanged in one direction
by the circle operator. They form a free module over the
chains of the circle. Their sum over positive weights is
induced, remains induced after tensoring with any circle
object, and has zero Tate construction.

We claim that $D(\LL)=0$ implies $D(\A_T)=0$ in
Theorem~\ref{action} over $\CC$. By the three localization
sequences of Lemma~\ref{three} and \eqref{threeterms}, applied
to the exact invariant
$\mathcal X\mapsto D(\mathcal X\otimes_\G\LL)$,
with the integral weight category acting on $\LL$ via
extension to $\CC$,
it suffices to have vanishing on $\LL$ and on its tensor
products with the perfect categories of $\CC[x]$, $|x|=2$,
and $R_{+a}\otimes_\ZZ\CC$, in the notation of
Section~\ref{buildW}. Both algebras have a nonnegative
weight grading with weight-zero algebra $\CC$. For the
first give $x$ weight one. For the second,
Lemma~\ref{lem:residue} identifies the free $R_{+a}$-module
with a shift of the residue module of $\ZZ[u]$, $|u|=-2$,
by \eqref{eq:residue}. Thus the second algebra is
\[
                     \End_{\CC[u]}(\CC).
\]
Give $u$ weight $-1$. The cofiber sequence for multiplication
by $u$ computes this endomorphism algebra as a graded
module, with $\CC$ in weight zero and $\CC[-3]$ in weight one.
This auxiliary grading is independent of the weights in $\G$.

For either algebra, multiplying weight $w$ by $t^w$ gives
a polynomial homotopy from the identity to the projection
onto the constants followed by inclusion. Thus each test
reduces to $\LL$.

This proves the claim and hence the comparison for $\C_\CC$.
The same argument with a fixed extra tensor factor gives it
for all tensor powers of $\C_\CC$. The category $\LL_f$ of
Construction~\ref{buildL} for the maps in Construction~\ref{engine}
is built from these tensor powers by a finite
semiorthogonal decomposition. Apply the claim again.
For the last assertion all these constructions can be
extended to a point of the base before applying the argument.
The fixed input $\mathcal W$ is unchanged.
\end{proof}

\section{An elliptic curve in negative \texorpdfstring{$K$}{K}-theory}\label{elliptic}

We now construct an example that separates Weil purity
from the other finite-field predictions. The only change in
Theorem~\ref{action} is the choice of autoequivalence. We first
make that choice over an arbitrary field.

\begin{theorem}\label{ellipticthm}
Let $E/k$ be an elliptic curve. There is a smooth proper
$k$-linear category $\mathcal Y_E$ with natural isomorphisms for all field extensions $K/k$
\[
   K_{-1}((\mathcal Y_E)_K)\simeq E(K),\qquad
   K_i((\mathcal Y_E)_K)=0\quad(i<-1).
\]
It is nongeometric over every such $K$.
\end{theorem}

\subsection{Removing rank and degree}
Let $o$ be the origin and put $M_E=M_{\Perf(E)}$. Use the
functors $r=o^*$ and $d=R\Gamma(E,-)$ from $\Perf(E)$
to $\Perf(k)$. Let $a,c$ be the maps in the other direction
given by $\OO_E$ and $k(o)$, respectively. We denote their
maps on motives by the same letters. Then
\[
 \begin{pmatrix}r\\d\end{pmatrix}
 \begin{pmatrix}a&c\end{pmatrix}=1_{\one^{\oplus2}} .
\]
Indeed $r c$ is the class of a derived self-intersection of
Euler characteristic zero, and $d a$ is zero by genus one.
Write $H$ for the complementary summand, so
$M_E=\one^{\oplus2}\oplus H$.

\begin{lemma}\label{ellaut}
For $X\in\Perf(E)$ put $X'=X\otimes\OO_E(o)$. The functor
\[
          T(X)=\cofib\bigl(R\Gamma(E,X')\otimes\OO_E\to X'\bigr)
\]
is an autoequivalence. Its action on $M_E$ is
\[
             \begin{pmatrix}0&-1\\1&1\end{pmatrix}
                         \oplus 1_H .
\]
\end{lemma}
\begin{proof}
The second operation, applied to $X'$, has Fourier--Mukai
kernel $\OO(-\Delta)[1]$ by the ideal sequence of the
diagonal. Its inverse has kernel $\OO(\Delta)$. To check
this, write $\pi=p_{13}\colon E^3\to E^2$ and let
$\Delta_{ij}$ denote equality of the indicated coordinates.
For $D=\Delta_{23}-\Delta_{12}$ use
\[
 0\longrightarrow\OO(-\Delta_{12})\longrightarrow
 \OO(D)\longrightarrow\OO_{\Delta_{23}}(-\Delta_{12})
 \longrightarrow0 .
\]
Here the normal line to the diagonal is trivial. After
$R\pi_*$ the outer terms are $\OO[-1]$ and $\OO(-\Delta)$,
by the ideal sequence for $\Delta_{12}$ and the isomorphism
$\Delta_{23}\simeq E^2$. The connecting map
$\OO(-\Delta)\to\OO$ is invertible away from $\Delta$,
since a nontrivial degree-zero line bundle on $E$ has zero
cohomology. It is a scalar multiple of the ideal inclusion,
since $\OO(\Delta)$ is pulled back from $\OO_E(o)$ by the
difference map and has a one-dimensional space of sections.
Hence $R\pi_*\OO(D)=\OO_\Delta[-1]$. Exchanging the outer
factors checks the other composition. Tensoring by $\OO_E(o)$
is itself invertible.

On motives the two operations are $1+c r$ and $1-a d$,
by the divisor sequence and the defining cofiber. Both
restrict to the identity on $H$. On the other summand
their composite is
\[
   \begin{pmatrix}1&-1\\0&1\end{pmatrix}
   \begin{pmatrix}1&0\\1&1\end{pmatrix}
       =\begin{pmatrix}0&-1\\1&1\end{pmatrix}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ellipticthm}]
Apply Theorem~\ref{action} to $\Perf(E)$ and $T$. On the first
two summands $1-U_k(T)$ has determinant one. On $H$ it vanishes.
Thus the output $\mathcal Y_E$ satisfies
\begin{equation}\label{ellformula}
 M_{\mathcal Y_E}\simeq M_E^{\oplus b}\oplus
       H^{\oplus2}\oplus\Sigma H\oplus\Sigma^{-1}H .
\end{equation}
This decomposition extends to any $K/k$. The regular curve
$E_K$ has no negative $K$-theory. Its $K_0$ is given by
rank and determinant, and the Euler characteristic is
the degree of the determinant. Therefore
\[
       K_0(H_K)=\ker(r,d)=\Pic^0(E_K)=E(K)
\]
using the origin. Taking negative groups in \eqref{ellformula}
proves the formulas. Over an algebraic closure the group of
points is nonzero. Geometricity over $K$ would persist under
that extension, giving a contradiction.
\end{proof}

\begin{example}\label{Ftwo}
The smooth plane cubic over $\mathbb F_2$ with affine equation
\[
                   y^2+y=x^3+x+1
\]
has only the origin at infinity over $\mathbb F_2$. Over
$\mathbb F_4$ it has points above $x=0$. Thus vanishing of all negative $K$-groups
can fail to ascend along a separable quadratic extension.
\end{example}

\subsection{Weil purity can fail when all three Tate tests hold}
We resume the notation $k=\mathbb F_q$, $L=W(k)[1/p]$,
$T_j=\pi_j\TP[1/p]$. We use the arithmetic square of
Lemma~\ref{fracture} to handle the auxiliary prime.

\begin{proposition}\label{ellfinite}
For every elliptic curve over $k$, the category $\mathcal Y_E$
violates Weil purity in degree zero. It satisfies Parshin
vanishing and the three Tate conjectures of Section~\ref{tate}.
All these assertions hold over every finite extension of $k$.
\end{proposition}
\begin{proof}
We may replace $k$ by any finite extension at the outset.
The positive $K$-groups of a smooth projective curve over a
finite field are torsion by the known curve case of Parshin's
conjecture \cite[pp.~15--16]{Par}. Since $E(k)$ is finite,
$K(H)_\QQ=0$. Thus rational $K$-theory in \eqref{ellformula}
comes entirely from the $2b$ unshifted units. In particular
Parshin vanishing holds, and numerical $K_0$ has dimension
$2b$ by the split projections to these units.

For the Frobenius calculation use the crystalline filtration
of $\TP$ \cite[Theorem~1.12, Remark~1.14 and \S8]{BMS}.
In homotopy degree $j$, the term of filtration index $n$
is
\[
 H^{2n-j}_{\rm crys}(E/W(k))[1/p]
        \quad\text{with Frobenius}\quad q^{-n}\operatorname{Fr}_q .
\]
Indeed the graded term is shifted by $2n$ and has divided
Frobenius. For a curve the spectral sequence degenerates for
degree reasons, since a differential changes the crystalline
degree by at least three. The two units account for all of
$T_0(E)$, so $T_0(H)=0$. In degrees $-1$ and $1$ the only
crystalline degree is one, with $n=0,1$ respectively.
The complex absolute values are $\sqrt q$ and $1/\sqrt q$
by the Weil theorem for curves.

As in Lemma~\ref{frobenius}, the motivic splitting is compatible
with Frobenius on applying the cyclotomic invariant. The maps from $\TC^-$ to $\TP$ become equivalences
after inverting $p$ also for $E$ by the same comparison. Hence $T_0(\mathcal Y_E)$
contains both odd terms, which violate purity and have no fixed
vectors. Its entire generalized eigenspace for one comes from
the $2b$ units, spanned by their cycle classes. This proves
the characteristic-$p$ and strong Tate assertions.

Finally let $\ell\ne p$. By \'etale descent
\cite[Theorem~3.9]{BCM} the groups of $L_{K(1)}K(E)$
are finitely generated over $\ZZ_\ell$. Indeed the terms
modulo $\ell^a$ are the finite groups
$H^s_{\rm \acute et}(E,\ZZ/\ell^a(n))$, $0\le s\le3$.
On passing to the limit these give finitely generated
$\ZZ_\ell$-modules, by descent from $\bar k$ and the
cohomology of a smooth projective curve. Rationally the
two even geometric cohomology groups are Tate lines.
For each integer $n$, Frobenius on
$H^1_{\rm \acute et}(E_{\bar k},\QQ_\ell(n))$
has eigenvalues of absolute value $q^{1/2-n}$, so both
invariants and coinvariants vanish. Thus the only terms over
$k$ that survive rationally are two lines in each of total
degrees $0,-1$, already accounted for by the two split
units of $M_E$ by Lemma~\ref{finitefieldK}.
It follows that $L_{K(1)}K(H)[1/\ell]=0$. For each shift
of $H$, Lemmas~\ref{fracture} and~\ref{finitefieldK} now
give zero in \eqref{tategroup}. The units contribute zero
by Theorem~\ref{taterank}.
\end{proof}

\subsection{A Hodge counterexample defined over the rationals}
In the next assertion we use Definition~\ref{lindef} over
$\CC$. The construction itself can be made over $\QQ$.

\begin{proposition}\label{ellhodge}
For any complex elliptic curve $E$, Lin's conjecture fails
for $\mathcal Y_E$.
\end{proposition}
\begin{proof}
Use the summand $\Sigma H$ in \eqref{ellformula}. Its
algebraic $K_0$ vanishes. The Hochschild homology of $H$
is a line in each of degrees $1,-1$, by the Hochschild--Kostant--Rosenberg
formula on $E$ and the two split units. Thus on $\Sigma H$
it is a line in degrees $2,0$ and zero otherwise.
It follows that
\[
     \HN_0(\Sigma H)\xrightarrow{\ \sim\ }\HP_0(\Sigma H),
       \qquad \HN_0(\Sigma H)\twoheadrightarrow\HH_0(\Sigma H).
\]
Indeed the circle operator has degree one, and the spectral
sequences for homotopy fixed points and Tate fixed points
have only even terms. In degree zero the only terms are
$\HH_0$ and $\HH_2$ times the periodicity parameter of
degree $-2$, present in both spectral sequences.

The topological Chern character on $\mathcal Y_E$ is an
isomorphism after complexification by the argument of
Lemma~\ref{latticeprop}, starting with Blanc's comparison
for $E$ \cite[Proposition~4.32]{Bla}. The projector onto
$\Sigma H$ is represented by a functor. Therefore rational
topological classes on this summand span $\HP_0(\Sigma H)$
over $\CC$. Some such class has nonzero projection to
$\HH_0(\Sigma H)$, and none with nonzero projection can come
from algebraic $K_0$.
\end{proof}

\section{The Serre functor and pure Hodge structures}\label{purity}

We now consider purity itself. In the integral grading case
Katzarkov, Kontsevich and Pantev predict a functorial pure
rational Hodge structure modulo Tate twist on periodic cyclic
homology \cite[Conjecture~2.24]{KKP}. Their construction
places a weight-$w$ structure in parity $w\bmod 2$
\cite[\S2.1.7]{KKP}. We will use only functoriality for
autoequivalences.

\begin{lemma}\label{realmultiplicity}
For an automorphism of a pure rational Hodge structure
modulo Tate twist, every real eigenvalue on its odd part has
even algebraic multiplicity.
\end{lemma}
\begin{proof}
Use Tate twists to put all the odd weights in weight $-1$.
Morphisms in the orbit category between such objects are
ordinary Hodge morphisms, since terms with nonzero twist
have different weights. On each pair of conjugate Hodge
summands the generalized eigenspaces for a real eigenvalue
are conjugate. The two summands are distinct in odd weight.
\end{proof}

The summand $\Sigma\one$ in \eqref{mainsplit} already gives
an endofunctor of rank one on odd periodic cyclic homology,
by Lemma~\ref{actual}. To obtain an obstruction from an
autoequivalence, we will use three copies of the category.

\subsection{The action of adjunction on the two odd lines}
Let $\C=\C_\CC$ be as in \eqref{mainsplit}. Order the
summands of $M_\C$ by increasing suspension degree. The
matrix of a map between finite sums of such motives is
block upper triangular, since
\begin{equation}\label{triangmot}
     \pi_0\homsp(\Sigma^i\one,\Sigma^j\one)=K_{i-j}(\CC)=0
                                          \qquad (i<j).
\end{equation}
The diagonal blocks have integer entries. For an endofunctor
$P$ of $\C$ write $P_+,P_-$ for the entries on the degrees
$1,-1$, respectively. They describe its action on
$\HH_1,\HH_{-1}$. For an autoequivalence both are signs.
More generally the characteristic polynomial on $\HP_1$ is
the product of those on the two odd diagonal blocks, since
each odd shift of $\one$ contributes one line.

\begin{lemma}\label{leftsign}
If $P^L$ is left adjoint to $P$, then
$(P^L)_+=P_-$ and $(P^L)_-=P_+$.
\end{lemma}
\begin{proof}
Opposite categories induce an exact involution on motives.
Indeed this operation preserves exact sequences and filtered
colimits, so one uses the universal property in \cite{HSS}.
It preserves the unit and its suspensions. Thus $P^\op$
has the same diagonal entries as $P$ in the opposite splitting.
These entries do not depend on the choice of splitting, by
\eqref{triangmot} and the fact that the two blocks are lines.

Under the duality between $M_\C$ and $M_{\C^\op}$, the
dual of the map of $P$ is the map of $(P^L)^\op$, by
$\Hom(X,PY)\simeq\Hom(P^L X,Y)$. Dualizing interchanges the
two suspension degrees, which proves the claim.
\end{proof}

\subsection{Three components with different adjoint matrices}
Choose endofunctors $P,Q$ of $\C$ representing the projectors
onto $\Sigma\one,\Sigma^{-1}\one$ by Lemma~\ref{actual}.
Form $\mathcal Z$ with three
semiorthogonal copies $i_1,i_2,i_3$ of $\C$ and
\[
                  P_{12}=P_{23}=P,\qquad P_{13}=Q .
\]

Here
$\Hom(i_a x,i_b y)=\Hom_\C(x,P_{ab}y)$ for $a<b$ and
the composite through all three copies is zero. This defines
an upper triangular category by taking the two adjacent
bimodules and the third bimodule with zero multiplication
between them.

\begin{lemma}\label{threecopies}
The category $\mathcal Z$ is smooth proper. With $R_a,L_a$
the right and left adjoints of $i_a$, the maps on odd
diagonal blocks induced by the columns of functors
$(R_a)_a, (L_a)_a$ in the splitting by the $i_b$ are
\[
 R_+=U,\qquad R_-=V,\qquad L_+=V^{\rm t},\qquad L_-=U^{\rm t},
 \qquad
 U=\begin{pmatrix}1&1&0\\0&1&1\\0&0&1\end{pmatrix},
 \quad V=\begin{pmatrix}1&0&1\\0&1&0\\0&0&1\end{pmatrix}.
\]
\end{lemma}
\begin{proof}
Group the first two copies into a single category and then
add the third. In both steps the off-diagonal bimodule is
compact. For the second step filter it by the two components.
The two pieces arise from perfect bimodules by precomposing
with projection functors, which have adjoints and hence
preserve perfectness of kernels under precomposition.
The diagonal argument of Lemma~\ref{twocopy} applies
twice. Additivity gives $M_{\mathcal Z}=M_\C^{\oplus3}$.
In particular $K_{-1}(\mathcal Z)=\ZZ^3$, so the category
is nongeometric. The entries of the right-adjoint column are
$R_a i_b=P_{ab}$ for $a<b$, the identity for $a=b$ and
zero for $a>b$. For the left adjoints take the transpose
and the left adjoint of each entry. Lemma~\ref{leftsign}
interchanges the two signs of the suspension degree.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{autopure}]
Write $S_\C,S_{\mathcal Z}$ for the two Serre functors.
Use $R_a S_{\mathcal Z}\simeq S_\C L_a$ from
the proof of Lemma~\ref{serreformula}.
If $\varepsilon_+,\varepsilon_-\in\{1,-1\}$ are the odd entries
of $S_\C$, Lemma~\ref{threecopies} gives the two matrices
\[
      \varepsilon_+ U^{-1}V^{\rm t},\qquad
      \varepsilon_- V^{-1}U^{\rm t}
\]
for $S_{\mathcal Z}$. Before the signs these have respective
characteristic polynomials
\[
                (x-1)^3-x^2,\qquad (x-1)^3+x .
\]
The first has a simple root $r$ in $(3,4)$, since it changes
sign and has positive derivative there. The second has no root
of absolute value greater than one on the real axis. Thus
$\varepsilon_+ r$ is a simple real eigenvalue on odd periodic
cyclic homology.

For clarity, the same computation applies to the two-periodic
convention of \cite[\S2.2]{KKP}. Pass from integer grading
to parity by summing in each parity. This symmetric monoidal
change of coefficients preserves a finite construction of
the diagonal and preserves properness. The Serre functor
extends to an autoequivalence. Hochschild homology with its
circle action commutes with this change by the cyclic bar
construction. For $\mathcal Z$ it is a finite sum of shifted
trivial lines, by \eqref{mainsplit} and additivity. After
passing to parity and taking formal periodic cyclic homology,
each such line gives one line of the same parity over
$\CC((u))$. The triangular matrix above therefore gives the
same characteristic polynomial over this field.

A morphism of the proposed Hodge structures has the same
characteristic polynomial on the formal meromorphic bundle
and on the complex local system. Indeed its coefficients
are horizontal scalars, hence constant. The integral grading
would place the structure in the image of ordinary pure
Hodge structures modulo Tate twist \cite[Conjecture~2.24
and Lemma~2.9]{KKP}. The computed eigenvalue contradicts
Lemma~\ref{realmultiplicity}.
\end{proof}

\section{A flat class with a countable algebraicity locus}\label{family}

We ask whether a flat rational topological $K$-class which is
algebraic in one fiber must be algebraic in every fiber of a smooth
proper family. Perry's conjecture \cite[Conjecture~5.21]{Pe}
assumes an admissible subcategory of the perfect category of a
smooth proper family of varieties. Here we consider the question
for arbitrary smooth proper linear categories over a smooth complex
curve. Our fibers are all nongeometric, so the original conjecture
remains outside the argument.

\subsection{Flat classes and algebraic classes}
Let $S=\Spec R$ be smooth affine over $\CC$. Write
$\mathcal K_S(\B)$ for the relative topological $K$-theory of an
$R$-linear category $\B$ in the sense of Moulinos \cite{Mo}.
It is a sheaf of $\KU$-modules on $S^{\rm an}$. We need the
following special case of base change.

\begin{lemma}\label{relativeKU}
If $M_\B\in\thick(\one_R)$, then $\mathcal K_S(\B)$ is locally
constant with stalk $K^{\rm top}(\B_x)$ at each complex point $x$.
The same statement holds for any summand of $M_\B$.
\end{lemma}
\begin{proof}
The relative realization factors through an exact functor on
$\Mot_R$. Indeed it is the Betti realization of the motivic
$K$-theory module of $\B$ \cite[Proposition~7.7]{Mo}. On smooth
affine tests $T\to S$ the latter is given by
$\KH(\B\otimes_R\Perf(T))$ with projective-line periodicity
\cite[\S\S3.2--3.3]{BRTV}. Here $\KH$ is homotopy $K$-theory.
These values preserve filtered colimits and exact sequences in
$\B$, by the corresponding properties of $K$ and passage to
the algebraic simplices. The realization thus factors by
\cite[Theorem~5.17]{HSS}.

The unit goes to the constant sheaf $\KU_S$. Pullback to a point
has a natural comparison with the realization of the fiber, given
by scalar extension on the tests. More explicitly, writing
$\mathcal R_S(\B)$ for the motivic module, the map
$\mathcal R_S(\B)\to x_*\mathcal R_x(\B_x)$ on a test is
restriction to $T_x$. Take its adjoint and apply Betti realization,
which commutes with pullback. At a point the result is Blanc's
theory \cite[Example~3.11]{BRTV}. The comparison is an
equivalence on the unit by base change for the motivic $K$-theory
spectrum. Both this property and local constancy are preserved
by finite stable operations and retracts.
\end{proof}

A flat integral class will mean a section of
$\pi_0\mathcal K_S(\B)$. At a point $x$ we call its value
\emph{rationally algebraic} if it belongs, after rationalization,
to the image of $K_0(\B_x)_\QQ$ in $K_0^{\rm top}(\B_x)_\QQ$.

\begin{theorem}\label{familythm}
Fix $s\in\CC^\times$ transcendental over $\QQ$. On
$S=\Spec\CC[t,t^{-1}]$ there are a smooth proper $S$-linear
category $\mathcal B$ and a flat integral class $\xi$ with the
following properties.
\begin{enumerate}
\item Every fiber has $\ZZ$ as a direct summand of $K_{-1}$.
In each fiber $\xi$ is primitive and its topological Chern
character lifts to negative cyclic homology with nonzero
projection to Hochschild homology.
\item The locus where $\xi$ is rationally algebraic is
\begin{equation}\label{exactlocus}
       \{a\in\CC^\times\mid [s][a]=0\ \text{in }K_2(\CC)_\QQ\}.
\end{equation}
It is countable and Zariski dense. It contains all roots of
unity. At $a=1$ the class is integrally algebraic.
\item At every point of \eqref{exactlocus}, no rational
$K_0$-class giving $\xi_a$ lifts to the first infinitesimal
neighborhood. More generally the same obstruction occurs
at the first nonconstant coefficient of every nonconstant
formal arc.
\end{enumerate}
\end{theorem}

\subsection{The class in all fibers}
Take $\mathcal B=\A_R([s][t])$ from Construction~\ref{engine}.
The summand of interest is
\begin{equation}\label{familytriangle}
     P\xrightarrow{p}\one_R
       \xrightarrow{([s][t])^\vee}\Sigma^{-2}\one_R ,
               \qquad P=P_{[s][t]} .
\end{equation}
The induced map
\[
                    \pi_0\mathcal K_S(P)\xrightarrow{\ \sim\ }
                              \underline{\ZZ}
\]
is an isomorphism. Indeed by Lemma~\ref{relativeKU} it suffices
to check stalks. The map on the right in \eqref{familytriangle}
is a composite of two shifted maps of the unit of odd degree.
Each acts by zero on the homotopy groups of $\KU$.
Also $\pi_1(\Sigma^{-2}\KU)=0$.
Take the unique section over $1$ and denote its image in
$\pi_0\mathcal K_S(\mathcal B)$ by $\xi$. This gives a global section with primitive
values. Nongeometricity follows from Construction~\ref{engine},
and the cyclic assertion is the calculation of
Lemma~\ref{Hodgeprojection} in each fiber.

The same map $p$ identifies the test for rational algebraicity.
For a local $\CC$-algebra $D$ over $R$ the image of
\begin{equation}\label{K0test}
             K_0(P_D)_\QQ\longrightarrow K_0(D)_\QQ=\QQ
\end{equation}
is the kernel of $1\mapsto [s][t_D]$ in $K_2(D)_\QQ$,
by the triangle and the rank isomorphism for a local ring.
Here $t_D$ denotes the image of $t$ in $D$. Dualizing the
map of shifted units changes the class at most by a sign.

For $D=\CC$ at $a$, projection onto the summand shows the
necessity of the vanishing. Conversely a preimage of $1$
gives $\xi_a$ since $p$ is an isomorphism on topological
degree zero there. These comparisons use the natural map from
algebraic to topological $K$-theory, which is natural on
motives by the realization construction. This proves
\eqref{exactlocus}. At $1$ the symbol is zero integrally.
Roots of unity give torsion symbols by bilinearity.
By Lemma~\ref{symbol} every point of the locus is algebraic
over $\QQ(s)$, a countable field. This proves (i) and (ii).

\subsection{The infinitesimal obstruction}
In a commutative local $\CC$-algebra $D$ the rule
\[
       [v][w]\longmapsto d\log v\wedge d\log w
                         \quad\text{in }\Omega^2_{D/\QQ}
\]
defines a homomorphism on $K_2(D)$. Indeed a local ring
with infinite residue field is five-fold stable, so the
Steinberg presentation applies \cite[Theorem~3.7]{MoK}.
The displayed expression is bilinear and vanishes for
$w=1-v$. The use of absolute differentials is important.

Write a nonconstant arc through $a$ as
$t=a+c\varepsilon^h+\cdots$ with $c\ne0$, $h>0$. Pass to
$D=\CC[\varepsilon]/(\varepsilon^{h+1})$. In
\[
  \Omega^1_{D/\QQ}
    =(\Omega^1_{\CC/\QQ}\otimes_\CC D)
                       \oplus (D/\varepsilon^h)\,d\varepsilon
\]
the component of $d\log s\wedge d\log t_D$ containing
$d\varepsilon$ is
\[
            \frac{hc}{a}\,\varepsilon^{h-1}
                         \frac{ds}{s}\wedge d\varepsilon .
\]
It is nonzero since $ds\ne0$. Thus \eqref{K0test} has zero
image. A lift of any class giving $\xi_a$ would project to
rank one, since reduction from $D$ to $\CC$ preserves rank.
This proves (iii) and completes the proof of
Theorem~\ref{familythm}. \hfill$\square$
\section{Compatible lifts with no algebraization}\label{formal}

In Theorem~\ref{familythm} the obstruction is already visible
at finite order. Here we arrange the opposite behavior at
all finite orders. The question is whether a class on the
special fiber which admits compatible lifts to all infinitesimal
neighborhoods can be lifted over the complete ring, even up to
equality of its rational cycle class. This is the algebraization
step in the infinitesimal Hodge problem for varieties
\cite[Conjecture~1.4 and the discussion after it]{BEK},
\cite[\S1]{BEKp}. We study the corresponding statement for
smooth proper linear categories.

\begin{theorem}\label{formaltheorem}
Let $R$ be one of
\[
         \QQ[[x]],\qquad \mathbb F_p[[x]]\ (p\text{ arbitrary}),
           \qquad \ZZ_p\ (p\text{ arbitrary}).
\]
Put $R_j=R/\mathfrak m^j$ for the maximal ideal $\mathfrak m$.
There exist a smooth proper $R$-linear category $\B$ and a class
\[
              (\alpha_j)_{j\ge1}\in\lim_j K_0(\B_{R_j})
\]
such that $\alpha_1$ has nonzero cycle class and no element
of $K_0(\B)_\QQ$ specializes to its cycle class. We use
$\HH_0$ over $\QQ$ and $\TP_0[1/p]$ over $\mathbb F_p$.
The geometric generic and special fibers are nongeometric.
In particular even the image in the special fiber distinguishes
the two groups $K_0(\B)_\QQ$ and $(\lim_j K_0(\B_{R_j}))_\QQ$.
\end{theorem}

\subsection{A symbol which vanishes at every finite order}
\begin{lemma}\label{jetsymbol}
For each ring in the theorem there exist units $s,t$ reducing
to $1$ such that $[s][t]$ has infinite order in the fraction
field and is zero integrally over every $R_j$.
\end{lemma}
\begin{proof}
First take $R=\mathbb F_p[[x]]$ or $\ZZ_p$. Put $g=1+x$ in
the first case and $g=1+p$ in the second. The closure of the
cyclic group generated by $g$ is uncountable. Indeed $g$ has
infinite order, and an infinite compact metrizable group has
no isolated points. In the first case take $s=g^2$ and choose
$t$ in this closure transcendental over $\mathbb F_p(x)$.
In the second case choose algebraically independent $v,t$ in
the closure over $\QQ$ and put $s=v^2$. These choices are
possible since the algebraic closure of a countable field in
the fraction field is countable.

Modulo every $\mathfrak m^j$, both $s$ and $t$ are powers
of $g$, with the exponent for $s$ even. The symbol thus vanishes
by $2[g][g]=0$ in the graded commutative $K$-ring. It has
infinite order in the fraction field by Lemma~\ref{symbol}.

For $R=\QQ[[x]]$ choose algebraically independent $s,t$ in
$1+xR$, again by countability. Here $K_2(R_j)\to K_2(\QQ)$
is an isomorphism. To see this, all relative groups for $(R_j,(x))$
are uniquely divisible by rigidity with finite coefficients
\cite[Theorem~1.4]{CMM}. Goodwillie's theorem \cite{Good}
identifies relative $K_2$ with relative cyclic homology in
degree one. For $D=\QQ[x]/x^j$ the latter vanishes, since
$\mathrm{HC}_1(D)=\Omega^1_{D/\QQ}/dD=0$ and the augmentation
splits. Indeed every $x^a dx$ is the differential of
$x^{a+1}/(a+1)$. This proves the assertion.
\end{proof}

\subsection{Lifting the class compatibly}
\begin{proof}[Proof of Theorem~\ref{formaltheorem}]
Take $\B=\A_R(u)$ with $u=[s][t]$ from Lemma~\ref{jetsymbol}.
Theorem~\ref{universal} over the integers is what allows us
to use Construction~\ref{engine} also for $\ZZ_p$.
Use the summand $P_u$ of $M_\B$, with projection to the
unit denoted by $p_u$ as in \eqref{dualtriangle}.
For $D=R,R_j$ the image of
\[
                    K_0((P_u)_D)\xrightarrow{p_u}\ZZ
\]
is the kernel of $1\mapsto \pm u_D$ in $K_2(D)$.
It is zero over $R$ and all of $\ZZ$ over $R_j$ by
Lemma~\ref{jetsymbol}.

Let $X_j$ be the nonempty set of preimages of $1$ over
$R_j$. Each is a torsor under a quotient of $K_3(R_j)$
by the exact sequence of \eqref{dualtriangle}.
If $R_j$ is finite these sets are finite
\cite[IV, Proposition~1.16]{WeiK}. For $\QQ[[x]]$, the
relative $K_3(R_j,(x))$ is finite dimensional over $\QQ$
by rigidity and Goodwillie's theorem, since cyclic homology
of a finite-dimensional $\QQ$-algebra is finite dimensional
in each degree. For fixed $j$, the descending images of
$K_3(R_i)\to K_3(R_j)$ for $i\ge j$ therefore stabilize.
Indeed each contains the constant summand $K_3(\QQ)$, and
the relative images are vector subspaces. In both cases
the nonempty images of $X_i$ in $X_j$ stabilize, since they
are cosets of the corresponding image groups.
Thus $\lim X_j$ is nonempty. Include a compatible choice
into the $K_0$-groups of the categories to obtain $(\alpha_j)$.

The composite $M_\B\to P_u\to\one_R$ is represented by a
functor. On the special fiber this functor takes $\alpha_1$
to $1$ and thus takes its cycle class to $1$ by naturality.
It takes the specialization of every algebraic class over
$R$ to zero. This excludes equality even after rationalization.
Finally the summand $\Sigma^{-1}N_u$ detects nongeometricity
on both fibers as in Construction~\ref{engine}.
\end{proof}

The compatible system even comes from
$\pi_0\lim_j K(\B_{R_j})$, by the Milnor exact sequence.
The assertion concerns algebraization of a $K$-class. A
compatible sequence of individual objects would be a
different lifting problem.
\section{Locally constant families over projective space}\label{projective}

We now separate two questions. Suppose a flat class is algebraic
in every fiber. Must it come from the total category, or even
from a global section of the relative topological $K$-theory
spectrum? We give examples where both attempts fail. The
obstruction can first appear arbitrarily late in the Leray
spectral sequence, even with all fibers equivalent.

\begin{theorem}\label{projthm}
For every $n,m\ge1$ there is a Zariski locally trivial family
$\mathcal B$ of smooth proper categories over
$S=\bbP^n_\CC$ with the following properties.
\begin{enumerate}
\item The total $\CC$-linear category and every fiber are
smooth proper and nongeometric. The Hochschild homology
of each fiber is supported in $[-1,1]$.
\item There is a primitive integral section $\xi$ of
$\pi_0\mathcal K_S(\mathcal B)$ which is algebraic in every
fiber. No nonzero multiple lies in the image of topological
$K_0$ of the total category.
\item In the spectral sequence
\[
      H^a(S^{\rm an},\pi_b\mathcal K_S(\mathcal B))
            \ \Longrightarrow\
      \pi_{b-a}\Gamma(S^{\rm an},\mathcal K_S(\mathcal B))
\]
the first nonzero differential is $d_{2n}$. It takes $\xi$
to $m$ times a primitive integral class, up to sign.
\end{enumerate}
\end{theorem}

\subsection{A line bundle and its Euler class}
We use the relative form of Theorem~\ref{closure} over
$\Perf(S)$. Extend scalars on the category
in Theorem~\ref{universal} from $\Perf(B\GG_{m,\ZZ})$ to
$\Perf(B\GG_{m,\ZZ})\otimes_\ZZ\Perf(S)$. The proof of
Theorem~\ref{action} applies unchanged, since $\Perf(S)$ is
rigid. The matrix construction uses only two copies of
$\Perf(S)$ in each block and tensor functors by perfect
objects. These have the indicated adjoints by duality,
and Lemma~\ref{twocopy} applies to their relative kernels. Denote the unit by
$\one_S$. The relative topological realization is computed
locally on the base. The argument of Lemma~\ref{relativeKU}
therefore applies here as well.

Put $L=\OO_S(-1)$ and $x=1-[L]\in K_0(S)$. Consider the
following endomorphism with its fiber and cofiber in relative motives.
\begin{equation}\label{projectivemaps}
        f=mx^n\colon\one_S\to\one_S,\qquad
        P=\fib(f),\qquad N=\cofib(f).
\end{equation}
To represent $f$, tensor by the perfect object
\[
               E=\big((\OO_S\oplus L[1])^{\otimes n}\big)^{\oplus m}.
\]
Use this functor in Theorem~\ref{closure} with both inputs
$\Perf(S)$. Denote the resulting category by $\mathcal B$.
Where $L$ is trivial the entire construction is constant,
since the two copies, their morphism bimodule and their
relative Serre functor are obtained by scalar extension.
For the Serre functor this follows by extending its defining
perfect pairings and checking them on generators.
In particular this is a Zariski locally trivial family.

The two $J$ entries of \eqref{fourmatrix} vanish because the
relative Serre functor on $\Perf(S)$ is the identity.
The last entry $g$ is $-m(1-[L]^{-1})^n$, which differs
from $f$ by a unit. Thus \eqref{actionformula} reads
\begin{equation}\label{projectivesplit}
 M_{\mathcal B}\simeq
 \one_S^{\oplus(4b+4)}
 \oplus(\Sigma\one_S\oplus\Sigma^{-1}\one_S)^{\oplus2}
 \oplus(N\oplus P)^{\oplus2}.
\end{equation}
At each point $f$ vanishes, so the fiber motive consists of
$4b+8$ units, four suspensions and four desuspensions of the
unit. This proves the assertions on the fibers.

The total category is smooth proper over $\CC$. Indeed it
is dualizable over $\Perf(S)$ and $\Perf(S)$ is dualizable
over $\CC$. Apply the duality argument of Lemma~\ref{twistsmooth}
with $\Perf(S)$ acting on itself.
Forgetting the action of $\Perf(S)$ preserves exact sequences
and filtered colimits, so \eqref{projectivesplit} also gives
the absolute motive with each $\one_S$ replaced by $U_\CC(\Perf(S))$.
In the projective bundle basis $1,x,\ldots,x^n$,
multiplication by $mx^n$ sends the first basis vector to $m$
times the last and kills the rest. In particular
\[
     K_{-1}(\mathcal B)\simeq
              \ZZ^{4n+2}\oplus(\ZZ/m)^{\oplus2}.
\]
Indeed each $P$ contributes $\ZZ^n\oplus\ZZ/m$, and the two
desuspended copies of $\Perf(S)$ contribute $\ZZ^{2n+2}$.

\subsection{The invariant class}
Under relative topological realization, $P$ gives the sheaf
\begin{equation}\label{topfiber}
       \mathcal P=\fib\big(\KU_S\xrightarrow{mx^n}\KU_S\big).
\end{equation}
Here we also write $x$ for $1-[L^{\rm an}]$ in $KU^0(S^{\rm an})$.
Indeed endomorphisms of the constant $\KU$-line are the
$\KU$-cochains of the base. Tensor by a bundle gives
multiplication by its analytic class under Betti realization
\cite[\S7]{Mo}, \cite[Proposition~4.32]{Bla}.
To see this, evaluate on the unit section before Betti
realization. This gives the class of the bundle in
$\KH(S)$. For the smooth map $S\to\Spec\CC$, the adjunction
between smooth pushforward and pullback identifies that
section with the class on $S$ represented by the motivic
$K$-theory spectrum over $\CC$. Betti realization takes
this to the usual topological bundle class.

The projection $\mathcal P\to\KU_S$ induces an isomorphism
on even homotopy sheaves, since $x$ vanishes at every point.
The inclusion $\Sigma^{-1}\KU_S\to\mathcal P$ induces an
isomorphism on odd homotopy sheaves. Take $\xi$ to be the class
over $1$ in degree zero in the first copy of $P$ in
\eqref{projectivesplit}. It is algebraic in every fiber, since
$K_0(P_s)\to\ZZ$ is onto by $f_s=0$.

The degree-zero group of global sections of
\eqref{topfiber} maps to the kernel of $mx^n$ in
\[
               KU^0(S^{\rm an})=\ZZ[x]/(x^{n+1}).
\]
All elements in this kernel have rank zero. The same argument
applies to topological $K_0$ of the total category using the
absolute version of \eqref{projectivemaps} and
$K^{\rm top}(\Perf(S))=KU(S^{\rm an})$. All projections and
restrictions commute by construction, so the complementary
summands cannot supply a lift.

\subsection{The page and the multiplicity}
The spectral sequence for $\mathcal P$ is a module over that
of the constant $\KU$-line. The latter degenerates by parity.
The second page for $\mathcal P$ is generated as a module by
$\xi$ and the class in bidegree $(0,-1)$ from
$\Sigma^{-1}\KU_S$. This second generator is permanent.
On $\bbP^{n-1}$ the map in \eqref{topfiber} is null, so
the restricted spectral sequence degenerates. Restriction is
an isomorphism on cohomology below degree $2n$. Induction on
the page and the module property now give zero differentials
before $d_{2n}$. This also holds on the other summands in
\eqref{projectivesplit}, which are constant or shifts of
$\mathcal P$.

Write $d_{2n}(\xi)=c$ in the target $\ZZ$ in bidegree
$(2n,2n-1)$ of the chosen summand. Only this page can
obstruct the edge lift, so $c\ne0$. The last filtration
piece of $\pi_{-1}\Gamma(S^{\rm an},\mathcal P)$ is
$\ZZ/c$ and all earlier quotients are free. On the other
hand \eqref{topfiber} identifies this group with
$\coker(mx^n\colon KU^0(S^{\rm an})\to KU^0(S^{\rm an}))$,
which is $\ZZ^n\oplus\ZZ/m$. Hence $|c|=m$.
This proves Theorem~\ref{projthm}. \hfill$\square$
\section{Invariant classes and higher differentials over fields}\label{galois}

The Tate assertion of Section~\ref{tate} uses a group defined
over a finite field. In this section we study a different
question over function fields. Does a Galois-invariant
geometric class lift to the ground field, even in height-one
$K$-theory? We will produce an obstruction on any prescribed
page of the descent spectral sequence.

\subsection{The descent filtration}
Let $k$ have finite Galois cohomological dimension, let $\ell$
be invertible in $k$ and put $L_1=L_{K(1)}$ at $\ell$.
For a motive $M\in\thick(\one_k)$ consider the presheaf
\[
       \mathcal V(M)(E)=L_1K(M_E)
\]
on finite separable extensions and their finite products.
Write $\mathcal R=\mathcal V(\one_k)$. We use the descent
spectral sequence
\begin{equation}\label{gss}
 E_2^{a,b}=H^a_{\rm cont}(k,V_b(M))
           \quad\Longrightarrow\quad \pi_{b-a}L_1K(M),
 \qquad d_j\colon E_j^{a,b}\longrightarrow E_j^{a+j,b+j-1}.
\end{equation}
Here $V_b(M)=\pi_b L_1K(M_{\bar k})$, with $\bar k$ an algebraic
closure. We use the sequence also modulo $\ell^m$. In that
case use the homotopy groups after reduction and ordinary
Galois cohomology.

For precision, for the unit the descent assertion and the
coefficient sheaves follow from \cite[Theorem~3.9]{BCM}.
Modulo $\ell^m$ the sheaves in even degree $2j$ are
$\ZZ/\ell^m(j)$ and the odd ones vanish. In particular
$\mathcal R/\ell^m$ satisfies hyperdescent.
The same descent property and the identification of geometric
stalks hold on $\thick(\one_k)$ by exactness.
For the continuous sequence take inverse limits of the
Postnikov filtrations after applying sections at each
finite level. Thus the cohomology at the second page is
computed by the derived limit of the finite-level cochains.
For a perfect module over $L_1K(\bar k)$ these coefficients
are the usual continuous ones. Indeed the geometric groups
are finitely generated over $\ZZ_\ell$, and the torsion term
in the coefficient exact sequence is pro-zero, with transition
maps multiplication by $\ell$ on the torsion subgroups.
In our calculations the geometric groups are free.
The filtrations converge with a finite bound in each total
degree. At finite level this follows from the cohomological
dimension bound and the Postnikov tower. Inverse limit
increases the bound by at most one. Rationalizing the continuous
sequence means tensoring it with $\QQ_\ell$.

\begin{theorem}\label{highdiff}
Fix $r\ge2$. Take a field $k_0$ of finite cohomological
dimension, for example a finite field. Put
\[
       k=k_0(x_1,\ldots,x_r),\qquad
       u=[x_1]\cdots[x_r]\in K_r(k),\qquad
       \A=\A_k(u).
\]
Then $\A$ is smooth proper and remains nongeometric after
every field extension. For every $\ell$ invertible in $k$
there is a Galois-invariant class
\[
             \xi\in\pi_0 L_1K(\A_{\bar k})
\]
with the following properties.
\begin{enumerate}
\item It is primitive and lies outside the span over $\QQ_\ell$
of the images of $K_0(\A_{\bar k})$ after rationalization.
\item In \eqref{gss} it survives to $E_r$ and $d_r(\xi)$ has
infinite order. Modulo $\ell^m$ the corresponding differential
has order $\ell^m$ for every $m\ge1$.
\item No nonzero multiple of $\xi$ lifts from
$\pi_0 L_1K(\A)$, even rationally.
\end{enumerate}
\end{theorem}

We prove this on the summand
\begin{equation}\label{psymbol}
        P_u\xrightarrow{p}\one\xrightarrow{u^\vee}\Sigma^{-r}\one
\end{equation}
of Construction~\ref{engine}. Since the splitting is defined over
$k$, it splits the descent filtrations as well. On geometric
groups the map on the right is zero, being a composite of maps
of odd degree between shifted units. For $r$ even, $p$ therefore
identifies $V_0(P_u)$ with $\ZZ_\ell$. For $r$ odd we will
construct the required invariant lift of $1$ without presuming
that the extension of Galois modules splits.

\subsection{Why the class survives to page \texorpdfstring{$r$}{r}}
Work first modulo $\ell^m$ and abbreviate
$\mathcal R_m=\mathcal R/\ell^m$. Put
$\mathcal D_m=\Sigma^{-r}\mathcal R_m$ and let
$f_m\colon\mathcal R_m\to\mathcal D_m$ be induced by $u^\vee$.
For any sheaf of spectra $\mathcal F$ use its Postnikov
filtration $\tau_{\ge a}\mathcal F$. A map inducing zero
on every homotopy sheaf raises this filtration by one.
Indeed the composite from the $a$-connective cover of the
source to the $a$-truncation of the target factors through the
map of degree-$a$ homotopy sheaves and is canonically null
when that map vanishes. This argument is natural also for
towers of sheaves.

Each factor of $f_m$ acts by zero on homotopy sheaves, by
parity. Hence $f_m$ raises the filtration by $r$.
The unit section of $\mathcal R_m$ comes from
$\tau_{\ge0}\mathcal R_m$. It follows that it lifts to a
section of
\[
      \fib\big(\mathcal R_m\longrightarrow
                          \tau_{\le r-1}\mathcal D_m\big).
\]
The map to this fiber from $\mathcal V(P_u)/\ell^m$ has
fiber $\Omega\tau_{\ge r}\mathcal D_m$, which is
$(r-1)$-connective. We have obtained a section through
Postnikov degree $r-2$ of $\mathcal V(P_u)/\ell^m$. Its
degree-zero class $\xi_m$ maps to $1$ under $p$. Thus it
is invariant, has order $\ell^m$, and has zero differential
on every page $2\le j<r$. The construction gives compatible
lifts in the tower, hence the same assertions before reduction
for a class $\xi$ over $1$. This also proves primitivity.

\subsection{Why the differential is nonzero}
It suffices to detect the full order of the differential
after extending the constant field. Take $F=\bar k_0(x_1,\ldots,x_r)$, of
cohomological dimension at most $r$ \cite[Tag~0F0P]{Stacks}. We first check
that the edge image for $P_u$ over $F$ has zero projection
under $p$, at every finite level.

\begin{lemma}\label{edgerank}
The map
\[
      \pi_0\big(L_1K((P_u)_F)/\ell^m\big)
          \longrightarrow \pi_0\big(L_1K(F)/\ell^m\big)
          \longrightarrow \ZZ/\ell^m
\]
is zero. The last arrow is restriction to a geometric point.
\end{lemma}
\begin{proof}
Let $y$ be an element in the image of the first map and let
$n$ be its geometric rank. Subtracting $n$ times the unit
gives an element of filtration at least one. Since $f_m$
raises filtration by $r$ and the filtration over $F$ ends
at $r$, we obtain
\[
                  0=f_m(y)=\pm n\,u
                         \quad\text{in }\pi_r(L_1K(F)/\ell^m).
\]
The first equality holds by \eqref{psymbol}. To compute the
order of the symbol take successive boundaries at
$x_1=0,\ldots,x_r=0$, each variable being a uniformizer over
the field of the remaining variables. By localization and
d\'evissage, these maps carry the product to $\pm1$ in
$K_0(\bar k_0)$. Applying the exact functor $L_1$ and reducing
modulo $\ell^m$ gives the same calculation with result
$\pm1\in\ZZ/\ell^m$. Thus $n=0$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{highdiff}]
Over $F$ there is no incoming differential to column zero and
no differential out of it beyond page $r$ at finite level.
Lemma~\ref{edgerank} shows that no nonzero multiple of
$\xi_m$ can reach the edge image. Thus $d_r$ is injective
on its cyclic subgroup. By naturality this is true already over
$k$. Reduction of the continuous differential gives these
finite-level differentials. Their unbounded orders prove the
claim after tensoring with $\QQ_\ell$. This proves (ii) and (iii).

Finally $u$ has infinite order over $\bar k$. It has infinite
order over $k$ by the same boundaries, and if a multiple
vanished over $\bar k$, it would vanish over a finite extension.
Transfer would then give a contradiction. Thus
$K_0((P_u)_{\bar k})_\QQ\to\QQ$ is zero by
\eqref{psymbol}. Projecting to $P_u$ and applying $p$ proves
(i), and Construction~\ref{engine} gives nongeometricity.
\end{proof}

\subsection{A nonsplit Galois representation over the rationals}
For a single unit the obstruction is already visible in the
Galois action on one geometric group. We exhibit the extension
for all primes simultaneously.

\begin{proposition}\label{kummer}
Let $\A=\A_\QQ([2])$ be the smooth proper nongeometric category
of Construction~\ref{engine}. For every prime $\ell$ the Galois
module $\pi_2 L_1K(\A_{\overline{\QQ}})$ has a direct summand
$V$ fitting in an exact sequence
\[
        0\longrightarrow\ZZ_\ell(1)\longrightarrow V
                    \longrightarrow\ZZ_\ell\longrightarrow0 .
\]
This sequence stays nonsplit over $\QQ_\ell$, even after
restriction to any finite extension of $\QQ$.
\end{proposition}
\begin{proof}
Use $N=N_{[2]}$ and work over $\overline{\QQ}$. From the
defining triangle we obtain
\[
        K_1(N)=\overline{\QQ}^{\,\times}/2^\ZZ,\qquad
        K_2(\overline{\QQ})\twoheadrightarrow K_2(N).
\]
The surjection uses injectivity of $1\mapsto 2$ on $\ZZ$.
The group on the left is divisible since an algebraically
closed field has divisible unit group and $K_2$ is generated
by symbols. Hence the coefficient boundary identifies
\[
       \pi_2(K(N)/\ell^m)
           =(\overline{\QQ}^{\,\times}/2^\ZZ)[\ell^m].
\]
By Suslin's calculation \cite{Sus} and Bott inversion
\cite[\S3]{BCM}, localization at height one gives the same
finite-coefficient group in degree two. Indeed one only needs
the comparison for the field in nonnegative degrees in the
defining triangle. These groups are finite in all degrees
after localization, so there is no derived limit term.
The transition on the right is raising to the $\ell$-th power.

A representative $v$ with $v^{\ell^m}=2^j$ maps to
$j\bmod\ell^m$, with kernel $\mu_{\ell^m}$. Taking limits
gives the displayed extension. If a rational splitting existed
over a number field $E$, clearing denominators would yield
an invariant lift of $\ell^d$ for some $d$. At every level
one could then choose $v_m$ with
$v_m^{\ell^m}=2^{\ell^d}$. Invariance modulo $2^\ZZ$ implies
invariance of $v_m$ itself since a power of $2$ which is a
root of unity is $1$. But the valuation at a prime of $E$
above $2$ gives
$\ell^m\operatorname{ord}(v_m)=\ell^d\operatorname{ord}(2)$,
impossible for all $m$.
\end{proof}

\section{A special value with good reduction everywhere}\label{arithmetic}

There is a distinction between the full $K_1$ of the generic
fiber and classes extending over the integers. We record its
effect on the equality at $j=0$ in \cite[(4.16)]{W}, with
$K_1(\A)_\QQ$ read literally as the rational algebraic $K$-group
of the $\QQ$-linear category. In this formulation the equality is
\begin{equation}\label{globalB}
       \operatorname{ord}_{s=0}L_{\rm even}(\A;s)
                       =\dim_\QQ K_1(\A)_\QQ .
\end{equation}
The hypotheses there include good reduction at every prime,
Weil purity of the reductions and meromorphic continuation.
The example below satisfies those hypotheses.

\begin{proposition}\label{globalformula}
There is a smooth proper $\ZZ$-linear category $\mathcal E$
with nongeometric generic fiber $\A$ and nongeometric reductions
at every prime, such that
\[
    L_{\rm even}(\A;s)=\zeta(s)^b,\qquad
    L_{\rm odd}(\A;s)=1,\qquad b>0,
\]
and
\[
         K_1(\A)_\QQ\simeq
          (\QQ^\times\otimes_\ZZ\QQ)^{\oplus b},
             \qquad K_1(\mathcal E)_\QQ=0 .
\]
Thus the right side of \eqref{globalB} is infinite and the
left side vanishes.
\end{proposition}
\begin{proof}
Substitute the shift $[1]$ on $\Perf(\ZZ)$ as in
Theorem~\ref{action}. Over $\ZZ$ and on every fiber the motive
is
\[
        \one^{\oplus b}\oplus\one/2\oplus\Sigma^{-1}(\one/2),
                  \qquad \one/2=\cofib(2\colon\one\to\one).
\]
Over any field the last summand gives $K_{-1}=\ZZ/2$ for the
category. The two torsion terms vanish on rational algebraic
$K$-theory. Since $K_1(\ZZ)=\{1,-1\}$ and $K_1(\QQ)=\QQ^\times$,
this proves the two $K$-group calculations.

At each $p$ the torsion terms also vanish on $\TP[1/p]$.
The remaining terms give $b$ copies of the even unit with
Frobenius $1$ and zero odd part by Lemma~\ref{frobenius}.
Hence Weil purity holds at every prime and the Euler factors
give the stated functions. Both are meromorphic, and
$\zeta(0)=-1/2$. Finally the ordinary prime valuations give
an infinite basis of $\QQ^\times\otimes_\ZZ\QQ$ by taking
the classes of the primes.
\end{proof}

The discrepancy comes entirely from the full rational
$K_1$ of the ground field. It is already present in the
scalar term of the displayed formula. Replacing the right
side by the rank of the image of integral $K_1$ gives the
correct value here. We draw no conclusion against the
integral formulation of Beilinson's conjecture.
\section{Exact Quillen--Lichtenbaum dimensions}\label{ql}

We finish by computing the comparison range for motives generated by the unit.
It is determined by an ordinary perfect $\ZZ$-module.

\begin{definition}[{\cite[Definition~6.5]{Wei}}]\label{qldef}
A map of spectra satisfies the dimension-$d$ range if it is
an isomorphism on $\pi_i$ for $i\ge d-1$ and injective for
$i=d-2$. Equivalently its cofiber vanishes on $\pi_i$ for
$i\ge d-1$. The Quillen--Lichtenbaum dimension
$\dim_{\rm QL}(\B)$ is the least $d\ge0$ giving this range for
\[
                   K(\B)/m\longrightarrow K^{\rm top}(\B)/m
                    \qquad (m\ge2).
\]
The semi-topological dimension $\dim_{\rm sQL}$ uses
$K^{\rm st}\to K^{\rm top}$ with all abelian coefficients,
and $\dim_{\rm sQL,\QQ}$ uses this map with rational
coefficients. A dimension is infinite if there is no such $d$.
Here $K^{\rm st}$ is Blanc's semi-topological $K$-theory.
\end{definition}

The question is whether $\dim_{\rm sQL}$ is finite for every
smooth proper complex category \cite[Question~7.2]{Wei}.
We use Antieau--Heller's comparison
$K(\B)/m\simeq K^{\rm st}(\B)/m$ \cite[Theorem~3.3]{AH}
for the finite coefficients.

For a spectrum $V$ put $h(V)=\sup\{i\mid\pi_iV\ne0\}$,
with $h(0)=-\infty$. For an abelian group $A$, coefficients
in $A$ mean tensoring with a Moore spectrum for $A$. Write
$HA$ for its Eilenberg--Mac Lane spectrum.

\begin{lemma}\label{bottboundary}
Let $P$ be a module over connective complex $K$-theory
$\mathrm{ku}$, let $\beta$ be the Bott element of degree
two, and let $D=\cofib(P\to P[\beta^{-1}])$. Then
\[
                 h(D)=h(P/\beta)-2,\qquad
          P/\beta=\cofib(\beta\colon\Sigma^2P\to P).
\]
\end{lemma}
\begin{proof}
Since $\beta$ acts invertibly after inversion,
$D/\beta\simeq\Sigma(P/\beta)$. If $h(D)$ is finite then
$h(D/\beta)=h(D)+3$ by the long exact sequence. Conversely,
if $D/\beta$ is bounded above, multiplication by $\beta$
on $D$ is an isomorphism in high degrees. Since
$D[\beta^{-1}]=0$, those groups vanish. The same argument
in all degrees treats $D/\beta=0$.
\end{proof}

\begin{theorem}\label{qlformula}
Let $M_\B\in\thick(\one)$ over $\CC$ and set
\[
      P=K(\B),\qquad P_{\ZZ}=P\otimes_{K(\CC)}H\ZZ .
\]
Then $P_{\ZZ}$ is perfect and the three dimensions are finite,
with
\begin{align*}
 \dim_{\rm QL}(\B)=\dim_{\rm sQL}(\B)
       &=\max\bigl(\{0\}\cup
          \{h(P_{\ZZ}\otimes_{H\ZZ}H\mathbb F_\ell)
                                        \mid\ell\text{ prime}\}\bigr),\\
 \dim_{\rm sQL,\QQ}(\B)&=\max(0,h(\HH(\B))).
\end{align*}
\end{theorem}
\begin{proof}
Semi-topological $K$-theory defines an exact functor on
motives. Indeed, for a motive $M$ apply analytic realization
to the presheaf of spectra
\[
          T\longmapsto\homsp_{\Mot_k}(\one,M\otimes M_{\Perf(T)})
\]
on affine complex schemes of finite type. This is Blanc's
construction on $M=M_\B$ \cite[\S4]{Bla}. Its value on
$\one$ is $\mathrm{ku}$ and topological $K$-theory is obtained
by Bott inversion \cite[Theorems~4.5 and 4.6]{Bla}.

By Lemma~\ref{monogenic}, $P$ is perfect over $K(\CC)$.
On $\thick(\one)$ the realization is therefore
$P\otimes_{K(\CC)}\mathrm{ku}$, with its $\mathrm{ku}$-module
structure. This follows by evaluation on the generator and
finite constructions. Since
$\mathrm{ku}/\beta\simeq H\ZZ$, its quotient by $\beta$
with coefficients in $A$ is
\[
                   P_{\ZZ}\otimes_{H\ZZ}HA.
\]
Here $K(\CC)$ is connective with $\pi_0=\ZZ$, so the action
on $H\ZZ$ is induced by the rank map. Similarly Hochschild
homology over $\CC$ on the same subcategory is
$P_{\ZZ}\otimes_{H\ZZ}H\CC$, since it takes the unit to
$\CC$ and the action on this line is again by rank.

Apply Lemma~\ref{bottboundary} after taking coefficients.
The least allowed $d$ for a single $A$ is
$\max(0,h(P_{\ZZ}\otimes_{H\ZZ}HA))$. This proves the
rational formula by extension from $\QQ$ to $\CC$.
For finite coefficients the maximum is attained with
prime coefficients, by a composition series. These also
bound the result for $A=\ZZ$ since the homotopy groups
of $P_{\ZZ}$ are finitely generated. Thus they suffice
for every finitely generated $A$ and then every $A$ by
filtered colimits. The bound is finite by perfectness.
\end{proof}

\subsection{Negative algebraic groups determine the comparison dimension}
For smooth proper categories in this subcategory the upper
bound in Theorem~\ref{qlformula} can be read off from the
opposite end of algebraic $K$-theory. For a spectrum $V$ write
\[
             d_-(V)=\sup\bigl(\{0\}\cup
                       \{n>0\mid\pi_{-n}V\ne0\}\bigr).
\]

\begin{corollary}\label{depth}
Let $\B$ be smooth proper over $\CC$ with
$M_\B\in\thick(\one)$. Then
\begin{align*}
 \dim_{\rm QL}(\B)=\dim_{\rm sQL}(\B)&=d_-(K(\B)),\\
 \dim_{\rm sQL,\QQ}(\B)&=d_-(K(\B)_\QQ).
\end{align*}
\end{corollary}
\begin{proof}
Write $P=K(\B)$, $R=K(\CC)$ and $V_F=P\otimes_R HF$
for $F=\QQ$ or $\mathbb F_\ell$, using rank. Each $V_F$
is self-dual over $HF$. Indeed the operation of taking
opposites from Proposition~\ref{summand} fixes the unit.
On its thick subcategory it is therefore extension along
the induced automorphism of $R$, by checking first on the
generator. This automorphism is the identity on $\pi_0R$,
so it leaves the rank map to $HF$ unchanged. On the other
hand $M_{\B^\op}\simeq M_\B^\vee$. This proves self-duality
after extension to $HF$ by Lemma~\ref{monogenic}.

Hence the greatest and least degrees of $V_F$ are negatives
of one another if $V_F\ne0$. For nonzero $P$, let $a$ be
its least degree, which exists by perfectness and connectivity
of $R$. Extension to $H\ZZ$ preserves $\pi_a$ and creates
no lower group, by the bottom-degree tensor product formula.
Thus $\pi_aP$ is a nonzero finitely generated abelian group.
For some prime $\ell$ its reduction modulo $\ell$ is nonzero,
and this is $\pi_aV_{\mathbb F_\ell}$. All other primes give
zero below $a$ as well. This proves the first formula by
Theorem~\ref{qlformula}. The rational version follows by
applying the same bottom-degree argument over $R_\QQ$
and using $\HH(\B)\simeq V_\QQ\otimes_{H\QQ}H\CC$,
where $V_\QQ=P\otimes_R H\QQ$. Zero spectra
give dimension zero in both formulas.
\end{proof}

\subsection{An arbitrarily large gap with the rational comparison}
The dimensions can grow even when Hochschild homology is
concentrated in degree zero.

\begin{proposition}\label{gaps}
There is a smooth proper $\CC$-linear category $\mathcal E$
such that for every $n\ge1$,
\[
\begin{aligned}
 K_{-n}(\mathcal E^{\otimes n})&=\ZZ/2,\\
 \dim_{\rm QL}(\mathcal E^{\otimes n})
   =\dim_{\rm sQL}(\mathcal E^{\otimes n})&=n,\qquad
 \dim_{\rm sQL,\QQ}(\mathcal E^{\otimes n})=0 .
\end{aligned}
\]
The cofiber of the comparison with coefficients in
$\mathbb F_2$ is nonzero in degree $n-2$.
\end{proposition}
\begin{proof}
In Theorem~\ref{action} take $\LL=\Perf(\CC)$ and $T=[1]$.
The shift acts by $-1$, hence the output $\mathcal E$ has
\begin{equation}\label{torsion}
     M_{\mathcal E}\simeq\one^{\oplus b}\oplus
               (\one/2)\oplus\Sigma^{-1}(\one/2),\qquad
            \one/2=\cofib(2\colon\one\to\one).
\end{equation}
The bottom group of its $K$-theory is $\ZZ/2$ in degree
$-1$. The bottom group of a tensor product of bounded below
modules over a connective ring is the tensor product of the
bottom groups over $\pi_0$ in the sum of the bottom degrees,
provided that tensor product is nonzero. This gives the
first assertion by Lemma~\ref{monogenic}.
After reduction to $\mathbb F_2$ the top degree in
\eqref{torsion} is one, attained by a single copy of
$\Sigma H\mathbb F_2$. Over every other prime field and over
$\QQ$ the two torsion terms disappear. Now take tensor powers
and apply Lemma~\ref{bottboundary} and Theorem~\ref{qlformula}.
\end{proof}

For comparison the three dimensions of $\C_\CC^{\otimes n}$
are all $n$ by \eqref{mainsplit}. For $\A_\CC(u)$ with
$u\in K_i(\CC)$, $i>0$, they are all $i+1$. Indeed the
input of Theorem~\ref{closure} has top degree $i$ over
each coefficient field after reduction. The cofiber in
\eqref{actionformula} increases this by at most one, and
$N_u$ attains $i+1$ since $u$ maps to zero over each
coefficient field.
\appendix
\section{Free attachments and the diagonal}\label{cells}

The appendices use $k=\ZZ$ throughout.
Theorem~\ref{spheres} requires two spherical objects with
the same class. We construct them in Appendices~\ref{cells}--\ref{compact}.
The construction adapts the filtration method of
\cite[\S\S8--10]{N}. Here the starting algebra is a product
of polynomial algebras and we follow both residue modules
through a single filtration. We first record how imposing
a nullhomotopy affects modules and the diagonal of an algebra.

\subsection{Specifying an action and specifying a nullhomotopy}
The discussion applies in $k$-modules, graded $k$-modules and
filtered $k$-modules. In any of these symmetric monoidal
categories let $B$ be an algebra and $P$ a $B$-bimodule.
Write $T_B(P)$ for the tensor algebra under $B$ on $P$.
We use left modules in the construction.

\begin{lemma}\label{freealg}
The functor
\[
    P\longmapsto T_B(P)=\bigoplus_{n\ge0}P^{\otimes_B n},
                \qquad P^{\otimes_B0}=B,
\]
is left adjoint to the functor taking an algebra under $B$
to its underlying $B$-bimodule.
\end{lemma}
\begin{proof}
Use the free associative algebra in bimodules
\cite[Proposition~4.1.1.18]{HA}, with multiplication by
concatenation. We verify its universal property under $B$.
For $P=B\otimes W\otimes B$ the natural map
\[
        B\amalg T_k(W)\longrightarrow T_B(B\otimes W\otimes B)
\]
is an equivalence. For free $B$ this follows by separating
a word at each occurrence of a letter from $W$. The general
case follows by resolving $B$ simplicially by free algebras,
since both sides preserve geometric realizations in $B$.
The adjunction follows for free bimodules, and then for all
bimodules by their simplicial free resolution. Indeed the
displayed tensor power formula preserves geometric realizations
in $P$, which are computed on underlying objects.
\end{proof}

\begin{definition}\label{rel}
For a bimodule map $f\colon P\to B$ put
\[
                  B/\!/f=B\amalg_{T_B(P)}B,
\]
using the maps extending $f$ and zero. Equivalently a map
from $B/\!/f$ to an algebra $D$ under $B$ is a nullhomotopy
of the composite $P\to B\to D$ as a $B$-bimodule map.
In particular $B/\!/0=T_B(P[1])$.
\end{definition}

\begin{lemma}\label{freehom}
A $T_B(P)$-action on a $B$-module $X$ is specified by a map
$\mu_X\colon P\otimes_B X\to X$ of left $B$-modules. For two
such modules there is a fiber sequence
\[
 \Hom_{T_B(P)}(X,Y)\longrightarrow\Hom_B(X,Y)
                     \longrightarrow\Hom_B(P\otimes_B X,Y)
\]
with last map $g\mapsto g\mu_X-\mu_Y(1\otimes g)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{freealg}, mapping $T_B(P)$ under $B$ to the
endomorphism algebra of $X$ gives a map of bimodules from
$P$ to that algebra, equivalently the stated action.
Apply this description also to an arrow $g\colon X\to Y$.
An action on the arrow with fixed endpoint actions gives
exactly a path between $g\mu_X$ and $\mu_Y(1\otimes g)$.
Here the endomorphism description of actions
\cite[Corollary~4.7.1.41]{HA} applies to diagrams using their
pointwise tensor action. Applying the same formula with $X$ tensored by a parameter
gives the statement on morphism objects by Yoneda. It also
gives the formula on internal morphisms in graded modules,
by allowing a graded parameter.
\end{proof}

\begin{lemma}\label{killhom}
A $(B/\!/f)$-module is a $B$-module $X$ with a specified
$B$-linear nullhomotopy of $P\otimes_B X\to X$ induced by $f$.
For two such modules there is a natural fiber sequence
\begin{equation}\label{omega}
 \Hom_{B/\!/f}(X,Y)\longrightarrow\Hom_B(X,Y)
              \longrightarrow\Hom_B(P\otimes_B X,Y)[-1].
\end{equation}
\end{lemma}
\begin{proof}
Mapping the pushout into endomorphism algebras, including
those of diagrams, identifies the module category with the
pullback of two copies of $B$-modules over $T_B(P)$-modules.
This proves the first statement. Use the chosen paths to
identify the two restricted actions with the zero action.
By Lemma~\ref{freehom} the morphism object over $T_B(P)$
then has the form
\[
             \Hom_B(X,Y)\oplus\Hom_B(P\otimes_B X,Y)[-1].
\]
The two maps into it are sections of the first projection.
Their pullback is the fiber of the difference of their second
coordinates. This is \eqref{omega}, naturally in both variables
since the paths are part of the module actions.
\end{proof}

\subsection{Free cells}
A finite cell module over an algebra is obtained from zero by
a finite filtration with successive cofibers shifts of the free
module. In the graded or filtered setting we also allow shifts
of the auxiliary index. Finite cell modules are closed under
shifts, finite sums, fibers and cofibers. For example the cofiber
of $X\to Y$ is an extension of $X[1]$ by $Y$, and one concatenates
the two filtrations. We specify explicitly when retracts are
allowed.

\begin{definition}\label{attach}
A free algebra cell with generator $L$, a shifted copy of $k$,
is attached to $B$ by choosing $L[-1]\to B$ and forming
\[
               B'=B\amalg_{T_k(L[-1])}k
\]
with the augmentation on the right. This is Definition~\ref{rel}
for $P=B\otimes L[-1]\otimes B$ by adjunction.
A finite cell algebra is built from $k$ by finitely many such
steps, allowing the same auxiliary shifts as for modules.
We allow finite direct sums of cells in a single step.
\end{definition}

\begin{lemma}\label{diagonalattach}
For an attachment as above there is a cofiber sequence of
$B'$-bimodules
\begin{equation}\label{attseq}
 B'\otimes L\otimes B'\longrightarrow B'\otimes_B B'
                         \xrightarrow{\ \rm mult\ }B'.
\end{equation}
In particular the diagonal of a finite cell algebra is a
finite cell bimodule. Its filtration starts with the free
bimodule mapping by multiplication and has one further term
with generator $L[1]$ per cell.
\end{lemma}
\begin{proof}
For a $B'$-module $X$, regard \eqref{omega} as a formula in
the variable $Y$. Induction to $B'$ and Yoneda give a
cofiber sequence
\[
 B'\otimes L\otimes X\longrightarrow B'\otimes_B X
                              \longrightarrow X .
\]
Take $X=B'$ and retain its right action by naturality.
Equivalently one may use \eqref{omega} with a commuting
right action throughout. This gives \eqref{attseq}.
The middle term is the extension of the previous diagonal in
both variables. Extending a free bimodule gives a free bimodule,
and carries multiplication to the first stage of the new
multiplication map. Induction proves the assertion.
\end{proof}

\section{A finite cell presentation of two polynomial algebras}\label{matrix}

We begin the construction of the two spherical objects in
Theorem~\ref{spheres}. The algebra from which we start has
two idempotents. We need a presentation by cells over the
ground ring so that we can assign a positive filtration degree to
every generator. In particular the filtration must start
with a single copy of $k$.

\begin{proposition}\label{matrixthm}
For $e=0,2$ the algebra $k[t]\times k[t]$, with $|t|=e$
on both factors, is a finite cell algebra over $k$.
\end{proposition}

The issue of passing from retracts to finite cell objects
is related to the finiteness obstruction considered by Efimov
\cite[\S6]{Ef}. We give the construction for these algebras.

\subsection{One idempotent and its relation}
Put $A=k\times k$. Start with the free algebra on $x$ in
degree zero and attach one cell killing $x^2-x$. Denote the
resulting algebra by $F$. It is connective, and
\[
              \pi_0 F=k[x]/(x^2-x)=A
\]
since $\pi_0$ preserves pushouts of connective algebras.

\begin{lemma}\label{sectionmatrix}
The map $F\to A$ has a section as a map of algebras.
\end{lemma}
\begin{proof}
On the free right $F$-module take the telescopes of left
multiplication by $x$ and $1-x$. The map from $F$ to their
direct sum is an equivalence, since on homotopy groups it
is the splitting given by complementary projectors.
The two projections define a left action of $A$ on $F$,
hence a map $A\to\End_F(F)=F$. Its composite with $F\to A$
is the identity on $\pi_0$, which suffices since $A$ is discrete.
\end{proof}

\begin{lemma}\label{firstbar}
Let $P=\pi_1 F$ as an $A$-bimodule, using the section.
Then
\[
           F\simeq T_A(P[1]),\qquad
           A\otimes_F A\simeq A\oplus P[2]
\]
as augmented algebras over $A$ and as $A$-bimodules,
respectively. The second object is a finite cell $A$-bimodule.
\end{lemma}
\begin{proof}
Put $I=\fib(F\to A)$. By Lemma~\ref{diagonalattach} and
base change on the two sides of the diagonal,
$A\otimes_F A$ has a finite filtration by free bimodules in
homotopy degrees $0,1,2$. These come from the initial
bimodule, the letter $x$ and the cell killing $x^2-x$.

The first term of
\[
              A\otimes_F I\longrightarrow A\longrightarrow A\otimes_F A
\]
is $1$-connective, since $I$ is. The upper bound just proved
shows that its only possible homotopy group is $\pi_1$.
This group is $P$, since extension along a map of connective
algebras inducing an isomorphism on $\pi_0$ preserves the
lowest homotopy group of a bounded below module.
This last assertion follows by shifting to the connective
case and using the tensor product formula for $\pi_0$.
In particular reduction to $A$ detects equivalences between
bounded below $F$-modules. The sequence gives the claimed
bimodule formula since $A$ is projective over $A^{\rm e}=k^4$.
Also $P$ is projective over $k^4$. Indeed it is the top
homotopy group of the three-term free filtration of
$A\otimes_F A$, hence a subgroup of a finite free group
on each component. Each such subgroup is free over $\ZZ$.

Choose an $A$-bimodule map $P[1]\to I$ inducing the identity
on $\pi_1$, using projectivity of $P$. Multiplication gives
\[
                       F\otimes_A P[1]\longrightarrow I .
\]
This map is an equivalence after reduction to $A$, hence
already an equivalence. Thus the induced algebra map
$T_A(P[1])\to F$ identifies the decompositions into the unit
and words of positive length. More explicitly, the section
gives $F\simeq A\oplus(F\otimes_A P[1])$. Iterating this
identity $m$ times leaves a remainder
$F\otimes_A(P[1])^{\otimes_A m}$ which is $m$-connective.
The algebra map is therefore an equivalence on every homotopy
group.
\end{proof}

\subsection{Replacing the generator by the polynomial variable}
The next elementary observation keeps track of free cells.

\begin{lemma}\label{even}
If $X\oplus Y$ is a finite cell module, then
$X[-2]\oplus Y$ is a finite cell module.
\end{lemma}
\begin{proof}
The fiber of $0_X\oplus\id_Y$ is $X\oplus X[-1]$.
The fiber of $X\oplus Y\to X\oplus X[-1]$ given by the
identity on $X$ and zero elsewhere is $X[-2]\oplus Y$.
\end{proof}

\begin{lemma}\label{relativecells}
If $M\to M'$ is a map of $A$-bimodules with finite cell
cofiber, then $T_A(M')$ is obtained from $T_A(M)$ by finitely
many free algebra cell attachments over $k$.
\end{lemma}
\begin{proof}
Pull back the cell filtration of the cofiber along the map
from $M'$. Each step kills a map from a shifted free bimodule
$A\otimes L[-1]\otimes A$. By Lemma~\ref{freealg}, $T_A$ is
a left adjoint and carries this bimodule to
$A\amalg T_k(L[-1])$. Thus each resulting pushout is an
attachment as in Definition~\ref{attach}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{matrixthm}]
The zero map $P[1]\to A[-e]$ has cofiber
$A[-e]\oplus P[2]$. This is finite cell by
Lemmas~\ref{firstbar} and~\ref{even}. Lemma~\ref{relativecells}
now constructs
\[
            T_A(A[-e])=k[t]\times k[t]
\]
by attaching cells to $T_A(P[1])\simeq F$. The algebra $F$
was itself made with two cells.
\end{proof}

\section{The two residues after imposing a nullhomotopy}\label{obstruction}

Put $e=2$ or $0$, and let
\[
       d=3-2e,\qquad R_e=k[t],\qquad |t|=e,\qquad
       B=R_e\times R_e .
\]
For $a=0,1$ let $V_a$ be $k$ with the action of $B$
obtained by projection onto factor $a$ followed by $t\mapsto0$.
We will arrange the two self-map degrees of
Definition~\ref{def:spherical} while keeping the objects
orthogonal. The ambient proper category will be built in
Appendix~\ref{compact}.

Write $t$ also for $(t,t)$ in $B$. Use this central variable as a bimodule map
\[
                 f\colon B[-e]\xrightarrow{\ t\ } B,
            \qquad \Pi_\infty=B/\!/f .
\]
The augmentation $B\to k\times k$ supplies a nullhomotopy of
the action of $t$ on each $V_a$. This gives $\Pi_\infty$-modules
$U_{a,\infty}$ by Lemma~\ref{killhom}. Between distinct residues
both terms on the right of \eqref{omega} vanish. Thus the two
objects remain orthogonal.

Fix one of them and abbreviate $V=V_a$, $U_\infty=U_{a,\infty}$,
$E=\End_B(V)$.

\begin{lemma}\label{twoline}
There is a fiber sequence
\begin{equation}\label{restrictiontoE}
          \End_{\Pi_\infty}(U_\infty)
                      \longrightarrow E\longrightarrow E[e-1].
\end{equation}
One has $E\simeq k\oplus k[e-1]$, and the last arrow induces
an isomorphism on $H^{1-e}$.
\end{lemma}
\begin{proof}
The sequence is \eqref{omega}. On the chosen factor the
module $V$ is $k$ over $R_e$. Apply
$\Hom_{R_e}(-,k)$ to
$R_e[-e]\xrightarrow{t}R_e\to k$ to compute $E$.

We check the asserted isomorphism on the two free lines
after reduction to every prime field $\mathbb F_p$.
These computations commute with reduction since $V$ is
perfect over $B$ and the maps in \eqref{omega} are constructed
by tensor products and composition. Temporarily write $k$
for $\mathbb F_p$. A generator in degree $1-e$ is the
connecting map of
\begin{equation}\label{extension}
             k[-e]\longrightarrow R_e/(t^2)
                         \longrightarrow k\longrightarrow k[1-e].
\end{equation}
In fact the arrow is nonzero, since multiplication by $t$
on the middle term is nonzero on cohomology whereas on
$k[-e]\oplus k$ it is zero. If this arrow lifted to the first
term of \eqref{restrictiontoE}, its fiber would lift as well.
But every $\Pi_\infty$-module has a nullhomotopy of the
action of $t$ by Lemma~\ref{killhom}. This excludes the
middle term of \eqref{extension}.
The map on the two lines is therefore invertible over
every $\mathbb F_p$, hence also over $\ZZ$.
\end{proof}

\begin{corollary}\label{endlines}
The unit and the boundary of \eqref{restrictiontoE} give
\[
              \End_{\Pi_\infty}(U_\infty)\simeq k\oplus k[-d].
\]
More precisely the boundary $E[e-2]\to\End_{\Pi_\infty}(U_\infty)$
is an isomorphism on $H^d$.
\end{corollary}
\begin{proof}
The two copies of the line in degree $1-e$ cancel by
Lemma~\ref{twoline}. The unit survives by restriction, and
the other line in the target has degree $2-2e$. The boundary
puts this line in degree $3-2e=d$.
\end{proof}

There is a reason for writing the relation in terms of the
diagonal before passing to a filtration. For a smooth algebra
$B$ put
\[
            \Theta_B=\Homint_{B^{\rm e}}(B,B^{\rm e})
\]
with its right $B^{\rm e}$-action read as a bimodule action by
interchanging the sides. We call this the inverse dualizing
bimodule. The underline denotes the internal morphism object
in the coefficient category, so it retains any auxiliary grading.

\begin{lemma}\label{dualpoly}
For the algebra $B$ above there are equivalences
\[
           \Theta_B\simeq B[e-1],\qquad
           \Theta_B[d-2]\simeq B[-e].
\]
\end{lemma}
\begin{proof}
For $R_e$ the diagonal is the cofiber of multiplication by
$t_1-t_2$ from $R_e^{\rm e}[-e]$ to $R_e^{\rm e}$.
Dualizing gives the fiber of the same multiplication
from $R_e^{\rm e}$ to $R_e^{\rm e}[e]$, hence $R_e[e-1]$.
For $B$ the diagonal is the direct sum of these two
diagonals on the two matching factors of $B^{\rm e}$. It
vanishes on the two crossed factors. The same decomposition
holds after dualizing. Now use $d=3-2e$.
\end{proof}

Fix such an identification and regard $f$ as a map
$\Theta_B[d-2]\to B$. The pushout is the algebra underlying
a deformed Calabi--Yau completion in the sense of Keller
\cite{Ke}. We will prove the particular duality statements
we need directly. In particular we require no assertion
about a Calabi--Yau structure on a deformed completion.
\section{Duality for the associated graded algebra}\label{duality}

The proof of sphericity will compare the maps from a residue
to consecutive filtered free modules. We give the calculation
on the associated graded that makes this possible.

Here $T$ is an algebra with perfect diagonal, in $k$-modules
or in integer-graded $k$-modules. For a perfect $T$-bimodule $M$
write $M^!$ for its dual over $T^{\rm e}$ with sides interchanged,
and put $\Theta=T^!$. We use internal morphisms, which retain
the grading. Write $X^\vee$ for the dual over $k$.

\begin{lemma}\label{dualformula}
Let $X$ be a left $T$-module perfect over $k$. Then
\begin{equation}\label{dualcalculation}
          \Theta\otimes_T X\simeq\Homint_{T^\op}(X^\vee,T).
\end{equation}
In particular $\Theta\otimes_T X$ is perfect over $T$ and
for any left $T$-module $L$ one has
\begin{equation}\label{seconddual}
    \Homint_T(\Theta\otimes_T X,L)\simeq X^\vee\otimes_T L .
\end{equation}
\end{lemma}
\begin{proof}
For every perfect bimodule $M$ there is a natural equivalence
\[
       M^!\otimes_T X \simeq
            \Homint_{T^\op}(X^\vee\otimes_T M,T).
\]
The map evaluates $M^!$ on $M$, then uses the two resulting
copies of $T$ for the action on $X$ and the output in $T$,
pairing $X$ with $X^\vee$. For the free bimodule the formula
is the identification of both sides with $T\otimes_k X$.
It passes to finite constructions, grading shifts and retracts.
Take $M=T$ to get \eqref{dualcalculation}.

The module $X^\vee$ is perfect over $T^\op$ since one can
tensor it with a finite construction of the diagonal,
allowing retracts. Duality of perfect modules now gives
\eqref{seconddual}.
\end{proof}

\begin{corollary}\label{traceforget}
The map $\Theta\to T^{\rm e}$ dual to multiplication
$T^{\rm e}\to T$ induces, after tensoring with $X$ and
mapping into $X$, the dual of the forgetful map
$\Endint_T(X)\to\Endint_k(X)$.
\end{corollary}
\begin{proof}
By naturality in $M$ in the proof of Lemma~\ref{dualformula},
the induced map is $X^\vee\otimes_k X\to X^\vee\otimes_T X$.
Its dual is the forgetful map by adjunction.
\end{proof}

\begin{lemma}\label{opposite}
Suppose $T$ is in nonnegative grading degrees, $X$ is perfect
over $k$ and $Y$ is bounded below in the grading with perfect
$k$-module in each grading degree. Then tensoring with $\Theta$
induces an equivalence
\[
    \Homint_T(X,Y)\iso
       \Homint_T(\Theta\otimes_T X,\Theta\otimes_T Y).
\]
\end{lemma}
\begin{proof}
If $Y$ is perfect over $k$, formula \eqref{dualcalculation}
identifies the functor on these objects with the composite
of two fully faithful dualities, first over $k$ and then
over $T^\op$. The comparison holds in every grading degree
by shifting $X$.

In general take the quotients $Y_{\le m}$ by the grading
degrees above $m$. These degrees form a submodule since
$T$ is nonnegatively graded. Each quotient is perfect over
$k$, and $Y\simeq\lim_m Y_{\le m}$. The same limit formula
holds after tensoring with $\Theta$. Indeed $\Theta$ is bounded
below in the grading since it is a perfect bimodule. If its
lower bound is $b$, the fiber after tensoring the map to
$Y_{\le m}$ is in grading degrees $>m+b$ by the bar formula.
Thus the tower stabilizes in each grading degree. Take
limits of the comparisons for $Y_{\le m}$.
\end{proof}

Write $\langle j\rangle$ for the shift placing grading degree
zero in degree $j$. The cohomological shift is still $[j]$.

\begin{proposition}\label{comparegr}
Suppose $T$ is nonnegatively graded with perfect terms and
$X$ is a $T$-module in grading degree zero, perfect over $k$.
Let $M=\Theta[d-1]\langle N\rangle$ have strictly positive
grading degrees and put $Z=T_T(M)$. View $X$ as a $Z$-module
by the augmentation. Then
\begin{equation}\label{gradedhom}
              \Homint_Z(X,Z)\simeq X^\vee[-d]\langle -N\rangle .
\end{equation}
In particular the maps preserving grading from $X$ to
$Z\langle s\rangle$ vanish for $s\ne N$.
\end{proposition}
\begin{proof}
The pieces of $Z$ are perfect over $k$ since $M$ is a perfect
bimodule in strictly positive degrees. Indeed only finitely
many tensor powers contribute in any fixed grading degree,
and a finite construction from free bimodules computes
each power with perfect terms.

Decompose $Z=T\oplus (M\otimes_T Z)$ by word length.
Lemma~\ref{freehom} expresses the left side of
\eqref{gradedhom} as the fiber of
\[
       \Homint_T(X,Z)\longrightarrow
                 \Homint_T(M\otimes_T X,Z).
\]
Up to sign the map tensors with $M$ and multiplies in $Z$,
since $M$ acts by zero on $X$. Its component of length zero
is zero. Its component in $M\otimes_T Z$ is an equivalence
by Lemma~\ref{opposite}, as the two shifts of $M$ cancel.
The fiber is therefore
$\Homint_T(M\otimes_T X,T)[-1]$. Apply \eqref{seconddual}.
\end{proof}

\section{Two spherical objects with identical classes}\label{compact}

We will use finitely many filtration terms of a lift of
$\Pi_\infty$. The last term gives the trace pairing directly.
Proposition~\ref{comparegr} lets us move this pairing to the
other terms.

\subsection{Filtrations on a finite cell algebra}
Use increasing filtrations indexed by the integers with their
convolution tensor product. Equivalently, these are graded
modules over $k[h]$ with $h$ of filtration degree one and
cohomological degree zero. Write $F_s X$ for a term,
$X\langle s\rangle$ for the shift with
$F_j(X\langle s\rangle)=F_{j-s}X$, and $I_s W$
for the free filtered object on $W$ starting at $s$.
Taking the colimit $X_\infty$ and taking associated graded
$\gr X$ are symmetric monoidal and preserve colimits. They
amount respectively to setting $h=1$ and $h=0$. We write
$\Hom$ for maps preserving filtration or weight, as opposed to
the internal $\Homint$ of Section~\ref{duality}.

\begin{lemma}\label{spread}
Let $B$ be a finite cell algebra over $k$. There is a
filtered algebra $\fB$ with colimit $B$ built by the same
cell attachments at positive filtration degrees $w_i$, such that
$\gr\fB$ is a free algebra on the associated graded cells.
Its filtration starts at zero with $k$, and every term is
perfect over $k$.

The diagonal of $\fB$ is finite cell over $\fB^{\rm e}$,
with first cell in filtration degree zero and all others in
degrees $w_i$. The dual $\Theta_{\fB}$ commutes with passage
to the colimit and to associated graded. The fiber of
$\Theta_{\fB}\to\fB^{\rm e}$ is built from bimodule cells
in degrees $-w_i$.
\end{lemma}
\begin{proof}
Each attaching map from a shifted copy of $k$ into the previous
algebra factors through a finite filtration term by compactness.
Use any strictly larger positive integer $w_i$ for the next
attachment. The attaching map is now zero on associated
graded, so that the new cell is free there.
In each filtration degree the resulting words are finite
in number since all $w_i>0$. Successive cofibers give the
claims on filtration terms.

Apply Lemma~\ref{diagonalattach} and dualize its filtration.
Duals of finite cell modules commute with the two changes
of scalars since the assertion holds for the free module
and passes through finite cofiber sequences.
\end{proof}

\subsection{Lifting the relation}
Return to $B,V_0,V_1,e,d$ and $f\colon\Theta_B[d-2]\to B$ of
Section~\ref{obstruction}. Choose $\fB$ by
Proposition~\ref{matrixthm} and Lemma~\ref{spread}.
For a sufficiently large positive integer $N>\max_i w_i$ put
\[
          \fP=\Theta_{\fB}[d-2]\langle N\rangle .
\]

\begin{lemma}\label{liftmap}
For all sufficiently large $N$ there is a map
$\tilde f\colon\fP\to\fB$ of filtered bimodules lifting $f$
and zero on associated graded.
\end{lemma}
\begin{proof}
For any finite cell filtered bimodule $J$ the natural map
\[
 \colim_n\Hom_{\fB^{\rm e}}(J\langle n\rangle,\fB)
       \longrightarrow\Hom_{B^{\rm e}}(J_\infty,B)
\]
is an equivalence. For a free cell it is the definition of
the colimit of the filtration, and both sides are exact in
$J$. Apply this with $J=\Theta_{\fB}[d-2]$ and take $\pi_0$.
After lifting once, precompose with the transition
$J\langle n+1\rangle\to J\langle n\rangle$ given by $h$.
This retains the same unfiltered map and kills the associated
graded map.
\end{proof}

Form the filtered algebra $\Pi=\fB/\!/\tilde f$. Its colimit
is $\Pi_\infty$ and, with $T=\gr\fB$, its associated graded is
\begin{equation}\label{zform}
          Z=\gr\Pi\simeq T_T(\Theta_T[d-1]\langle N\rangle).
\end{equation}
The tensor generator in \eqref{zform} has strictly positive
filtration degrees by the bound on $N$. Thus $F_0\Pi=k$
and each $F_j\Pi$ is perfect over $k$. Indeed $\fP$ is built
from finitely many induced cells in degrees $N$ and $N-w_i$.
Their tensor powers on associated graded are termwise perfect
and only finitely many powers occur in a fixed degree.
All pushouts are formed in nonnegative filtration degrees,
since this condition is closed under tensor products and
colimits.

\subsection{The two filtered residue modules}
For each $a=0,1$ put $U_a=I_0V_a$ with the $\fB$-action
obtained by evaluating on $V_a$ after forgetting the filtration.
Thus $F_s U_a=k$ for $s\ge0$ and is zero for $s<0$.

\begin{lemma}\label{constant}
If $S$ is an algebra in nonnegative filtration degrees, $M$
a left module in nonnegative filtration degrees and $Y$ a
left $S_\infty$-module, then
\[
      \Hom_S(M,I_0 Y)\simeq\Hom_{S_\infty}(M_\infty,Y).
\]
\end{lemma}
\begin{proof}
On nonnegative filtrations $I_0$ is the constant diagram,
right adjoint to the colimit. The module statement follows
on free modules by adjunction and in general by the simplicial
free module resolution. All its terms still have nonnegative
filtration degrees.
\end{proof}

By Lemma~\ref{constant} the nullhomotopy of the action of
$f$ on $V_a$ lifts to a nullhomotopy of the action of
$\tilde f$ on $U_a$. Here $\fP\otimes_{\fB}U_a$ is in
nonnegative filtration degrees. We obtain a $\Pi$-module
structure by Lemma~\ref{killhom}. Lemma~\ref{constant} gives
\[
       \Hom_\Pi(U_a,U_b)\simeq
                  \Hom_{\Pi_\infty}(U_{a,\infty},U_{b,\infty}).
\]
By Appendix~\ref{obstruction} the objects are orthogonal and
each has endomorphism module $k\oplus k[-d]$.

For the rest of the proof fix $a$ and abbreviate
$V=V_a$, $U=U_a$ and $E=\End_B(V)$.
Under these identifications the boundary in \eqref{omega}
for $X=Y=U$ becomes the boundary in
Corollary~\ref{endlines}. Its source is naturally
\begin{equation}\label{normalize}
   \Hom_{\fB}(\fP\otimes_{\fB} U,U)[-2]
     \simeq \Hom_B(\Theta_B\otimes_B V,V)[-d]
     \simeq E^\vee[-d].
\end{equation}
The last equivalence uses \eqref{seconddual}. Choose the
trace on $\End_\Pi(U)$ whose composite with this boundary
is evaluation at $\id_V\in H^0 E$. This is possible since
the boundary is an isomorphism on $H^d$ and $H^0 E=k$.

\subsection{The exceptional collection}
Inside filtered left $\Pi$-modules take
\[
        P_s=\Pi\langle s\rangle,\qquad
        \D=\thick(P_0,\ldots,P_N).
\]

\begin{lemma}\label{collection}
The category $\D$ is smooth proper, with full exceptional
collection $P_N,\ldots,P_0$. It contains $U$, and
$\Hom_\D(P_s,U)\simeq V$ for each $s$.
\end{lemma}
\begin{proof}
Maps out of $P_s$ evaluate $F_s$. Thus
$\Hom_\Pi(P_s,P_l)=F_{s-l}\Pi$, which gives exceptionality,
semiorthogonality and properness. A proper category generated
by a finite exceptional collection is smooth. For instance,
successively projecting away the exceptional objects filters
the identity by functors $X\mapsto\Hom(P,X)\otimes Q$
with $P,Q$ in the category. Their kernels are compact.
Here the projection to the right orthogonal of an exceptional
object $P$ is the cofiber of evaluation, and one removes
the objects from last to first.

To see membership, tensor the diagonal filtration from
Lemma~\ref{spread} with $U$ over $\fB$. It builds $U$ as a
$\fB$-module from free cells tensored with $V$ at indices
$0,w_i$. The dual filtration similarly builds
$\fP\otimes_{\fB}U$ at indices $N,N-w_i$. Sequence
\eqref{omega} and induction to $\Pi$ express $U$ as a
cofiber in the sequence
\[
 \Pi\otimes_{\fB}(\fP\otimes_{\fB} U)[1]\longrightarrow
       \Pi\otimes_{\fB} U\longrightarrow U .
\]
All indices belong to $[0,N]$. Finally $F_s U=V$ throughout
this interval.
\end{proof}

\begin{lemma}\label{top}
The trace pairing for $U$ is perfect on $P_N$.
\end{lemma}
\begin{proof}
Recall $P_N=\Pi\langle N\rangle$. The cells just computed give $\Hom_{\fB}(U,P_N)=0$.
In computing $\Hom_{\fB}(\fP\otimes_{\fB}U,P_N)$ all
cells strictly below $N$ contribute zero as well. Thus
precomposition with the dual of multiplication
$\Theta_{\fB}\to\fB^{\rm e}$ and the boundary of
\eqref{omega} give equivalences
\[
 V^\vee[-d]\ \xrightarrow{\ \sim\ }\
 \Hom_{\fB}(\fP\otimes_{\fB}U,P_N)[-2]
       \ \xrightarrow{\ \sim\ }\ \Hom_\Pi(U,P_N).
\]
Here $F_NP_N=k$ and the first arrow uses the cell in degree $N$.

Postcompose with a map $P_N\to U$. By naturality of the
boundary and \eqref{normalize}, the resulting pairing before
evaluation at the identity is
\[
        V^\vee\otimes V \longrightarrow E^\vee
\]
with shift $[-d]$ understood. This is the dual of the
forgetful map $E\to\End_k(V)$ by Corollary~\ref{traceforget}.
Indeed on the degree-$N$ free cell postcomposition uses the
map $k=F_NP_N\to F_NU=V$, and the comparison with
\eqref{normalize} is passage to the colimit. Evaluation at
$\id_V$ is therefore the ordinary duality pairing. It is
perfect since $V=k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{spheres}]
For $0\le s<N$ the cofiber of $P_{s+1}\xrightarrow{h}P_s$
is the restriction of $Z\langle s\rangle$ from the associated
graded. It receives no maps from $U$, since by adjunction
\[
            \Hom_\Pi(U,Z\langle s\rangle)
               \simeq\Hom_Z(\gr U,Z\langle s\rangle)=0.
\]
In fact $\gr U$ is $V$ in filtration degree zero with
augmentation action, so Proposition~\ref{comparegr} applies
to \eqref{zform}. Hence the transition induces an equivalence
on maps from $U$. It also induces the identity of $V$ on
maps into $U$. Lemma~\ref{top} now gives a perfect pairing
on every generator, and then on all objects by exactness
and retracts.

This applies to both $U_0$ and $U_1$, which we have seen are
orthogonal. Lemma~\ref{collection} gives \eqref{twolines}
since the underlying module of both residues is $k$.
\end{proof}

\section{The quotient by two orthogonal spherical objects}\label{sec:sphere}

We turn to Proposition~\ref{periodicinput}. This appendix
proves that $p_-$ and $p_+$ are localizations and describes
their effect on morphisms in high and low degrees. The proof
adapts the one-object argument of \cite[\S2]{N} to the two
orthogonal objects of Theorem~\ref{spheres}. We include the
argument since we need simultaneous localization at both
periodic components.

\subsection{Computing morphisms in a Verdier quotient}
We recall the facts about Verdier quotients used throughout
\cite[\S5]{BGT}. A right module on a small stable category $\B$
is an exact linear functor $\B^\op\to\Mod_k$. Right modules form
$\Ind\B$, since the representables are compact and jointly detect
zero by Yoneda.

\begin{definition}[Local object]
Let $\A\subset\B$ be thick. An object $Z\in\Ind\B$ is
\emph{local} for this inclusion if $\Hom_{\Ind\B}(a,Z)$ vanishes
for every $a\in\A$.
\end{definition}

\begin{lemma}\label{lem:ind}
The Ind-extension of $\B\to\B/\A$ is a localization with kernel
$\Ind\A$. Its right adjoint identifies $\Ind(\B/\A)$ with the local
objects.
Conversely a localization of $\Ind\B$ whose kernel is generated by
objects compact in $\Ind\B$ induces a localization on compact objects.
\end{lemma}
\begin{proof}
A colimit-preserving functor on $\Ind\B$ kills $\Ind\A$ exactly when
its restriction to $\B$ kills $\A$. This identifies the presentable
quotient with $\Ind(\B/\A)$. Its right adjoint is the inclusion of
the right orthogonal to the kernel.
Conversely set $\A=\B\cap\ker L$ for the given localization $L$. By hypothesis $\A$ generates the kernel,
so the same description applies. The local objects are closed under
coproducts by compactness of the generators of the kernel. Thus the
right adjoint preserves colimits and the localization preserves compacts.
\end{proof}

We will use the following formula twice to compare quotient functors.

\begin{lemma}\label{lem:quotientfiber}
Let $T,X,Y\in\B$ and put $R=\End_\B(T)$. For the quotient
$q\colon\B\to\B/\thick(T)$ there is a natural fiber sequence
\[
 \Hom_\B(T,Y)\otimes_R\Hom_\B(X,T)
 \xrightarrow{\ \mathrm{composition}\ }\Hom_\B(X,Y)
 \xrightarrow{\ q\ }\Hom_{\B/\thick(T)}(qX,qY).
\]
\end{lemma}
\begin{proof}
The evaluation map $\Hom_\B(T,Y)\otimes_R T\to Y$ has local
cofiber. Indeed applying $\Hom_{\Ind\B}(T,-)$ gives an equivalence,
since compactness of $T$ lets us commute this functor with colimits.
The source lies in $\Ind(\thick(T))$, so the cofiber represents
the image of $Y$ under the quotient followed by the right adjoint of Lemma~\ref{lem:ind}.
Apply $\Hom_{\Ind\B}(X,-)$ and use compactness of $X$ in the same way.
\end{proof}

\subsection{The residue module for one spherical object}
Let $U$ be one of our $d$-spherical objects, where $d=-1$ or
$3$. Write $R=\End_\D(U)$, $\T=\Perf(R)$ and
$\cH=\{M\in\Mod_R\mid M\text{ is perfect over }k\}$.
The modules are right modules. The unit gives $H^0R=k$,
the group $H^d R$ is a line and all other groups vanish.

We use only these two lines and the bound $|d-1|\ge 2$.

\begin{lemma}\label{lem:resgen}
There exists a right $R$-module $\kappa$ with underlying $k$-module
$k$. Every object of $\cH$ is an iterated extension of its shifts.
There is a cofiber sequence
\begin{equation}\label{eq:residue}
            \kappa[-d]\longrightarrow R\longrightarrow\kappa
                       \xrightarrow{\ u\ }\kappa[1-d].
\end{equation}
\end{lemma}
\begin{proof}
Start with $M_0=R$ and set $h_j=1+(j+1)(d-1)$. Inductively form
\[
              R[-h_j]\longrightarrow M_j\longrightarrow M_{j+1}
\]
by killing a generator in degree $h_j$. Each $M_j$ has just two
lines, in degrees zero and $h_j$. Indeed the line in degree $h_j$
is removed and the other line of $R[-h_j]$ contributes in degree
$h_j+d-1=h_{j+1}$. These degrees move strictly away from zero.
Thus $\kappa=\colim_j M_j$ has the required underlying module.

For $0\ne M\in\cH$ let $a$ be the least degree of nonzero
cohomology for $d<1$, or the greatest for $d>1$. Each class
in degree $a$ gives a map $M_0[-a]\to M$. It extends to
$\kappa[-a]\to M$ since the obstructions lie in $H^{a+h_j}M=0$.
Use a finite set of generators of $H^aM$ and take the cofiber of the resulting sum of maps.
This removes $H^a$ and replaces $H^{a-1}$ by an extension
of a free group by $H^{a-1}$. The free group is the kernel
of the chosen surjection onto $H^aM$ over $\ZZ$.
For $d<1$ remove this new lowest free group at once using a
basis. For $d>1$ descend through the finitely many degrees,
using a basis for any free group left below the original
range. This proves generation. If $M$ has just one line
in degree $a$, the map for a generator is an equivalence
$\kappa[-a]\simeq M$. Apply the latter assertion to the fiber of
$R\to\kappa$ to obtain \eqref{eq:residue}.
\end{proof}

\begin{lemma}\label{lem:residue}
There are equivalences
\[
 \cH\simeq\Perf(k[u]),\qquad\cH/\T\simeq\Perf(k[u^{\pm1}]),
                  \qquad |u|=1-d .
\]
The first sends $\kappa$ to the free module and the quotient
functor inverts $u$.
\end{lemma}
\begin{proof}
Write $B=\End_R(\kappa)$. Applying $\Hom_R(-,\kappa)$ to the
construction of Lemma~\ref{lem:resgen} expresses $B$ as the limit
of a tower starting at $k$. The fiber at step $j$ is $k[h_j-1]$,
a single line in degree $(j+1)(1-d)$. These degrees differ from
each other and from zero by at least two. Thus at each step one
line is added, and in every fixed degree the tower stabilizes.
Consequently $B$ has one line in each degree $n(1-d)$ for $n\ge0$,
and zero cohomology elsewhere.

Applying the same functor to \eqref{eq:residue} gives
\[
                     B[d-1]\xrightarrow{\,u\,} B\longrightarrow k
\]
with the first map given by precomposition. It follows that the powers
of $u$ span all the lines, starting with the identity. The map from
the free $E_1$-algebra on this one generator to $B$ is therefore an
equivalence. By Lemma~\ref{lem:resgen}, mapping out of $\kappa$
gives the first assertion.

Now \eqref{eq:residue} identifies $R[1]$ with
the cofiber of $u$ on $\kappa$. Hence already this one
object generates exactly the subcategory corresponding to
$\thick(k[u]/u)$ in $\Perf(k[u])$. Inverting $u$ kills exactly the
localizing subcategory of all modules generated by this cofiber.
Indeed the local objects are those on which $u$ acts invertibly,
and inversion is the corresponding telescope. Apply Lemma~\ref{lem:ind}.
\end{proof}

\subsection{The restriction square for both objects}
We now use both objects $U_0,U_1$ on one side of the
construction, omitting the sign from the notation in
\eqref{restrsquare}. Thus $R_a=\End(U_a)$,
$\cH=\cH_0\oplus\cH_1$ and $\T=\T_0\oplus\T_1$.
Write $M_{Xa}=\Hom_\D(U_a,X)$, $M_X=(M_{X0},M_{X1})$
and $\bar X=qX$. By Lemma~\ref{lem:residue} we have the
square
\begin{equation}\label{eq:square}
\begin{array}{ccc}
 \D &\xrightarrow{\quad r\colon X\mapsto M_X\quad}&\cH\\[-2pt]
 {\scriptstyle q}\big\downarrow&&\big\downarrow{\scriptstyle \pi}\\
 \PP &\xrightarrow{\quad p\quad}&\Qtwo
\end{array}
        \qquad\PP=\D/\thick(U_0,U_1).
\end{equation}
Here $p\bar X=\pi M_X$ and $\pi$ inverts $u$ in both
components, identifying it with $\beta$ for $d=-1$ and with
$\beta^{-1}$ for $d=3$.

\begin{lemma}\label{lem:fib}
For $X,Y\in\D$ there is a fiber sequence
\begin{equation}\label{eq:fiber}
 \Hom_\D(X,Y)\longrightarrow
 \Hom_\PP(\bar X,\bar Y)\oplus\Hom_{\cH}(M_X,M_Y)
 \xrightarrow{\ p-\pi\ }\Hom_{\Qtwo}(p\bar X,p\bar Y).
\end{equation}
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:quotientfiber} on both vertical arrows of
\eqref{eq:square}, with $U_0\oplus U_1$ and $R_0\oplus R_1$.
By orthogonality their endomorphism algebra is $R_0\times R_1$.
The induced map on the fibers is the direct sum, for $a=0,1$,
of $M_{Ya}\otimes_{R_a}(-)$ applied to the composition map
\[
       \Hom_\D(X,U_a)\longrightarrow
          \Hom_{R_a}(M_{Xa},R_a)\simeq M_{Xa}^\vee[-d].
\]
The equivalence on the right uses the trace identification
$R_a\simeq R_a^\vee[-d]$ of right modules. Thus the composite
is an equivalence by Definition~\ref{def:spherical}. This
proves the claim.
\end{proof}

\begin{proposition}\label{prop:tails}
For $x,y\in\PP$ the groups $H^j\Hom_\PP(x,y)$ are finitely generated over $k$.
The map
\begin{equation}\label{eq:tail}
 H^j\Hom_\PP(x,y)\longrightarrow H^j\Hom_{\Qtwo}(px,py)
\end{equation}
has the following behavior depending on the spherical dimension.
\[
\begin{array}{c|c|c|c}
 d& |u|=1-d & j\ll0 & j\gg0\\ \hline
 -1& 2 &\text{isomorphism}&\text{source zero}\\
 3&-2 &\text{source zero}&\text{isomorphism}
\end{array}
\]
\end{proposition}
\begin{proof}
For $x=\bar X$ and $y=\bar Y$, properness of $\D$ makes the
second arrow in \eqref{eq:fiber} an isomorphism on cohomology outside
finitely many degrees. By Lemma~\ref{lem:residue}, the $\cH$ summand
maps by inverting $u$ on each component. For $d=-1$ the map $k[u]\to k[u^{\pm1}]$
is an isomorphism in nonnegative degrees and its source vanishes
in negative degrees. The corresponding statements in sufficiently
positive and sufficiently negative degrees hold for morphisms
between perfect modules by finite constructions and retracts.

Thus for $j\gg0$ the $\cH$ summand already accounts for the entire
target, while for $j\ll0$ only the $\PP$ summand remains. The degree
$|u|=-2$ for $d=3$ reverses the conclusions. Degreewise finiteness
follows from the same sequence. The assertions pass to retracts,
which accounts for all $x,y$.
\end{proof}

\subsection{Simultaneous localization}
\begin{lemma}\label{lem:telescope}
The map $p\colon\PP\to\Qtwo$ is a localization.
\end{lemma}
\begin{proof}
For $y\in\PP$ choose a multiple $i$ of $2$ sufficiently negative for
$d=-1$, or sufficiently positive for $d=3$. By
Proposition~\ref{prop:tails}, multiplication by $\beta^{i/2}$ on both components of $py$
lifts to a map $s\colon y\to y[i]$. Its cofiber is in $\ker p$.
Form the telescope in $\Ind\PP$
\[
 y'=\colim\big(y\longrightarrow y[i]\longrightarrow y[2i]
                     \longrightarrow\cdots\big).
\]
The cofiber of $y\to y'$ is in $\Ind(\ker p)$. For each $x\in\PP$,
\[
 \Hom(x,y')\simeq\colim_n\Hom_\PP(x,y[ni])
 \xrightarrow{\ \sim\ }\colim_n\Hom_{\Qtwo}(px,py[ni])
 \simeq\Hom_{\Qtwo}(px,py).
\]
Indeed \eqref{eq:tail} gives an isomorphism eventually in each fixed
degree and the transitions on the right are equivalences.
Thus $y'$ is local for $\ker p$. By Lemma~\ref{lem:ind} this computes
morphisms in the quotient by $\ker p$, proving full faithfulness of
the induced functor.
Finally by \eqref{diagvector} the object $p\bar P_s$ is the
pair of free periodic modules shifted by $-d$. Its two
summands generate $\Qtwo$. Hence the fully faithful functor
from the idempotent-completed quotient is essentially surjective.
\end{proof}

\section{Smoothness and properness of the pullback}\label{sec:glue}

We now prove smoothness and properness of the pullback in
\eqref{construction}. We first compute its morphisms and diagonal
for two localizations with arbitrary common target $\cV$.
We then apply the bounds of Proposition~\ref{prop:tails}
to the two-component target. We use the diagonal argument
of \cite[\S3]{N}.

\subsection{Pullbacks of localizations}
Let $p_i\colon\PP_i\to\cV$, $i\in\{-,+\}$, be localizations of
small stable categories. Write $j_i$ for the projections in the
pullback square
\begin{equation}\label{eq:pullsquare}
\begin{array}{ccc}
 \C &\xrightarrow{\quad j_+\quad}&\PP_+\\[-2pt]
 {\scriptstyle j_-}\big\downarrow&&\big\downarrow{\scriptstyle p_+}\\
 \PP_- &\xrightarrow{\quad p_-\quad}&\cV .
\end{array}
\end{equation}
Write $q=p_-j_-\simeq p_+j_+$ and $x_i=j_i x$. For $x,y\in\C$
we have a fiber sequence
\begin{equation}\label{eq:pullhom}
 \Hom_\C(x,y)\longrightarrow
 \Hom_{\PP_-}(x_-,y_-)\oplus\Hom_{\PP_+}(x_+,y_+)
 \xrightarrow{\ p_--p_+\ }\Hom_\cV(qx,qy).
\end{equation}

\begin{lemma}\label{lem:doubled}
For $x\in\PP_i$ the object $x\oplus x[1]$ lies in the image of $j_i$.
\end{lemma}
\begin{proof}
Take $j\ne i$. The object $p_i x$ is a summand of some $p_j y$.
The cofiber of the projector onto the complementary summand is
$p_i x\oplus p_i x[1]$. This cofiber belongs to the image of $p_j$,
because the quotient before idempotent completion is full and stable
in $\cV$. This gives the other component of a lift.
\end{proof}

Write hats for Ind-completions and for extensions preserving colimits.
In particular let $J_i=\widehat j_i$. A subscript $*$ on a functor
between Ind-categories denotes its right adjoint.

\begin{lemma}\label{lem:cover}
The projections $j_i$ are localizations with mutually orthogonal
kernels in both orders. For $i\ne j$ the projection $j_i$ identifies
$\ker j_j$ with $\ker p_i$. On Ind-completions
\begin{equation}\label{eq:cross}
 J_i J_{i,*}\simeq\id,\qquad
 J_i J_{j,*}\simeq\widehat p_{i,*}\widehat p_j\quad(i\ne j).
\end{equation}
\end{lemma}
\begin{proof}
First form $\E=\widehat{\PP}_-\times_{\widehat{\cV}}\widehat{\PP}_+$.
By \eqref{eq:pullhom} its first projection has fully faithful
right adjoint $a\mapsto(a,\widehat p_{+,*}\widehat p_-a)$,
using the inverse counit. By Lemma~\ref{lem:ind} the kernel of
the projection is $\ker\widehat p_+=\Ind(\ker p_+)$.
The same holds with the signs exchanged.

It remains to see that $\E=\widehat\C$. Objects of $\C$ are compact
in $\E$ by the finite limit formula for morphisms. An object right
orthogonal to them is right orthogonal to the kernel of the first
projection, so lies in the image of its right adjoint. Its first
component receives no maps from any $x\oplus x[1]$ by
Lemma~\ref{lem:doubled}, hence is zero. Thus $\C$ generates $\E$.
Lemma~\ref{lem:ind} now gives the localizations on compacts.
The component descriptions give orthogonality and \eqref{eq:cross}.
\end{proof}

\subsection{Testing the diagonal}
We next reduce smoothness of $\C$ to four compactness tests. We use
that the tensor product of small stable categories is thickly
generated by elementary tensors, with morphism $k$-modules between
them given by tensor products of morphism $k$-modules.

\begin{lemma}\label{lem:tensorloc}
Tensoring a localization $f$ with a small stable category $\A$ gives
a localization whose kernel is thickly generated by $x\otimes a$
with $x\in\ker f$ and $a\in\A$. Tensoring preserves exact sequences
of small stable categories.
\end{lemma}
\begin{proof}
Exact functors out of the quotient by the indicated objects are
equivalent to bilinear exact functors killing $\ker f$ in their first
variable. The quotient thus has the universal property of the tensor
product with the target of $f$. Tensoring also preserves fully faithful
inclusions, as one checks on elementary tensors.
\end{proof}

\begin{lemma}\label{lem:detect}
Two localizations of a small category with mutually orthogonal
kernels in both orders jointly detect compactness on Ind-completions.
This remains true after taking opposites or tensoring with any small
stable category.
\end{lemma}
\begin{proof}
Let $L_1,L_2$ be the Ind-extensions and let $A$ have compact images.
For a variable target $B$ use the fiber sequence
\[
                  B'\longrightarrow B\longrightarrow L_{1,*} L_1 B .
\]
The fiber $B'$ belongs to $\ker L_1$ and is $L_2$-local, since the
kernels are generated by mutually orthogonal compact objects.
Mapping out of $A$ into the two outside terms is therefore computed
by mapping out of $L_2 A$ and $L_1 A$, respectively. These operations
preserve filtered colimits in $B$, as the right adjoints preserve
colimits by Lemma~\ref{lem:ind}. Thus $A$ is compact.
Orthogonality persists under opposites and, by
Lemma~\ref{lem:tensorloc}, under tensor products.
\end{proof}

\begin{definition}[Extension of a bimodule]
A bimodule is an exact linear functor $\A^\op\otimes\B\to\Mod_k$,
or equivalently an object of $\Ind(\A\otimes\B^\op)$.
Extension along $f\colon\A\to\A'$ and $g\colon\B\to\B'$ is the
Ind-extension of $f\otimes g^\op$, equivalently left Kan extension
along $f^\op\otimes g$. It preserves compact objects, since
restriction preserves colimits.
\end{definition}

\begin{lemma}\label{lem:four}
The extension of the diagonal $\Del_\C(x,y)=\Hom_\C(x,y)$ along
$(j_i,j_j)$ in \eqref{eq:pullsquare} is the bimodule
\begin{equation}\label{eq:four}
 (a,b)\longmapsto
 \begin{cases}
   \Hom_{\PP_i}(a,b), & i=j,\\
   \Hom_{\cV}(p_i a,p_j b), & i\ne j .
 \end{cases}
\end{equation}
In particular any localization of a smooth category is smooth.
\end{lemma}
\begin{proof}
Extending the first variable sends $\Hom_\C(-,y)$ to the representable
$\Hom_{\PP_i}(-,j_i y)$. For the second variable, extension of a
covariant functor $F$ along $j_j$ takes the value
$\widehat F(J_{j,*} b)$ at $b\in\PP_j$. Indeed this holds on
corepresentables by adjunction and passes to colimits.
Thus the extension takes the value
$\Hom_{\widehat{\PP}_i}(a,J_iJ_{j,*}b)$. Apply \eqref{eq:cross}.
The calculation for $i=j$ applies to any single localization,
so its extended diagonal is again the diagonal.
\end{proof}

\begin{corollary}\label{cor:mixed}
If the $\PP_i$ are smooth, then $\C$ is smooth if and only if
both mixed bimodules in \eqref{eq:four} are compact.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:detect} to the projections of Lemma~\ref{lem:cover}
first in one variable, then in the other. The two extensions with
$i=j$ are compact by Lemma~\ref{lem:four} and the hypothesis.
\end{proof}

\subsection{Splitting the periodic diagonal from two consecutive powers}
Return to \eqref{construction}. For the rest of this
appendix take $\cV=\Qtwo$, with $p_+$ now denoting the plus
map after composition with $\id\oplus g_\lambda$. Both maps
are localizations by Lemma~\ref{lem:telescope}. Write
$L_0=k[\beta^{\pm1}]$. Multiplication by $\beta$ on both
components gives a natural equivalence $\id_\cV\to[2]$.

\begin{definition}[Complementary bounds]
Put $\sigma_-=-1$ and $\sigma_+=1$. We say that $p_-,p_+$ satisfy
\emph{complementary bounds} if for each $i$ and $x,y\in\PP_i$ the
source of
\[
         H^j\Hom_{\PP_i}(x,y)\longrightarrow H^j\Hom_\cV(p_i x,p_i y)
\]
is finitely generated over $k$ for every $j$, vanishes for $\sigma_i j\ll0$,
and the map is an isomorphism for $\sigma_i j\gg0$.
\end{definition}

These are exactly the two rows of Proposition~\ref{prop:tails}.
The bounds may depend on $x,y$.

\begin{lemma}\label{lem:proper}
Under the complementary bounds the pullback $\C$ is proper.
\end{lemma}
\begin{proof}
In \eqref{eq:pullhom}, $H^j(p_--p_+)$ is an isomorphism for $j\ll0$
because the first summand maps isomorphically and the second
vanishes. For $j\gg0$ the roles reverse. Thus $\Hom_\C(x,y)$
is bounded with finitely generated cohomology, hence
perfect over $\ZZ$.
\end{proof}

For smoothness, fix $i\ne j$. Under the localization
\[
 L=p_i\otimes p_j^\op\colon
 \PP_i\otimes\PP_j^\op\longrightarrow\cV\otimes\cV^\op
\]
the mixed bimodule is the restriction of $\Del_\cV$. Our aim is to
exhibit it as a summand of a compact object. We construct
two compact local objects and split off the summand from
their sum after applying $L$.

By \eqref{diagvector} we can choose $x_a\in\PP_a$ with
$p_a x_a\simeq(L_0,L_0)$ for $a=i,j$. Take the image of
$P_0[d_a]$ on each side. By the complementary bounds, for a
sufficiently large positive integer
$r$ we can choose maps
\[
 z_a\colon x_a\longrightarrow x_a[2\sigma_a r],\qquad
 p_a(z_a)=\beta^{\sigma_a r}\id_{p_a x_a}\quad (a=i,j).
\]
The opposite of the second map has source
$x_j^\op[-2\sigma_j r]$ and target $x_j^\op$.
Shifting it to start at $x_j^\op$ gives a map of degree
$2\sigma_j r$. Thus the two degrees sum to zero. With $x=x_i\otimes x_j^\op$ form the compact object
\begin{equation}\label{eq:cone}
       B_r=\cofib(1-z_i\otimes z_j^\op\colon x\longrightarrow x).
\end{equation}

\begin{lemma}\label{lem:localcone}
The compact object $B_r$ of \eqref{eq:cone} is local for $\ker L$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:tensorloc} applied twice, it suffices to test maps
from $y_i\otimes y_j^\op$ with $p_i y_i=0$ or $p_j y_j=0$.
The morphism $k$-module from this object to $x$ is
\[
           \Hom_{\PP_i}(y_i,x_i)\otimes_k\Hom_{\PP_j}(x_j,y_j).
\]
At least one factor has bounded cohomology by the complementary bounds.
That factor is perfect over $\ZZ$. Its endomorphism module
is bounded, so the corresponding $z$ has a null power by its
nonzero degree. Thus $1-z_i\otimes z_j^\op$ induces an
equivalence. The module of maps to $B_r$ vanishes.
\end{proof}

\begin{lemma}\label{lem:splitcone}
The diagonal $\Del_\cV$ is a direct summand of $LB_r\oplus LB_{r+1}$ for every sufficiently large $r$.
\end{lemma}
\begin{proof}
The category $\cV\otimes\cV^\op$ has four components, indexed by
pairs from $\{0,1\}$. Each is the category of perfect modules over
\[
                S'=k[\beta_1^{\pm1},\beta_2^{\pm1}].
\]
Use multiplication by $\beta$ on the first free module and
its opposite on the second for the two coordinates. In each
component $Lx$ is free of rank one. Put
$t=\beta_1^{\sigma_i}\beta_2^{\sigma_j}$. The endomorphism
in \eqref{eq:cone} becomes $1-t^r$ in all four components,
so each component of $LB_r$ is $S'/(1-t^r)$. Here multiplication
by $1-t^r$ is injective on the graded ring.

In the two matching components the diagonal is $S'/(1-t)$,
since $t=1$ identifies the variables. It vanishes on the
other two. Put $h_r=1+t+\cdots+t^{r-1}$. The composite
\[
 S'/(1-t)\xrightarrow{\,h_r\,}S'/(1-t^r)
                     \longrightarrow S'/(1-t)
\]
is multiplication by $r$, with the second map the quotient.
These maps of cofibers are induced by $1-t^r=h_r(1-t)$.
Use the two outgoing maps for $r$ and $r+1$, then take
the difference of the return maps in the order $(r+1)-r$.
The composite is the identity in each matching component.
\end{proof}

\begin{proposition}\label{glued}
The category $\C_\lambda$ of \eqref{construction} is smooth
proper over $k$ for every $\lambda\in k^\times$.
\end{proposition}
\begin{proof}
The bounds of Proposition~\ref{prop:tails} are preserved by
$\id\oplus g_\lambda$. Thus Lemma~\ref{lem:proper} gives
properness. The two quotients $\PP_i$ are smooth by
Lemma~\ref{lem:four}. For each mixed bimodule restrict the
splitting of Lemma~\ref{lem:splitcone} along $L$. The
restriction of $LB_s$ is $B_s$ for $s=r,r+1$ by Lemma~\ref{lem:localcone}.
The mixed bimodule, which is the restriction of $\Del_\cV$,
is therefore a summand of a compact object.
Apply Corollary~\ref{cor:mixed}.
\end{proof}

\section{Change of coefficients for the pullback}\label{gradedpair}

We finish the proof of Proposition~\ref{periodicinput}.
Recall that $\G=\Perf(B\GG_m)$ acts on a $k$-linear category
$\LL$ by an autoequivalence $T$. We will use the morphism
formula for the balanced tensor product to compare the
pullbacks before and after changing coefficients.

\subsection{Forgetting weights}
Let $\cX$ be any $\G$-linear category. Write $x(n)=k(n)\otimes x$ in $\cX$ and put
\[
       \cX_0=\cX\otimes_\G\Perf(k),
             \qquad h\colon\cX\longrightarrow\cX_0 ,
\]
using the functor that forgets the weights. Thus $k(1)$ acts
on $\Perf(k)$ by the identity.

\begin{lemma}\label{orbit}
The category $\cX\otimes_\G\LL$ is thickly generated
by elementary tensors. Their morphisms are
\begin{equation}\label{orbitmap}
 \Hom(x\otimes a,y\otimes b)
   \simeq\bigoplus_{n\in\ZZ}\Hom_{\cX}(x,y(n))
                         \otimes_k\Hom_\LL(a,T^{-n}b).
\end{equation}
In particular
\[
            \Hom_{\cX_0}(hx,hy)
              \simeq\bigoplus_{n\in\ZZ}\Hom_{\cX}(x,y(n)).
\]
The Ind-extension of $h$ reflects compactness.
\end{lemma}
\begin{proof}
The balanced tensor product is the orbit category, that is,
the colimit of the $\ZZ$-action on $\cX\otimes_k\LL$
with generator $(1)\otimes T^{-1}$. Indeed a balanced
bilinear functor is an invariant functor for this action,
by the description of $\G$ above.

For an action with generator $J$ on a small category $\D$,
the Ind-completion of the orbit category is the category
of equivariant objects in $\Ind(\D)$. To see this, take the
colimit of the Ind-categories in presentable categories with
left adjoints. Passing to right adjoints computes it as the
limit for the inverse action. Equivalently, colimit-preserving
functors out are exactly the invariant colimit-preserving
functors out of $\Ind(\D)$, by the universal property of
Ind-completion. The map to this limit is free induction $q$,
left adjoint to forgetting the equivariance. Its right
adjoint preserves colimits, detects zero and satisfies
\[
                         q_* q\simeq\bigoplus_{n\in\ZZ}J^n .
\]
Indeed the free object has the indicated summands permuted by
translation. Thus $q$ sends compact generators to compact
generators. Adjunction gives \eqref{orbitmap}.

Finally, for arbitrary Ind-objects $X,Y$,
$\Hom(X,Y)$ is a natural retract of
$\Hom(qX,qY)=\Hom(X,q_*qY)$ by the summand with $n=0$.
If $qX$ is compact the latter functor preserves filtered
colimits in $Y$, hence so does the former. Apply this to $h$.
\end{proof}

\begin{corollary}\label{gradeexact}
Tensoring over $\G$ with a fixed $\LL$ preserves fully
faithful functors and exact sequences. It preserves filtered
colimits as well.
\end{corollary}
\begin{proof}
For full faithfulness use \eqref{orbitmap} on generators.
Tensor product preserves colimits, in particular the pushout
defining a quotient. Colimits of module categories here are
computed on the underlying categories, since the action
preserves colimits in the category variable.
\end{proof}

\subsection{The relative diagonal}
Recall the criteria of \cite[\S4.3]{HSS}. Relative properness
over $\G$ means that the internal morphism objects
$\Homint_{\cX}(x,y)$ in $\Ind(\G)$ are compact.
Their weight $n$ terms are $\Hom_{\cX}(x(n),y)$.
Relative smoothness means compactness of the identity kernel
under
\begin{equation}\label{hsskernel}
 \Ind(\cX^\op\otimes_\G\cX)
         \simeq\Fun_\G(\cX,\Ind(\cX)).
\end{equation}
The right side consists of exact $\G$-linear functors.
The action on the opposite uses the dual, so that
$x^\op(n)=x(-n)^\op$. We use \cite[Corollary~4.11]{HSS},
which applies since $\G$ is rigid.

\begin{lemma}\label{reflection}
If $\cX_0$ is smooth proper over $k$, then
$\cX$ is smooth proper over $\G$.
\end{lemma}
\begin{proof}
Properness follows from Lemma~\ref{orbit}, since a graded
module with perfect total module has finite support and
perfect weight spaces.

Put $\E=\cX^\op\otimes_\G\cX$.
By change of scalars $\E_0\simeq
\cX_0^\op\otimes_k\cX_0$.
Here taking opposites commutes with forgetting weights,
as is also seen from the orbit description by reversing the
generator.

Use $h$ also for its Ind-extension.
Write $H\colon\Ind(\E)\to\Ind(\E_0)$ for extension and
$\Delta,\Delta_0$ for the two diagonals. The functor $h$
induces a map $H\Delta\to\Delta_0$. Indeed on an elementary
tensor $v=x^\op\otimes y$ the adjoint map
$\Delta\to H_*\Delta_0$ is
\[
                 \Hom_{\cX}(y,x)\longrightarrow
                    \Hom_{\cX_0}(hy,hx).
\]
These maps are balanced since $h$ identifies every weight
shift with the identity. Equivalently, in \eqref{hsskernel}
this is the unit from the identity to $h_*h$.

It suffices to test $H\Delta\to\Delta_0$ by mapping out
of the compact generators $Hv$. Since $H_*H$ sums the
weight shifts, the resulting map is
\[
 \bigoplus_{n\in\ZZ}\Hom_{\cX}(y,x(n))
                      \longrightarrow\Hom_{\cX_0}(hy,hx).
\]
This is the equivalence of Lemma~\ref{orbit}. Hence
$H\Delta\simeq\Delta_0$ is compact, and $\Delta$ is
compact by the same lemma for $\E$.
\end{proof}

\subsection{Tensoring the pullback}
\begin{lemma}\label{basepull}
Tensoring over $\G$ with $\LL$ preserves pullbacks of two
$\G$-linear localizations in small stable categories.
\end{lemma}
\begin{proof}
There is a comparison from the tensor product of the pullback
to the pullback of the tensor products. It is fully faithful
on elementary tensors by \eqref{orbitmap} and \eqref{eq:pullhom}.
Indeed direct sums and tensor products of $k$-modules preserve
fibers. Elementary tensors generate, so the comparison
is fully faithful.

Both source and target localize onto the same plus category.
By Lemma~\ref{lem:cover} their kernels are the corresponding
kernels on the minus side. These kernels agree under the comparison
by Corollary~\ref{gradeexact} applied to the minus localization.
Thus the full image contains the kernel and generates the
quotient. It is thick, so is the entire target. Equivalently,
the quotient by this image is zero, as can be checked after
quotienting by the kernel.
\end{proof}

\begin{proof}[Conclusion of the proof of Proposition~\ref{periodicinput}]
The localizations and the smoothness and properness of
$\C_\lambda$ were proved in Lemma~\ref{lem:telescope} and
Proposition~\ref{glued}. Apply Lemma~\ref{basepull} to
\eqref{gradedpull}. On each untwisted term
\[
      (\G\otimes_k\cY)\otimes_\G\LL\simeq\LL\otimes_k\cY .
\]
On the second periodic component $Z$ becomes $T$ by
\eqref{balance}. This proves \eqref{explicitpull}.
In particular forgetting weights gives
$\W_\lambda\otimes_\G\Perf(k)\simeq\C_\lambda$.
Lemma~\ref{reflection} now gives relative smoothness and
properness of $\W_\lambda$.
\end{proof}

\subsection*{Provenance}
OpenAI Codex developed the arguments and generated this
research manuscript in a conversation on geometricity.
The proofs have not been independently reviewed.


\begin{thebibliography}{BRTV}
\raggedright
\bibitem[AGH]{AGH} B. Antieau, D. Gepner and J. Heller,
\bibpaper{1610.07207}{$K$-theoretic obstructions to bounded $t$-structures}
\bibitem[AH]{AH} B. Antieau and J. Heller,
\href{https://arxiv.org/pdf/1709.01587\#page=5}{\emph{Some remarks on topological $K$-theory}},
Theorem~3.3, \arxiv{1709.01587}.
\bibitem[AMN]{AMN} B. Antieau, A. Mathew and T. Nikolaus,
\bibpaper{1710.05658}{On the Blumberg--Mandell K\"unneth theorem for $\TP$}
\bibitem[BCM]{BCM} B. Bhatt, D. Clausen and A. Mathew,
\bibpaper{2001.11622}{Remarks on $K(1)$-local $K$-theory}
\bibitem[BEK]{BEK} S. Bloch, H. Esnault and M. Kerz,
\bibpaper{1310.1773}{Deformation of algebraic cycle classes in characteristic zero}
\bibitem[BEK$'$]{BEKp} S. Bloch, H. Esnault and M. Kerz,
\bibpaper{1203.2776}{$p$-adic deformation of algebraic cycle classes}
\bibitem[BGT]{BGT} A. J. Blumberg, D. Gepner and G. Tabuada,
\bibpaper{1001.2282}{A universal characterization of higher algebraic $K$-theory}
\bibitem[BGT$'$]{BGT2} A. J. Blumberg, D. Gepner and G. Tabuada,
\bibpaper{1103.3923}{Uniqueness of the multiplicative cyclotomic trace}
\bibitem[BL]{BL} R. Burklund and I. Levy,
\bibpaper{2112.14723}{On the $K$-theory of regular coconnective rings}
\bibitem[Bla]{Bla} A. Blanc,
\bibpaper{1211.7360}{Topological $K$-theory of complex noncommutative spaces}
\bibitem[BMS]{BMS} B. Bhatt, M. Morrow and P. Scholze,
\bibpaper{1802.03261}{Topological Hochschild homology and integral $p$-adic Hodge theory}
\bibitem[BRTV]{BRTV} A. Blanc, M. Robalo, B. To\"en and G. Vezzosi,
\bibpaper{1607.03012}{Motivic realizations of singularity categories and vanishing cycles}
\bibitem[CMM]{CMM} D. Clausen, A. Mathew and M. Morrow,
\bibpaper{1803.10897}{$K$-theory and topological cyclic homology of henselian pairs}
\bibitem[CT]{CT} D.-C. Cisinski and G. Tabuada,
\bibpaper{1001.0228}{Symmetric monoidal structure on non-commutative motives}
\bibitem[Ef]{Ef} A. I. Efimov,
\href{https://ems.press/content/book-chapter-files/28301}{\emph{Smooth compactifications in derived non-commutative geometry}},
European Congress of Mathematics, EMS Press, 2023.
\bibitem[G]{Good} T. G. Goodwillie, \emph{Relative algebraic $K$-theory and cyclic homology},
Ann. of Math. \textbf{124} (1986), 347--402.
\bibitem[HA]{HA} J. Lurie,
\href{https://www.math.ias.edu/~lurie/papers/HA.pdf}{\emph{Higher Algebra}}, September 2017.
\bibitem[HSS]{HSS} M. Hoyois, S. Scherotzke and N. Sibilla,
\bibpaper{1511.03589}{Higher traces, noncommutative motives, and the categorified Chern character}
\bibitem[Ke]{Ke} B. Keller,
\bibpaper{0908.3499}{Deformed Calabi--Yau completions}
\bibitem[KKP]{KKP} L. Katzarkov, M. Kontsevich and T. Pantev,
\bibpaper{0806.0107}{Hodge theoretic aspects of mirror symmetry}
\bibitem[L]{Lower} J. Lurie,
\href{https://www.math.ias.edu/~lurie/281notes/Lecture20-Lower.pdf}
{\emph{Lower $K$-groups of ring spectra}},
Lecture 20, Corollary 4.
\bibitem[Lin]{Lin} X. Lin,
\href{https://doi.org/10.4171/JNCG/517}{\emph{Noncommutative Hodge conjecture}},
J. Noncommut. Geom. \textbf{17} (2023), 1367--1389.
\bibitem[Mo]{Mo} T. Moulinos,
\bibpaper{1710.05810}{Derived Azumaya algebras and twisted $K$-theory}
\bibitem[Mor]{MoK} M. Morrow,
\bibpaper{1205.0860}{$K_2$ of localisations of local rings}
\bibitem[N]{N} \href{https://hexagonmath.org/2612.05477v2}{\emph{Nongeometric smooth proper categories}},
Hexagon 2612.05477v2 (2026), contributed by A. Jiang,
\href{https://creativecommons.org/licenses/by/4.0/}{CC~BY~4.0}.
\bibitem[NS]{NS} T. Nikolaus and P. Scholze,
\bibpaper{1707.01799}{On topological cyclic homology}
\bibitem[Pe]{Pe} A. Perry,
\bibpaper{2004.03163}{The integral Hodge conjecture for CY2 categories}
\bibitem[Q1]{Qf} D. Quillen,
\href{https://annals.math.princeton.edu/1972/96-3/p07}{\emph{On the cohomology and $K$-theory of the general linear groups over a finite field}},
Ann. of Math. (2) \textbf{96} (1972), 552--586.
\bibitem[Q2]{Qu} D. Quillen, \href{https://doi.org/10.1007/BFb0067053}{\emph{Higher algebraic $K$-theory I}},
Lecture Notes in Mathematics 341, Springer, 1973, 85--147.
\bibitem[SP]{Stacks} The Stacks Project Authors,
\href{https://stacks.math.columbia.edu/tag/0F0P}{\emph{The Stacks Project}, Tag 0F0P}.
\bibitem[Su]{Sus} A. Suslin, \emph{On the $K$-theory of algebraically closed fields},
Invent. Math. \textbf{73} (1983), 241--245.
\bibitem[T]{Tab} G. Tabuada,
\bibpaper{1111.6892}{Weight structure on noncommutative motives}
\bibitem[T1]{Par} G. Tabuada,
\bibpaper{1712.05397}{HPD-invariance of the Tate, Beilinson and Parshin conjectures}
\bibitem[T2]{W} G. Tabuada,
\bibpaper{1808.00950}{Noncommutative Weil conjecture}
\bibitem[T3]{Survey} G. Tabuada,
\bibpaper{1812.08774}{Noncommutative counterparts of celebrated conjectures}
\bibitem[We]{WeiK} C. Weibel,
\href{https://sites.math.rutgers.edu/~weibel/Kbook/Kbook.IV.pdf}{\emph{The $K$-book}}, Graduate Studies in Mathematics 145, AMS, 2013.
\bibitem[Wei]{Wei} C. Wei,
\href{https://arxiv.org/abs/2604.27373v2}{\emph{Algebraic and semi-topological Quillen--Lichtenbaum comparisons for singular schemes}},
version of 11 December 2026, \arxiv{2604.27373v2}.
\bibitem[Zh]{Zh} N. Zhang,
\bibpaper{1910.14582}{Analogs of Dirichlet $L$-functions in chromatic homotopy theory}
\end{thebibliography}
\end{document}